\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}
\renewcommand{\arraystretch}{1.12}
\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}\newcommand{\PP}{\mathbb P}
\newcommand{\U}{\mathcal U}
\newcommand{\KK}{\mathcal K}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\diag}{diag}
\newcommand{\go}[2]{\hyperref[#1]{#2\,\ref*{#1}}}
\newcommand{\proofat}[1]{\hyperref[#1]{proof}}

\colorlet{blueink}{Blue}\colorlet{sea}{Teal}\colorlet{rust}{Rust}\colorlet{wash}{PaleBlue}
\title[Kochen--Specker colourings over number fields]{Local criteria for Kochen--Specker colourings\\ and frame probabilities over number fields}
\author{Eren Ercan}\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdftitle={Local criteria for Kochen--Specker colourings and frame probabilities over number fields}}
\hypersetup{pdftitle={Local criteria for Kochen-Specker colourings and frame probabilities over number fields},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Over a number field without real embeddings, a unit sphere admits
a Kochen--Specker colouring if and only if some completion does.
This holds in every dimension, and separately for proper colourings
with as many colours as the dimension. From dimension four on it
holds for every number field.

One finite uncolourable graph of unit rays in dimension three is
realizable over every $\Q_p$ except $p=2,3,7$. Any finite list of
the other primes splits completely in a totally real multiquadratic
realization field of bounded degree. For a specified colouring
over any number field, extension tests of degree at most eight
detect whether it comes from prescribed completions. We prove
the local criterion almost surely for random algebraic fields
with prescribed splitting. A counterexample over a number field
would force infinitely many failures of the Hasse principle
on smooth projective surfaces of general type.

In dimension three, when there is no real embedding and no colouring,
we determine every probability assignment on orthonormal frames.
Only residue fields of order $11$ contribute. If there are $r>0$
such places, the polytope on each component has dimension $10r$
and $2475r$ vertices. Otherwise the uniform assignment is unique.
A common period for bounded frame functions follows from the
finite-rank unit equation theorem.

We classify finite and nonarchimedean local fields in all dimensions.
In dimension four the rational sphere has $884736$ colourings
and the three components proposed by Mushtari. In dimension five
an algebraic extension admits a colouring precisely when it embeds
in $\Q_2$. Higher dimensions admit none.
\end{abstract}
\maketitle
{\small\tableofcontents}\clearpage
\par\medskip
\noindent{\large\bfseries Results and proofs}\par\smallskip
{\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}Xp{.157\linewidth}@{}}
\toprule
\textbf{Input} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
No real embedding, $d=3$ & Separate local criteria for KS and proper three-colourings &\go{thm:factor}{Thm.}\\
Fixed colouring, $d=3$ & Extension tests of degree at most eight detect dependence on prescribed completions &\go{thm:stable}{Thm.}\\
No real embedding, no KS, $d=3$ & All probabilities from residue order $11$. For $r>0$ such places, dimension $10r$ and $2475r$ vertices per component &\go{thm:eleven}{Thm.}\\
Algebraic, no real embedding & Compatible places for colourings and a measure representation in the absence of KS &\go{cor:algthree}{Cor.}\newline\go{thm:infiniteprob}{Thm.}\\
Number fields, $d\ge4$ & Colourability iff some completion works. Every KS colouring extends to $d$ colours &\go{thm:fixed}{Thm.}\\
$\Q$ or $\Q_2$, $d=4$ & Three components, $96^3$ binary assignments, $4896^3$ proper colourings &\go{thm:count}{Thm.}\\
Number fields, $d=4$ & Counts from the dyadic places, including Latin squares at $q=8$ and affine hyperplanes at $q=32$ &\go{thm:fieldcount}{Thm.}\\
Algebraic extensions, $d=5$ & Colourable precisely for subfields of $\Q_2$ up to isomorphism &\go{cor:infinite}{Cor.}\\
Local, $d=3$ & Full KS and three-colour criteria &\go{thm:local}{Thm.}\\
Local, $d=4,5$ & Odd dyadic degree and $q=2,8,32$ in four dimensions. Only $\Q_2$ in five &\go{thm:four}{Thm.}\\
Finite, all $d\ge3$ & Orders $2,3,4,5,7,9$ in dimension three, $2,3$ in four and five, none above &\go{thm:finiteall}{Thm.}\\
All fields, $d\ge6$ & Universal obstruction, by \go{thm:rational}{Thm.} and the binary case &\go{thm:finiteall}{Thm.}\\
Number field, prescribed places & One multiquadratic extension realizes all local alternatives &\go{thm:all}{Thm.}\\
Rational primes, $d=3$ & One finite graph over every $\Q_p$ except $p=2,3,7$ &\go{thm:universal}{Thm.}\\
Totally real fields, $d=3$ & Six KS colourings cover each ray twice and $\chi=4$ in a family of examples &\go{thm:dense}{Thm.}\\
Real states, $d=4,5$ & Sharp classical errors on every colourable real number-field sphere &\go{cor:allreal}{Cor.}\\
Hamilton algebra split, $d=3$ & A common period over number fields. Automatic local constancy over $p$-adic fields &\go{lem:period}{Lem.}\newline\go{cor:localautomatic}{Cor.}\\
Local, $d=3$, char.~$\ne 2$ & Nonconstant Borel probabilities precisely in the KS cases and at residue order $11$ &\go{thm:borel}{Thm.}\\
Infinite, split form & Stability of bounded frame functions in \go{thm:split}{dimension three, Thm.}, and from four on &\go{thm:splitfour}{Thm.}\\
\bottomrule
\end{tabularx}}
\medskip
\section{Which measurements can be coloured?}\label{sec:opening}
Choose one ray from every orthonormal basis, consistently whenever
a ray recurs. A \emph{Kochen--Specker colouring} assigns one to the
chosen rays and zero to the others. Kochen and Specker exhibited
a finite obstruction in $\R^3$ \cite{KS}. Godsil and Zaks gave a
proper three-colouring on the rational unit sphere \cite{GZ}, and
Meyer observed that it gives a consistent choice on a dense set
of measurements \cite{Meyer}. We ask when arithmetic alone decides
whether a choice is possible.

\begin{maintheorem}\label{main:dim}
For a number field $K$ and $d\ge4$, the following are equivalent
for the form $\sum x_i^2$.
\begin{enumerate}
\item The unit sphere of $K^d$ admits a Kochen--Specker colouring.
\item Its orthogonality graph admits a proper $d$-colouring.
\item Some completion of $K$ admits a Kochen--Specker colouring.
\item For $d=4$, some dyadic place has odd local degree and residue
order $2,8$ or $32$. For $d=5$, some place has completion $\Q_2$.
For $d\ge6$ this condition is always false.
\end{enumerate}
Every binary choice in (1) occurs as a colour class in (2).
\end{maintheorem}

\begin{maintheorem}\label{main:three}
In dimension three over a number field without real embeddings,
a Kochen--Specker colouring exists if and only if some completion
admits one. The same equivalence holds for proper three-colourings.
The only places to test lie over $2,3,7$.
\end{maintheorem}
\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[PaleBlue,rounded corners=3pt](-.45,-.46) rectangle (5.8,3.35);
\node[anchor=west,text=Ink,font=\small\bfseries] at (-.2,3.03) {Four candidates for one axis};
\coordinate (o) at (2.66,2.31);
\node[circle,fill=Ink,text=white,inner sep=2pt] at (o) {$x$};
\foreach \i/\x/\t in {1/.28/0,2/1.88/8,3/3.46/16,4/5.07/11}{
 \draw[Ink!45,thick] (o) -- (\x,.76);
 \node[fill=white,inner sep=2pt] at ({.73*\x+.27*2.66},1.37) {$\t$};
 \ifnum\i=4
  \node[circle,fill=Teal,text=white,inner sep=2pt] at (\x,.62) {$y$};
  \node[text=Teal,font=\scriptsize\bfseries] at (\x,.01) {forced};
 \else
  \node[circle,draw=Rust,text=Rust,inner sep=2pt] at (\x,.62) {$u_\i$};
  \draw[Rust,thick] (\x-.27,.35)--(\x+.27,.89);
 \fi}
 \node[text=Rust,font=\scriptsize] at (.28,.01) {$x\perp u_1$};
 \node[text=Rust,font=\scriptsize] at (1.88,.01) {8 conflicts};
 \node[text=Rust,font=\scriptsize] at (3.46,.01) {9 conflicts};
\draw[very thick,->,Ink] (5.95,1.4)--(6.68,1.4);
\node[anchor=west,text=Ink,font=\small\bfseries] at (6.91,3.03) {Multiplication by a unit quaternion};
\node[anchor=west] at (6.97,2.34) {$h=(11+8i+16j)/21$};
\node[anchor=west] at (6.97,1.72) {$\langle g,gh\rangle=11/21\qquad(g\in G)$};
\draw[Teal,thick,->] (7.36,1.39)--(7.36,.9);
\node[anchor=west,text=Teal] at (7.75,1.14) {$f(g)=f(gh)$};
\node[anchor=west] at (6.97,.49) {All conjugates give the same equality.};
\node[anchor=west] at (6.97,-.05) {Their normal closure is open at the};
\node[anchor=west] at (6.97,-.48) {dyadic division places.};
\end{tikzpicture}
\caption{The three exclusions behind the local criterion.
The labels on the left are $21$ times the inner products with $x$.
Two finite calculations force $y$ whenever $x$ is selected.
On the right $G$ is the group of unit quaternions. The implication
holds at every group element, so the normal subgroup theorem applies.}\label{fig:normal}
\end{figure}
The difficulty is to extract a local assignment from one with no
assumed regularity. In dimension four the sphere is a group, and
in dimension five this group describes each perpendicular sphere.
Figure~\ref{fig:normal} shows the step used in
\S\S\ref{sec:seed}--\ref{sec:fixed} to prove Theorem~\ref{main:dim}.

In dimension three the sphere has no such multiplication.
When the Hamilton algebra splits, a moving frame gives two paths
between the same heights. Comparing them forces a common period
for every bounded frame function (Figure~\ref{fig:paths}).
Sections~\ref{sec:periods}--\ref{sec:passage} use it to prove
Theorem~\ref{main:three}. In particular the congruences in
\eqref{eq:exception} settle every imaginary quadratic field.

Over $\Q$ the dimension threshold was announced by Ovchinnikov,
Okunev and Mushtari, as recorded in \cite[\S1.1]{HKSS} and
\cite[pp.~48--50]{Mus}. Mushtari proved the obstruction in six
dimensions. We give a tree construction in dimension five and an
alternative proof with the same types of vectors in dimension six.
In particular the local criterion extends the rational threshold
to a classification for each number field.

In dimension three a line in $K^3$ need not contain a unit
vector. The lines through $(1,1,0)$ and $(1,1,1)$ need $\sqrt2$
and $\sqrt3$ respectively. Each adjunction separately permits
three colours over $\Q$, while their compositum contains a
normalized Peres obstruction. We write
\[
 \U(K)=\{v\in K^3:v\cdot v=1\}/\{\pm1\},\qquad
 v\cdot w=\sum_{j=1}^3 v_jw_j .
\]
Its elements are rays and its unordered orthonormal bases are frames.
The form is bilinear. A \emph{KS colouring} is a binary function
on rays satisfying
\begin{equation}\label{eq:frame}
                 f(u)+f(v)+f(w)=1\qquad\text{on every frame.}
\end{equation}
Let $\chi(K)$ be the chromatic number of the orthogonality graph.
Each orthogonal pair extends by cross product, so three colours
amount to a partition into three KS classes. One KS class need
not extend to such a partition, even over a totally real field.
Figure~\ref{fig:pent} shows the finite configuration responsible.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}[xshift=-.1cm]
\foreach \j in {0,...,4} {
 \coordinate (a\j) at (90-72*\j:2.04);
 \coordinate (b\j) at (90-72*\j:1.04);
}
\foreach \j in {0,...,4}{
 \pgfmathtruncatemacro{\l}{mod(\j+1,5)}
 \pgfmathtruncatemacro{\k}{mod(\j+2,5)}
 \draw[blueink,very thick] (a\j)--(a\l);
 \draw[blueink,very thick] (b\j)--(b\k);
 \draw[rust,line width=2.4pt] (a\j)--(b\j);
 \fill[white] ($(a\j)!.5!(b\j)$) circle (2.3pt);
 \draw[rust,thick] ($(a\j)!.5!(b\j)$) circle (2.3pt);
}
\foreach \j/\v/\w in {0/0/6,1/1/9,2/8/5,3/2/3,4/7/4}{
 \node[circle,fill=blueink,text=white,inner sep=1pt,minimum size=13pt,font=\sffamily\scriptsize\bfseries] at (a\j) {\v};
 \node[circle,fill=blueink,text=white,inner sep=1pt,minimum size=13pt,font=\sffamily\scriptsize\bfseries] at (b\j) {\w};
}
\end{scope}
\begin{scope}[xshift=2.9cm]
\node[anchor=west,text=blueink,font=\bfseries] at (0,1.78) {At a vertex of the tree over $\Q_2(\sqrt2,\sqrt5)$};
\node[anchor=west] at (0,1.12) {$15$ labels $v\in\F_4^2\setminus\{0\}$ \hspace{4pt}$\longleftrightarrow$\hspace{4pt} edges};
\node[anchor=west] at (0,.58) {$10$ triples $\{v,w,v+w\}$, $\det(v,w)=1$};
\node[anchor=west] at (0,.08) {\hspace{.9cm}$\longleftrightarrow$\hspace{4pt} vertices, each incident with three edges};
\draw[thin,blueink!40] (0,-.28)--(9.05,-.28);
\draw[rust,line width=2.5pt] (.12,-.76)--(.8,-.76);
\filldraw[draw=rust,fill=white,thick] (.46,-.76) circle (2.3pt);
\node[anchor=west] at (.92,-.76) {One matching selects a label at every triple.};
\draw[blueink,very thick] (.12,-1.34)--(.8,-1.34);
\node[anchor=west] at (.92,-1.34) {The remaining edges form two odd cycles.};
\end{scope}
\end{tikzpicture}
\caption{The five marked edges give one KS assignment on the residue
triples. Each of the six perfect matchings leaves two pentagons, so no
matching extends to a three-edge-colouring. The numbering agrees with
\eqref{eq:petersen}. The descent in \S\ref{sec:tree} explains why extra
digits cannot restore three colours.}\label{fig:pent}
\end{figure}

Allowing probabilities in $[0,1]$ makes the local criterion more
sensitive. For example neither $\Q(\sqrt{-697})$ nor
$\Q(\sqrt{-193})$ admits a KS colouring. On the first sphere every
probability assignment is uniform. On each component of the second
there are $4950$ extreme assignments, and their convex hull gives
all assignments. The difference comes from the splitting of $11$.
Theorems~\ref{thm:eleven} and~\ref{thm:infiniteprob} give the
classification, including extensions of infinite degree.

Precisely $2,3,7$ are forbidden to split completely in the
coordinate field of a three-dimensional finite obstruction.
Every finite list of other primes can split completely at once in
infinitely many linearly disjoint totally real multiquadratic fields
carrying the same obstruction graph
(Theorem~\ref{thm:universal}). A test of degree at most eight
detects which individual colourings come from prescribed
completions (Theorem~\ref{thm:stable}).

For fields with a real embedding the remaining question has
an arithmetic consequence. If every completion obstructs a
colouring which exists over the number field, then a family of
smooth projective surfaces of general type violates the Hasse
principle at polynomially
many parameters of bounded height (Theorem~\ref{thm:hasse}).
For the random fields of Theorem~\ref{thm:random} the prescribed
places decide both colouring questions almost surely, even for
all intermediate fields in the stated range at once.

\newpage
\section{Local classification and simultaneous splitting}\label{sec:statements}
For a nonarchimedean local field $L$ write $\OO$ for its valuation
ring, $\pi$ for a uniformizer, $v(\pi)=1$ and $k=\F_q$ for its residue
field. In mixed characteristic $(0,2)$ put
\[
 e=v(2),\qquad \delta=\sup_{a\in L}v(1+a^2),\qquad D=\delta-e .
\]
Here $\delta=\infty$ precisely when $i\in L$. For even $e$ and
finite $\delta$ the integer $D$ is positive. Geometrically it will be
the diameter of a subtree attached to a single ray.

\begin{theorem}[Local fields]\label{thm:local}
In dimension three the following table lists all nonarchimedean local fields with a KS
colouring. The last column gives $\chi(L)$ in every listed case.
\[
\begin{array}{lll}
\toprule
 \text{Characteristic and residue} & \text{Condition} & \chi(L)\\
\midrule
 \text{odd residue characteristic} & q=3\ \text{or}\ 7 &3\\
 L/\Q_2 & e\ \text{odd} &3\\
 L/\Q_2 & e\ \text{even},\ q=2,\ D=1\ \text{or}\ 2 &3\\
 L/\Q_2 & e\ \text{even},\ q=4,\ D=1 &4\\
\bottomrule
\end{array}
\]
No local field of characteristic two admits a KS colouring. In particular
$\U(\Q_p)$ admits a KS colouring exactly for $p=2,3,7$.
\end{theorem}

The odd residue case is proved in \S\ref{sec:odd}, the dyadic cases in
\S\S\ref{sec:dyadic}--\ref{sec:two}, and characteristic two in
\S\ref{sec:two}. For example, $\Q_2(\sqrt2,\sqrt5)$ has $e=2$, $q=4$.
With $\pi=\sqrt2$ one has $v(1+(1+\pi)^2)=3$. A better approximation
would have to agree with $1+\pi$ modulo $\pi^2$ by reduction of the
square, and would give the same square modulo $\pi^4$. Thus $D=1$.

\begin{theorem}[Simultaneous splitting]\label{thm:transfer}
Let $K$ be a number field and $S$ a finite set of its finite places.
There is a finite Galois extension $M/K$ in which all places in $S$
and all real places split completely, such that for each of the two
properties $P$ of admitting a KS colouring and admitting a proper
three-colouring,
\[
                 P(M)\quad\Longleftrightarrow\quad
                    P(K_v)\ \text{for some }v\in S .
\]
One may take $M/K$ multiquadratic, allowing the trivial extension.
\end{theorem}

Moreover $M$ may be taken linearly disjoint over $K$ from any
prescribed finite extension of $K$ \textup{(Corollary~\ref{cor:disjoint})}.

A colouring at any prescribed place restricts to every field split there.
The converse here produces one field which realizes both obstructions.
The proof in \S\ref{sec:transfer} first combines finite sets of frames
over different fields. It then approximates each frame separately and
forces different approximations to the same ray to have the same colour.

\begin{corollary}\label{cor:real}
There is a totally real number field $M$ with a KS colouring and
$\chi(M)=4$. One may take $M$ over $\Q(\sqrt2,\sqrt5)$ as in
Theorem~\ref{thm:transfer}, with its dyadic place completely split.
\end{corollary}
\begin{proof}
The completion at this place is the quartic field above. Apply
Theorem~\ref{thm:transfer} to the singleton consisting of this place.
The local four-colouring restricts to $M$.
\end{proof}

\subsection*{Relation to earlier work}
For a nonisotropic vector $x$ the projection $xx^{\mathsf t}/(x\cdot x)$
can have entries in a field over which $x$ cannot be normalized.
Ben-Zvi, Ma and Reyes \cite{BMR} treat projections and more general
idempotents. For example, their Theorem~3.6 rules out a colouring of
all rank-one projections over $\F_5$, whereas the unit rays over $\F_5$
form five disjoint frames. Cortez, Morales and Reyes \cite{CMR} study
rational subrings. Coshida \cite{Coshida} colours rational directions
whose primitive squared norms are supported on $2$ and $3$, using a
tree for an arithmetic group at $3$. The tree used here is local at
$2$. A single unit ray determines a finite subtree, and the boundary
of that subtree controls which congruence subgroups can change its
colour. We use the standard geometry of quaternion orders
\cite{AS,Voight} and give the required lattice arguments below.

\section{Bounded frame functions when \texorpdfstring{$-1$}{-1} is a square}\label{sec:split}

\begin{theorem}\label{thm:split}
Let $K$ be an infinite field of characteristic different from two with
$i^2=-1$ in $K$. Suppose $f:\U(K)\to\R$ is bounded and
\[
          |f(u)+f(v)+f(w)-W|\le\varepsilon
\]
on all frames. Then
$\|f-W/3\|_\infty\le (185/3)\varepsilon$.
In particular every bounded real frame function of weight $W$ is
constant. This holds over $\Q(i)$ without any regularity hypothesis.
\end{theorem}

\begin{proof}
Subtract $W/3$ from $f$. Identify a unit ray with the two eigenlines
of the matrix
\[
 X(v)=\begin{pmatrix} v_3&v_1+i v_2\\ v_1-i v_2&-v_3\end{pmatrix}.
\]
Indeed $X(v)^2=(v\cdot v)I$ and
$\tr(X(v)X(w))=2v\cdot w$. Assigning eigenvalues $1,-1$ to two
different lines determines the matrix up to sign. Conjugation thus
allows every projective transformation of $\PP^1(K)$. The coordinate
frame corresponds to
\[
       \{\infty,0\},\qquad \{1,-1\},\qquad \{i,-i\}.
\]
Write $c(x)=f\{\infty,x\}$ and $h_a(x)=f\{x-a,x+a\}$ for $a\ne0$.
Translating and dilating gives
\begin{equation}\label{eq:star}
                  \|c+h_a+h_{ia}\|_\infty\le\varepsilon.
\end{equation}

Take a frame all of whose endpoints are finite, with pairs
$m_j\pm a_j$ for $1\le j\le3$. The midpoints can be chosen as
$(0,1,t)$ with $t$ outside any prescribed finite set. Indeed, the map
$z\mapsto1/(z-r)$ gives midpoints $-1/(2r),r/(1-r^2),-r/(1+r^2)$.
After an affine change their ratio of differences is
$((r^2-1)/(r^2+1))^2$, a nonconstant rational function.

We will use a mean $M$ on bounded functions on $K$ invariant under
all $x\mapsto ax+b$, $a\ne0$. To recall its existence, the compact
convex space of means has a common fixed point for the commuting
translations. For any finite list this follows by averaging over
boxes of powers and taking a limit, and compactness gives the full
list. Dilations preserve the resulting space of translation-invariant
means. Repeat the argument for the commuting dilations. Singletons
have mean zero since $K$ is infinite.

Averaging over all translates of the finite frame and its multiple
by $i$, then using \eqref{eq:star} for each half-difference, gives
$|3M(c)|\le5\varepsilon$. To recover a single value of $c$, we must
eliminate the three unknown functions $h_{u a_j}$. Four orientations
of the same frame do this.

Write $T_s h(x)=h(x+s)$, and let $A_j=T_{um_j}$, $B_j=T_{ium_j}$
for a fixed $u\ne0$. Multiplication by $1,-1,i,-i$ after dilation by
$u$ gives the following matrix of commuting operators, acting on the
column $(h_{ua_1},h_{ua_2},h_{ua_3},c)^{\mathsf t}$.
\[
 P_u=\begin{pmatrix}
 A_1&A_2&A_3&0\\
 A_1^{-1}&A_2^{-1}&A_3^{-1}&0\\
 B_1&B_2&B_3&\sum B_j\\
 B_1^{-1}&B_2^{-1}&B_3^{-1}&\sum B_j^{-1}
 \end{pmatrix}.
\]
The first two outputs have norm at most $\varepsilon$. By
\eqref{eq:star} the last two have norm at most $4\varepsilon$.
Every cofactor in the last column is a signed sum of six translations.
The adjugate identity therefore gives
\begin{equation}\label{eq:det}
                       \|(\det P_u)c\|_\infty\le60\varepsilon .
\end{equation}

Suppose first that the characteristic is different from five.
For a permutation $(a,b,d)$ of $(1,2,3)$ the corresponding part of
the determinant, up to the sign of that permutation, is
\[
 T_{u(m_a-m_b)}
 \sum_{j\in\{a,b\}}
       \left(T_{iu(m_d-m_j)}-T_{-iu(m_d-m_j)}\right).
\]
The resulting 24 translations $T_{\lambda u}$ have distinct
coefficients $\lambda$ for a suitable $t$. In fact the six oriented
differences of $0,1,t$ are distinct formal linear polynomials.
For a given first difference the four second differences are distinct.
An equality between two combined coefficients would require a relation
$A+iB=0$ on each coefficient of $1,t$, with integers $|A|,|B|\le2$.
For a nonzero pair the only possible odd prime divisor of $A^2+B^2$
is five. We may therefore avoid the finitely many specializations
causing a collision.

Fix one coefficient $\lambda_0$. Evaluate \eqref{eq:det} at
$x-\lambda_0u$ and average in $u$. One term is $\pm c(x)$.
Every other term averages to $\pm M(c)$, and the signs sum to zero.
Thus $|c(x)-M(c)|\le60\varepsilon$.

In characteristic five, $i=\pm2$ in the prime field. Choose
$t\notin\F_5$, and average each row over the five translations by
$\F_5 u$, writing bars for these averages. Since $m_1=0,m_2=1$,
subtracting the first two rows gives
$\|(1-T_{2tu})\bar h_{ua_3}\|_\infty\le2\varepsilon$.
The last two give
$\|(1-T_{2itu})(\bar h_{ua_3}+\bar c)\|_\infty\le8\varepsilon$.
Two applications of the first bound give
$\|(1-T_{2itu})\bar c\|_\infty\le12\varepsilon$.
Averaging in $u$ now leaves $(c(x)-M(c))/5$, since none of
$2it+j$, $j\in\F_5$, vanish.

In both cases the bound on $M(c)$ proves the assertion for $c$.
Moving either endpoint of an arbitrary pair to infinity proves it
for $f$.
\end{proof}

\begin{corollary}[A finite construction over the Gaussian rationals]\label{cor:gauss}
A finite uncolourable set over $\Q(i)$ can be specified using only
rational operations on pairs of projective points.
\end{corollary}
\begin{proof}
Here are finite instructions, independent of the invariant mean.
Use midpoints $0,9,25$ and half-differences $15,12i,20$, obtained from
the coordinate frame by $z\mapsto-60(1/(z-2)+1/4)$ and reordering.
In \eqref{eq:det} the 24 shifts are distinct. For a KS colouring put
$c(x)=f\{\infty,x\}-1/3$. We have
$\sum_\lambda s_\lambda c(x+\lambda u)=0$, $s_\lambda=\pm1$,
including at $u=0$ by cancellation. Fix $\lambda_0$.
For each of the other 23 coefficients $\lambda$, take a difference
in $(x,u)$ with step
\[
          \frac{h}{\lambda_0-\lambda}(-\lambda,1).
\]
This kills the $\lambda$ term and shifts the surviving argument by
$h$. Starting at $(x,0)$ gives $(T_h-1)^{23}c(x)=0$.
Apply this at $x+jh$, $0\le j\le9$. Modulo two,
$(T_h-1)^{32}=T_{32h}-1$ on integer-valued functions. The constants
drop out, so the two binary values at $x$ and $x+32h$ coincide.
Taking $h=1/32$ forces equality on $\{\infty,0\},\{\infty,1\}$.

Every use of the determinant expands by cofactors into translated
frames and \eqref{eq:star}. For $u=0$ no frames are needed.
A projective transformation takes the two indicated pairs to any
two different pairs sharing an endpoint. Apply the construction along
\[
 \{\infty,0\},\ \{\infty,1\},\ \{1,-1\},\ \{1,i\},\ \{i,-i\}.
\]
This forces equality on the three members of the coordinate frame.
\end{proof}

\section{Finite fields and reduction at odd primes}\label{sec:odd}
\begin{theorem}\label{thm:finite}
For finite fields a KS colouring exists precisely for
$q\in\{2,3,4,5,7,9\}$. Among these $\chi(\F_q)=3$ except for
$\chi(\F_4)=4$. In odd characteristic and for $q\ge19$ every real
function with constant frame sum is constant.
\end{theorem}
\begin{proof}[Proof in odd characteristic]
Put $\eta=1$ if $-1$ is a square and $\eta=-1$ otherwise. There are
$N=q(q+\eta)/2$ rays, each in $d=(q-\eta)/4$ frames.
Indeed, the circle $x^2+y^2=b$ has $q-\eta$ points for $b\ne0$
by factoring or taking norms, and $q+(q-1)\eta$ points for $b=0$.
Sum over the last coordinate and divide by two. For the frame count,
a unit vector extends to a frame by Witt cancellation, and four
choices of a perpendicular unit vector give the same frame.

Let $A$ be the adjacency matrix and $T$ the frame by ray incidence
matrix. Uniqueness of the third ray gives $T^{\mathsf t}T=dI+A$.
The rays are the points of $\PP^2(\F_q)$ of nonzero square norm
class. Include the other points temporarily. The symmetric matrix
$P_{xy}=\boldsymbol{1}_{x\perp y}$ on the whole plane, with loops,
satisfies $P^2=qI+\mathbf1\mathbf1^{\mathsf t}$ because two distinct
lines meet in one point. This is the usual orthogonal polarity matrix
\cite{PTT}. Extending a mean-zero function by zero gives
\begin{equation}\label{eq:gap}
       \|Tg\|_2^2\ge (d-\sqrt q)\|g\|_2^2
                 \quad(g\perp\mathbf1).
\end{equation}
The right side is positive for $q\ge19$. A zero frame sum implies
zero mean, so subtracting one third of the weight proves rigidity.

A KS class has size $N/3$, impossible for $q=11,13$.
For $q=17$ use the pairs of projective points in the preceding proof.
There are $q$ pairs through $\infty$. A pair of finite points is
perpendicular to precisely one of these, the pair through its midpoint.
Pairs through $\infty$ are mutually nonorthogonal. Sum the zero frame
sums of $g=f-1/3$ over all frames through these $q$ pairs. If their
$g$-sum is $s$, the result is $ds-s=0$. This forces $q/3$ selected
pairs through $\infty$, a contradiction. The same argument applies
whenever $\eta=1$, $d>1$ and $3\nmid q$.

For $q=3,5$ the frames are disjoint. For $q=7,9$ each ray lies in
two frames. The graph with frames as vertices and rays as edges is
cubic and bipartite. Here is a verification of the bipartition.
On an oriented frame take the spinor norm of the rotation carrying
the coordinate basis to it, in $k^\times/k^{\times2}$.
Under quaternion conjugation this norm is the reduced norm modulo
squares \cite{Voight}. The signed permutations of determinant one
are generated by quarter-turns, represented by $1+J$ about a coordinate
axis $J$, of norm $2$, a square in both fields. The value is therefore
well defined on unordered frames. The rotations about an axis contain
an element of nonsquare spinor norm, since the norm from
$k[X]/(X^2+1)$ is onto $k^\times$ on units. It exchanges the two
frames at the axis. Thus every edge crosses the bipartition.
Three successive perfect matchings by Hall's theorem give the colours.
Characteristic two is treated in \S\ref{sec:two}.
\end{proof}

\begin{proposition}[Reduction]\label{prop:reduction}
Suppose $K$ has a valuation with residue field $k$ of odd characteristic
in which $-1$ is not a square. Each orthogonality component of
$\U(K)$ admits a frame-preserving graph homomorphism to $\U(k)$.
\end{proposition}
\begin{proof}
If $a^2+b^2$ is integral, then $a,b$ are integral. Otherwise dividing
by the square of a coordinate of largest absolute value gives a square
root of $-1$ on reduction. Thus a unit vector with one integral
coordinate in any orthonormal basis has all coordinates integral.
Choose a frame at an initial ray. If a ray has integral coordinates
in this frame, so does every frame containing that ray, by applying
the observation to each old basis vector in the new frame.
Follow a path and reduce in the initial frame.
\end{proof}

\subsection*{A finite implication for nearly orthogonal pairs}
We need a way to make arbitrary colourings locally constant. It must
also work when an orthogonal pair is approximated at several places
at once. The following calculation uses the eight-ray configuration
of \cite{Clifton}.

\begin{lemma}\label{lem:gadget}
Suppose $a,h$ are unit vectors over a field of characteristic different
from two, $t=a\cdot h\ne0$, $t^2\ne1$. Choose $X$ and put $B=1-X$.
Assume $XB(X-t^2)\ne0$ and let
\begin{equation}\label{eq:Y}
           Y(B-Y)=\frac{t^2XB}{X-t^2}.
\end{equation}
If the field contains square roots of
\[
       X,\quad B,\quad Y,\quad 1-Y,\quad B-Y,\quad
       Z=XB+Y(B-Y),
\]
all nonzero, a finite set of frames forbids assigning $1$ to both
$a$ and $h$.
\end{lemma}
\begin{proof}
Write the roots in order as $x,\beta,y,\gamma,w,z$.
Equation \eqref{eq:Y} gives $t^2Z=X Y(B-Y)$, so choose signs with
$wxy/z=t$. It suffices by Witt extension to construct a pair of inner
product $t$, since its Gram determinant is $1-t^2$. Take
\[
\begin{aligned}
 a&=(0,0,1), & h&=(\beta,\beta X/z,wxy/z),\\
 b&=(1,0,0), & c&=(w^2,z,0)/(\beta\gamma),\\
 p&=(0,wy,-\beta x)/z, & d&=(0,\beta x,wy)/z,\\
 r&=\left(-\frac{wx}{\beta\gamma},
       \frac{w^3x}{\beta\gamma z},\frac{\gamma y}{z}\right),
       & s&=c\times r .
\end{aligned}
\]
The identities $Z=XB+w^2Y$ and $w^4+Z=B(1-Y)$ give unit vectors,
frames $(b,p,d),(c,r,s)$, and $a\perp b,c$, $h\perp p,r$.
For the last orthogonality use $s_2=-w^2y/(\beta z)$ and
$s_3=wx/z$ to get $d\perp s$. Complete all five pairs by cross
products. Two ones at $a,h$ would force ones at $d,s$.
\end{proof}

\begin{lemma}\label{lem:small}
Over any local field of characteristic different from two there is
a neighbourhood of zero such that two unit vectors whose inner product
belongs to it cannot both have value one. In odd residue characteristic
with $q\ge7$ one can take the whole maximal ideal.
\end{lemma}
\begin{proof}
Zero itself follows by completing the pair. Choose any fixed nonzero
$x$ sufficiently small that $B=1-x^2$ is a nonzero square. At $t=0$,
\eqref{eq:Y} has simple roots $0,B$. For $t$ close to zero the root
near zero satisfies $Y/t^2\to1$, and the other is $B-Y$.
The square classes are open. All six quantities of
Lemma~\ref{lem:gadget} are squares for either choice of root, since
$1-Y$ tends to $1$ or $X$ and $Z$ tends to $XB$.

For the last assertion take $x,\beta$ units with $x^2+\beta^2=1$.
They exist by the circle count, after omitting four points and lifting.
If $t\in\pi\OO\setminus\{0\}$, the root near zero has $Y/t^2\equiv1$
modulo $\pi$, and the same square tests hold by Hensel's lemma.
\end{proof}

In particular, in the coordinates of any frame, changing its first
ray by sufficiently small amounts in the other two coordinates
preserves its colour in the following sense. If the new ray is
selected, the other two old rays are excluded, so the first old ray
is selected. For two close frames apply this implication in both
directions. The size of the neighbourhood in the inner products is
independent of the frame. Each colour class of a proper three-colouring
obeys the same implication.

\begin{proof}[Proof of Theorem~\ref{thm:local} in odd residue characteristic]
When $q\equiv1\pmod4$, Hensel's lemma lifts $i$ and
Theorem~\ref{thm:split} applies. For $q=3,7$ use
Proposition~\ref{prop:reduction}. Otherwise $q\equiv3\pmod4$ and
$q\ge11$. Every residue frame lifts to an integral frame by lifting
its columns, orthogonalizing and taking square roots of units congruent
to one. Any specified integral unit lift of the first ray may be used.
Two such lifts of the same residue ray have equal value by
Lemma~\ref{lem:small}, using the other two columns of each frame.
A KS colouring would induce one on $\U(k)$, contrary to
Theorem~\ref{thm:finite}.
\end{proof}

\section{Dyadic fields and the subtree of a ray}\label{sec:dyadic}
Write $L/\Q_2$ for a finite extension, $q=2^f$ and $e=v(2)$.
The quaternion algebra $H=(-1,-1)_L$ identifies a vector with a pure
quaternion $J$ satisfying $J^2=-1$ for a unit vector. Orthogonal
vectors anticommute, and the third ray of a frame is represented by
$J_1J_2$. We use the local invariant and division algebra structure
theorems \cite[Chs.~13--14]{Voight}. The Hamilton algebra over $\Q_2$
has invariant $1/2$. Thus $H$ is division for $ef$ odd and is
$M_2(L)$ for $ef$ even.

\subsection*{Odd ramification index}
Suppose first that $e$ and $f$ are odd. In the division algebra
normalize $w=v\circ\Nrd$, take $\Pi^2=\pi$ and use the residue field
$\F_{q^2}$, on which conjugation by $\Pi$ induces $a\mapsto a^q$.
Since $(J-1)^2=-2J$, write $J-1=\Pi^e\alpha$ with $\alpha$ a unit.
Its reduction $a$ is unchanged by replacing $J$ by $-J$. Squaring
gives
\[
              a^{q+1}=\overline{-2/\pi^e}.
\]
For $J_3=J_1J_2$, the leading terms give $a_3=a_1+a_2$.
Hence $\eta=a_2/a_1$ satisfies
$(1+\eta)(1+\eta^{-1})=1$, or $\eta^2+\eta+1=0$.
Each frame is sent to a coset of the cube roots of unity. Colour the
three members of each coset differently.

We give the lattice description for the remaining cases.
The vertices of the Bruhat--Tits tree of $\PGL_2(L)$ are homothety
classes $[\Lambda]$ of $\OO$-lattices in $L^2$. The neighbours are
the $q+1$ lines of $\Lambda/\pi\Lambda$, represented by their inverse
images. Two classes have distance $b-a$ if their elementary divisors
have valuations $a\le b$ \cite[Ch.~23]{Voight}.

Now let $e=2n+1$ and $f$ be even. The element $Y=(J-I)/\pi^n$
satisfies an Eisenstein quadratic, so $\OO[Y]$ is the maximal order
of a ramified quadratic field. Its stable lattices are fractional
ideals, giving the endpoints of one edge. A frame has a common stable
lattice for the $Y_j$. Indeed $Y_j^2$ and $Y_2Y_1$ reduce by the
quadratic relations and
\[
 Y_1Y_2+Y_2Y_1=-\frac{2}{\pi^{2n}}I-\frac{2}{\pi^n}(Y_1+Y_2).
\]
Thus the algebra generated over $\OO$ is spanned by
$I,Y_1,Y_2,Y_1Y_2$, and its product with any lattice is stable.
Here $Y_3=Y_1+Y_2+\pi^nY_1Y_2$. At this vertex the reductions are
nonzero commuting nilpotents, hence have the same kernel. The three
edges coincide.

For each edge choose coordinates in which its endpoints are
$[\OO^2]$ and $[\OO\oplus\pi\OO]$. Write
\[
       Y=\begin{pmatrix}\pi a&b\\ \pi c&\pi d\end{pmatrix}.
\]
Then $\bar b\bar c=\overline{-2/\pi^{2n+1}}\ne0$. In a frame the
pairs $(\bar b,\bar c)$ add, as the product of two displayed matrices
contributes zero in these two positions after reduction.
Again the three $\bar b$'s form a coset of the cube roots of unity.
They are independent of sign. This proves the odd $e$ case.

\subsection*{Even ramification index}
Suppose $e=2n$ and $i\notin L$. Otherwise the split-field theorem
applies. Put $u=2/\pi^{2n}$. One can choose $a$ with $v(1+a^2)=\delta$.
Indeed the units are compact. Taking $a=1+\pi^n b$ with
$\bar b^2=\bar u$ gives $\delta\ge 2n+1$. Hensel's lemma gives
$\delta\le2e$. An even maximum $2j<2e$ would be improved by adding
$\pi^j b$ with $\bar b^2=\overline{(1+a^2)/\pi^{2j}}$.
Thus $D=\delta-e$ is odd or equals $e$.

Set
\begin{equation}\label{eq:z}
 Z_J=(J-aI)/\pi^n,\quad
 \tr Z_J=-2a/\pi^n,\quad \det Z_J=(1+a^2)/\pi^{2n}.
\end{equation}
Since $Z_{-J}=-Z_J-(2a/\pi^n)I$, the ring $\OO[Z_J]$ and the
reduction of $Z_J$ wherever integral depend only on the ray. Let $\mathcal B_J$ be the
subtree of lattices stable under $Z_J$.

\begin{lemma}\label{lem:branches}
The diameter of $\mathcal B_J$ is $D$. For odd $D=2l+1$ it consists
of the vertices at distance at most $l$ from an edge. For $D=e=2n$
it is a ball of radius $n$ about a vertex. At a leaf $c$ the reduction
of $Z_J$ is a nonzero nilpotent whose kernel points to the unique
neighbour inside $\mathcal B_J$. Every frame has a unique common
vertex of its three subtrees. This vertex is a leaf of each, and
each leaf of $\mathcal B_J$ occurs in this way.
\end{lemma}
\begin{proof}
With $E=L[J]$, the order is $\OO+\pi^l\OO_E$ for $l=\lfloor D/2\rfloor$.
In the odd case the characteristic polynomial of $Z_J/\pi^l$ is Eisenstein. In the even case it has
unit trace and separable irreducible reduction, since roots modulo
$\pi$ would lift to $L$. It therefore generates the unramified
maximal order. This is the quadratic defect computation for branches
of orders \cite[Lemma~3.2]{AS} in the coordinates \eqref{eq:z}.
For a stable $\Lambda$ we have
$\pi^l\OO_E\Lambda\subseteq\Lambda\subseteq\OO_E\Lambda$.
Maximal-order lattices give one vertex or the ends of an edge by
fractional ideals. Conversely a lattice within distance $l$ of such
a lattice is stable by the elementary divisor description. This
proves the shape. A scalar reduction stabilizes every neighbouring
line, and a nonzero nilpotent stabilizes exactly its kernel.

The common lattice argument above works for $Y_j=(J_j-I)/\pi^n$
also when $e=2n$. Here $Z_j-Y_j$ is an integral scalar since
$v(1-a)=n$, by $v(1+a^2)>e$. At a common vertex one has
\begin{equation}\label{eq:anticom}
     \bar Z_1\bar Z_2+\bar Z_2\bar Z_1=\bar u I .
\end{equation}
The same holds for each pair. The three nilpotents are nonzero with
different kernels. There is no common neighbouring vertex and the
subtrees are connected, proving uniqueness. Finally $E^\times$ acts
transitively on the leaves. A nonscalar reduction has a cyclic
vector, so any leaf lattice is $\OO[Z_J]b$ for a lift $b$ of this
vector. As $L^2$ has dimension one over $E$, the assertion follows.
Conjugating one frame containing $J$ gives the last statement.
\end{proof}

\section{Descent along the tree}\label{sec:tree}
For a vertex $c=[\Lambda]$ write $\KK_0(c)=\SL(\Lambda)$ and
\[
 \KK_m(c)=\{g\in\SL(\Lambda):g\equiv I\pmod{\pi^m\End(\Lambda)}\},
 \qquad m\ge1 .
\]
Write $gJ$ for the action by conjugation when it occurs as the
argument of a colouring. The crucial point is that the congruence
condition at one leaf can produce a larger change at another.

\begin{lemma}[Descent]\label{lem:descent}
Let $e$ be even, $i\notin L$, and suppose $D\ge2$ or $q\ge4$.
For every KS colouring $F$, ray $J$ and leaf $c$ of $\mathcal B_J$,
\[
                  F(gJ)=F(J)\qquad(g\in\KK_1(c)).
\]
\end{lemma}
\begin{proof}
The statement with $\KK_M$ in place of $\KK_1$ holds uniformly
for large $M$. Choose a frame at $c$ containing $J$. All three $J_j$
are integral at $c$, and the dot product of two corresponding vectors
is $-\tr(J_jJ_k)/2$. The cross inner products between different
columns of the old and moved frames have valuation at least $M-e$.
Lemma~\ref{lem:small} gives the assertion.

Suppose the statement holds at $m+1$, $m\ge1$. In coordinates at $c$,
\[
 \KK_m(c)/\KK_{m+1}(c)\ \simeq\
 V=\mathfrak{sl}_2(k),\qquad I+\pi^m X\mapsto\bar X .
\]
The two elementary root groups and the diagonal matrices
$\diag(1+\pi^m s,(1+\pi^m s)^{-1})$ give surjectivity.
For a frame at $c$, the functions $F_j(\bar X)=F(gJ_j)$ on $V$
sum to one. A translation leaving one of these functions invariant
removes all its Fourier coefficients at characters nontrivial on
that translation.

For a line $d$ over $k$ write $N_d$ for any nonzero nilpotent with
kernel $d$. Put $d_j=\ker\bar Z_j$. Each $F_j$ is invariant under
$kN_{d_j}$. In fact choose a second leaf $b$ of $\mathcal B_{J_j}$.
In coordinates adapted to the path from $c$ to $b$, their lattices are
$\OO^2$ and $\OO\oplus\pi^s\OO$, $s\ge1$, with $d_j=k(1,0)$.
The upper unipotent of parameter $\pi^m a$ belongs to $\KK_{m+1}(b)$.
This proves invariance at the origin. At $gJ_j$ use the leaf $gb$
and the conjugate of the same unipotent by $g$. This argument applies
to all the translations below.

\smallskip
\noindent\emph{When $D\ge2$, the scalar line $kI$ acts trivially as well.}
Write $p$ for the neighbour of $c$ in the subtree. Choose leaves
$b_1,b_2$ beyond $p$ in different directions with $b_2$ adjacent to
$p$. This is possible by Lemma~\ref{lem:branches}. If there is a
direction towards the centre, take $b_1$ farther along that branch.
In the basis at $c$ with first direction $k(1,0)$, the paths to
$b_\nu$ have primitive representatives $(1,t_\nu)$ with
$t_\nu\in\pi\OO$ and $v(t_1-t_2)=1$.
For $a\in\OO$ set
\[
 N(t)=\begin{pmatrix}-t&1\\-t^2&t\end{pmatrix},
 \qquad U(t,z)=I+zN(t),\qquad z=\pi^{m-1}a .
\]
Since the distance to each $b_\nu$ is at least two,
$U(t_\nu,\pm z)\in\KK_{m+1}(b_\nu)$ by the same upper unipotent
calculation in a basis starting with $(1,t_\nu)$.
The element $U(t_1,z)$ fixes all neighbours of $p$, being in
$\KK_m(p)$. It therefore fixes $b_2$. Put $U_1=U(t_1,z)$ and $U_2=U(t_2,z)$. First move $J_j$ by
$U_1$. The moved subtree still has the leaf $b_2$, so we may then
act by $U_1U_2^{-1}U_1^{-1}\in\KK_{m+1}(b_2)$. By induction both
moves preserve the value. Their composite is $U_1U_2^{-1}$.
The product lies in $\KK_m(c)$ because its linear term is
$z(N(t_1)-N(t_2))$, and $N(t_1)N(t_2)$ is divisible by $t_1-t_2$.
Modulo $\pi^{m+1}$ the quadratic term contributes at most an upper
off-diagonal entry, even at $m=1$. The two diagonal coefficients in
$V$ are both $\bar a\,\overline{(t_1-t_2)/\pi}$. The upper direction
already acts trivially, proving the scalar assertion.

\begin{figure}[h!]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\draw[very thick,blueink] (0,0)--(1.6,0)--(3,1.02);
\draw[very thick,blueink] (1.6,0)--(3,-1.02);
\draw[very thick,blueink,densely dotted] (3,1.02)--(4.25,1.02);
\foreach \x/\y/\l/\pos in {0/0/c/left,1.6/0/p/below,4.25/1.02/b_1/right,3/-1.02/b_2/below} {
 \fill[blueink] (\x,\y) circle (2.6pt) node[\pos=2pt] {$\l$};}
\node[above,text=rust] at (2.45,.72) {$(1,t_1)$};
\node[right,text=rust] at (2.9,-.54) {$(1,t_2)$};
\draw[->,rust,thick] (4.9,0)--(5.85,0);
\node[anchor=west] at (6.08,.85) {$v(t_1-t_2)=1$};
\node[anchor=west] at (6.08,.15) {$U_1,U_2\text{ have level }\ge m+1\text{ at } b_1,b_2$};
\node[anchor=west,text=sea] at (6.08,-.65) {$U_1 U_2^{-1}\equiv I+\pi^m(\alpha I+\beta E_{12})$};
\end{tikzpicture}
\caption{The two paths agree for one edge. Their difference produces
the missing scalar in $\mathfrak{sl}_2(k)$ at $c$. Here $U_\nu=U(t_\nu,z)$
and the last congruence is modulo $\pi^{m+1}$.}\label{fig:leaves}
\end{figure}

The images of $N_{d_j},N_{d_k}$ span $V/kI$ for $j\ne k$, since
their kernels differ (in a basis of the two kernels they are the two
off-diagonal units up to factors). Thus each nontrivial character
can occur in at most one $F_j$. Since their sum is constant it
occurs in none.

\smallskip
\noindent\emph{When $D=1$ and $q\ge4$, vary the frame through $J_1$.}
Write a nontrivial additive character of $V$ as
$(-1)^{\operatorname{Tr}_{k/\F_2}\ell(X)}$ for a nonzero $k$-linear
functional $\ell$. It is trivial on $kN_d$ exactly when
$\ell(N_d)=0$. In homogeneous coordinates $d=k(x,y)$ this is a
nonzero quadratic equation, since one may take
\[
                 N_d=\begin{pmatrix}xy&x^2\\y^2&xy\end{pmatrix}.
\]
There are at most two roots. If $d_1$ is one, avoid the other with
both remaining directions. Indeed the invertible matrices
$I+b Z_1$ at $c$, for $b\in\OO$, centralize $J_1$ and induce all
translations on the other $q$ directions. At most two translations
are forbidden. In this new frame the chosen character cannot occur
in either of the other two functions. The sum forces its coefficient
in the unchanged $F_1$ to vanish. This works for every character and
every ray, proving the induction.
\end{proof}

\subsection*{What happens inside the subtree}
Suppose $D\ge2$. At any vertex $p$ next to a leaf on the inside there
are at least two neighbouring leaves $c_1,c_2$. The groups
$\KK_1(c_1),\KK_1(c_2)$ generate $\KK_0(p)$.
Indeed in a basis adapted to these directions they contain respectively
the upper and lower unipotents with arbitrary integral parameter at
$p$. These generate $\SL_2(\OO)$ by row reduction. The conclusion
of Lemma~\ref{lem:descent} holds for every product of the groups
attached to the leaves of a fixed $J$. To see this, if $g$ has
already been applied, use $g\KK_1(c)g^{-1}$ at $gc$ to append a factor
on the right. Thus $F$ is invariant at $J$ under every such $\KK_0(p)$.

If $D\ge3$, there are two distinct such vertices $p,p'$. Their groups
generate $\SL_2(L)$. In coordinates along their path, $\KK_0(p)$
and $\KK_0(p')$ contain the usual Weyl matrix and its conjugate by
$\diag(1,\pi^s)$, $s=d(p,p')>0$. Their products give diagonal
translations with exponents $\pm s$. Conjugating the two integral
unipotent groups gives both full root groups. In a frame the quaternion
$(-1+J_1+J_2+J_1J_2)/2$ has norm one and cycles the rays by conjugation.
All three values would agree, which is impossible.

If $D=2$, the extension $E/L$ is unramified and the subtree has
one centre $p$ and radius one. Rays with the same centre are
conjugate under $\KK_0(p)$. Indeed maps intertwining their two
$E$-actions can identify their maximal-order lattices, and the
surjective norm on unramified units adjusts the determinant to one.
Thus a KS value depends only on $p$. A frame has centres at three
different neighbours of a vertex, and every such triple occurs since
$\PGL_2(k)$ acts transitively on ordered triples of distinct directions.
For $q>2$ any two neighbours can be compared using two others, forcing
equality. For $q=2$ colour the tree vertices so that every neighbourhood
is rainbow. Starting at a root, colour its neighbours bijectively and
at each subsequent vertex give its two children the two colours
different from its parent's colour. This proves the $D=2$ case.

\section{The Petersen graph and characteristic two}\label{sec:two}
For a field $k$ of characteristic two let $\mathcal H(k)$ have
vertices $k^2\setminus\{0\}$ and triples
\[
             \{v,w,v+w\}\qquad\text{with }\det(v,w)=1.
\]
There are two ways to obtain these triples. For unit vectors in
characteristic two the point $b=(1,1,1)$ is isolated, since
$v\cdot b=1$. Translation by $b$ identifies the other unit vectors
with the nonzero elements of $b^\perp$. On this plane the form is
nondegenerate alternating, and orthogonality before translation
becomes pairing one. In a symplectic basis these are the displayed
triples. The second occurrence is at a dyadic vertex.

\begin{lemma}\label{lem:char2}
For $|k|>4$ every bounded real function of constant triple sum on
$\mathcal H(k)$ is constant. For $k=\F_2$ there is one triple.
For $k=\F_4$ there are KS colourings, and the graph joining vertices
in a common triple has chromatic number four.
\end{lemma}
\begin{proof}
Subtract a third of the weight. Average the function after applying
$(x,y)\mapsto(x+ty,y)$ over $t$ using an additive invariant mean.
The average is a function $g(y)$ when $y\ne0$, and is the original
value on the punctured horizontal axis. For all distinct nonzero
$y,z$ we have
\[
                        g(y)+g(z)+g(y+z)=0,
\]
since the first coordinates can be chosen to make determinant one.
If $y,z,w$ are independent over $\F_2$, expand $g(y+z+w)$ in two
ways to obtain $g(y)=g(w)$. When $|k|>4$ any two distinct nonzero
elements are part of such a triple. Thus $g=0$, and the triples
meeting the horizontal axis force the original values there to be
zero. Change basis to cover every vertex.

For $k=\F_4$ use digits $0,1,2,3$ for $0,1,\omega,\omega^2$ with
$\omega^2+\omega+1=0$. Denote a column $(x,y)$ by $xy$.
The triples and their indices are given by
\begin{equation}\label{eq:petersen}
\begin{array}{c|ccc@{\qquad}c|ccc}
0&01&10&11&5&03&21&22\\
1&01&12&13&6&10&21&31\\
2&02&30&32&7&11&23&32\\
3&02&31&33&8&12&22&30\\
4&03&20&23&9&13&20&33
\end{array}
\end{equation}
Each column label occurs twice. Joining its two triples gives
Figure~\ref{fig:pent}. A perfect matching is exactly a KS class.
With the five spokes as reference, a perfect matching uses an odd
number of spokes. Three would require the two unused positions to
be adjacent on both cycles, which is impossible. Each choice of a
single spoke forces the other four edges by two paths of length three.
In each such case the complement consists of two pentagons, as is
seen by taking the spoke $0$--$6$ and rotating the indices in the
figure. Thus a partition into three matchings is impossible.

The spokes select $10,13,22,02,23$, one label on each line through zero. Transitivity of $\SL_2(k)$ on nonzero
columns allows any specified label in one specified subspace to be
selected. A proper four-colouring, injective also within each such
subspace, is given in lexicographic order $01,02,\ldots,33$ by
\begin{equation}\label{eq:four}
              0,1,2,\quad 1,2,1,2,\quad 0,3,0,3,\quad 2,0,0,3 .
\end{equation}
Each assertion can be read directly from \eqref{eq:petersen}.
\end{proof}

This finishes Theorem~\ref{thm:finite} and treats all infinite fields
of characteristic two. An isolated point imposes no condition on a
frame function.

\subsection*{The last dyadic case}\label{sec:finish}
Let $D=1$. At each vertex $c$ choose a basis. Each ray meeting $c$
has a label $v=(x,y)\ne0$ determined by
\[
          \bar Z_J=\sqrt{\bar u}\,N(v),\qquad
          N(v)=\begin{pmatrix}xy&x^2\\y^2&xy\end{pmatrix}.
\]
Existence and uniqueness follow from the off-diagonal entries and
nilpotence. The group $\SL_2(k)$ acts by its ordinary action on
columns, since $N(v)w=\det(v,w)v$. The label spans the direction of
the edge $\mathcal B_J$ at $c$. In \eqref{eq:anticom} the product sum
$N(v)N(w)+N(w)N(v)$ is $\det(v,w)^2 I$.
The off-diagonal entries of $\bar Z_3$ are the sums of the
corresponding entries of $\bar Z_1,\bar Z_2$, by $J_3=J_1J_2$.
Hence a frame at $c$ gives a triple in $\mathcal H(k)$.

For $q\ge4$ every KS colouring gives a KS colouring of
$\mathcal H(k)$. To prove this, fix one frame at $c$ and use its
orbit under $\KK_0(c)$. By Lemma~\ref{lem:descent} the value on the
orbit of one ray is a function of the acting element in $\SL_2(k)$.
The stabilizer of its label is the unipotent group in its direction.
This group lifts to elements preserving the value. At the
other endpoint $c'$ of the edge, $\KK_1(c')$ contains the integral
upper unipotents at $c$ in an adapted basis. The conjugation argument
of Lemma~\ref{lem:descent} again permits multiplication on the right.
The value therefore factors through the label on this orbit.

All three rays belong to this one orbit. Indeed the cyclic quaternion
used above has determinant one and permutes their three subtrees,
so it fixes their unique common vertex $c$. The action on determinant-one
bases is transitive, giving all the triples. The argument applies
to the three indicator functions of a proper three-colouring as well.
This proves nonexistence for $q>4$ and the lower bound four for $q=4$.

For the converse the labels at opposite ends of an edge must agree
on which rays are selected. In an adapted basis at the first end
the matrix has the form
\[
 Z_J=\begin{pmatrix}\pi a'&b\\ \pi c'&\pi d'\end{pmatrix},
 \qquad
 \bar b\,\bar c'=\overline{-\det Z_J/\pi}\ne0.
\]
At the other end the nonzero entry on reduction is $\bar c'$ in
the lower left. The labels at the two ends are thus related by a
fixed bijection of the nonzero columns in the respective directions.
Changing the chosen bases preserves this statement.

For $q=4$ start with the spoke matching at a root. On reaching
a new vertex choose a matching that selects the prescribed one of
the three labels on its incoming edge. Lemma~\ref{lem:char2} permits
this at every step. The resulting choices define a KS colouring
of all rays. The same construction with \eqref{eq:four} works for
four colours by permuting them to agree on the three distinct incoming
labels. For $q=2$ there is just one label per direction. A proper
three-edge-colouring of the cubic tree, constructed outwards from
a root, suffices. This completes Theorem~\ref{thm:local}.

\section{The dimension threshold for rational unit vectors}\label{sec:higher}
Write $\U_d(K)$ for the rays with a representative of squared
length one in $K^d$, for the sum of squares. A KS colouring takes
binary values summing to one on each complete orthonormal basis.
In characteristic different from two, Witt extension completes
every orthonormal set. Failure in dimension $d$ implies failure
in all larger dimensions. Indeed choose a selected coordinate
axis, restrict to a coordinate $d$-space containing it, and complete
with the remaining axes.
\begin{theorem}\label{thm:rational}
Over $\Q$ and over $\Q_2$, $\U_d$ admits a KS colouring exactly
for $d\le5$. In that range it admits a proper $d$-colouring.
For $d\ge6$ the obstruction holds over every field of characteristic
different from two. In dimension six the $126$ rays consisting of
the axes and the signed half-sums of four different axes suffice.
\end{theorem}

\subsection*{Six coordinates}
Suppose the first axis is selected. On any four coordinates the
eight half-sum rays split into two orthogonal bases, according
to parity of the number of minus signs. Complete by the two
remaining axes. Hence a support containing the first coordinate
has two selected rays, and any other support has none.

Partition the six coordinates into pairs $A,B,C$, with $1\in A$.
Write $X_s=e_i+s e_j$ for a pair $X=(i,j)$ and sign $s$.
Let $F_{XY}(s,t)$ be the sum of values on the two rays
$(X_s\pm Y_t)/2$. For any signs $s,t,u$ the three pairs of rays
in
\[
 F_{AB}(s,t)+F_{AC}(-s,u)+F_{BC}(-t,-u)=1
\]
form a basis. The last term vanishes. Varying $t$ shows
$F_{AB}(s,t)$ is independent of $t$.
The four rays counted by $F_{AB}(s,t)+F_{AB}(-s,-t)$ form a
basis on $A\cup B$, so this sum is one. Consequently the two
selected rays on $A\cup B$ have the same relative sign on $A$.
Pair coordinate one successively with each of the other three
coordinates of that support. The two selected rays agree in all
relative signs, which is impossible.

\subsection*{Five coordinates}
We prove the positive assertion over $\Q_2$ and restrict to $\Q$
and to lower dimensions. In the latter restriction all unused axes
are adjacent to every remaining ray and have distinct colours.
In the Hamilton division algebra $H$ write $N$ for reduced norm,
$w=v_2\circ N$ and $\mathfrak P^j=\{x:w(x)\ge j\}$.
The tree of integral balls $b+\mathfrak P^j$ at depths $j\ge0$,
ordered by containment at consecutive depths, has four children
per vertex since the residue field is $\F_4$.

Use stereographic coordinates on the sphere in $\Q_2\oplus H$,
with the north pole omitted. Anisotropy of $N$ gives a unique
parameter $b$ for every other point by the formulas
\[
 v_b=\left(\frac{N(b)-1}{1+N(b)},\frac{2b}{1+N(b)}\right),
 \qquad 1-v_b\cdot v_c=\frac{2N(b-c)}{(1+N(b))(1+N(c))}.
\]
Write $r_b=v_2(1+N(b))$. Send the pole and all points with
$r_b\le0$ to the root. For $r_b>0$ send the point to
$b+\mathfrak P^{2r_b}$. Antipodes give the same vertex since the
opposite parameter is $-b/N(b)$ when $b\ne0$, at $w$-distance
$2r_b$ for $r_b>0$. For $w(b)<0$ the opposite parameter has
positive valuation, and both give the root.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\coordinate (o) at (0,0);
\foreach \i/\l/\co in {0/1/Blue,1/2/Teal,2/3/Rust,3/4/Ink,4/5/Ochre}{
\coordinate (a\i) at (90+72*\i:1.58);
\draw[very thick,\co] (o)--(a\i);
\node[fill=\co,text=white,circle,inner sep=3pt,font=\small\bfseries] at (a\i) {\l};}
\node[circle,draw=Ink,thick,fill=white,inner sep=2pt] at (o) {$c$};
\draw[Ink!45] (2.03,-1.6)--(2.03,1.8);
\node[anchor=west,text=Blue,font=\bfseries] at (2.48,1.45) {One orthonormal basis in dimension five};
\node[anchor=west] at (2.48,.77) {The five balls have even depth.};
\node[anchor=west] at (2.48,.20) {$v_b\perp v_{b'}\ \Longrightarrow\ d(B_b,B_{b'})=2$.};
\node[anchor=west] at (2.48,-.44) {Their common neighbour $c$ has odd depth.};
\node[anchor=west] at (2.48,-1.08) {Its parent fixes one colour for this basis.};
\end{tikzpicture}
\caption{Five points at mutual distance two in a tree of branching
number four. At each odd vertex the four children receive the
colours other than the colour of the parent.}\label{fig:five}
\end{figure}

For perpendicular points the assigned vertices have distance two.
For the pole this follows from $N(b)=1$ on its equator. Otherwise
put $r=r_b\le s=r_c$. Orthogonality gives $w(b-c)=r+s-1$.
If $r\le0$, then $w(b-c)\ge r$, so $s\ge1$. Now $c$ is a unit.
If $r<0$ then $w(b)=r$, and if $r=0$ then $b$ is a nonunit
since every unit has odd norm. Thus $w(b-c)=r$ and $s=1$.
For $0<r\le s$ the common depth is
$\min(2r,w(b-c))$. When $s>r$ we must have $w(b-c)\le2r$.
Otherwise $N(b)-N(c)$ is divisible by $2^{r+1}$, by expanding
the norm and using $v_2(\operatorname{Trd}x)\ge\lceil w(x)/2\rceil$.
For $s=r$ the required inequality is immediate. The distance is
therefore $2r+2s-2(r+s-1)=2$. Figure~\ref{fig:five} now gives
the colouring and completes Theorem~\ref{thm:rational}.

The radius restriction matters. Cortez, Morales and Reyes
\cite[Corollary 7]{CMR} classify integer directions with a fixed
set of prime factors allowed in their squared norms in dimensions
four and five. Their sets for even support allow squared norm two.
Here the primitive squared norm must itself be a square.

\section{Four and five dimensions over local fields}\label{sec:four}
\begin{theorem}\label{thm:four}
Let $L$ be a nonarchimedean local field of characteristic different
from two. Its four-dimensional unit sphere admits a KS colouring
if and only if $L/\Q_2$ has odd degree and
\[
                         q\in\{2,8,32\}.
\]
In all these cases four colours suffice. In dimension five the only
field admitting a KS colouring is $\Q_2$, and five colours suffice.
\end{theorem}

We first record a uniform implication usable in any fixed dimension
at least three. A KS colouring takes the same ordered values on
a frame and on that frame multiplied on the right by an orthogonal
matrix sufficiently close to the identity, with the neighbourhood
independent of the frame and the colouring. Indeed for a change in
three columns this follows from Lemma~\ref{lem:small} in their span
if no outside ray is selected. Otherwise all three values vanish.
For the general case use successive plane rotations to clear entries
below the diagonal. Near the identity, each pivot has a square root
of the required sum of two squares close to one, and the finitely
many rotations tend to the identity.

The quaternion norm is the four-square form. If the quaternion
algebra is split the unit sphere before identifying signs is
$\SL_2(L)$. The algebra is split for odd residue characteristic
since $-1$ is a sum of two squares by the residue circle count
and lifting, and at even dyadic degrees by the invariant.
For any $g\in\SL_2(L)$, left multiplication by $g$ is an isometry.
Apply the uniform implication in the basis obtained from a fixed
quaternion basis by conjugation by $h$ and left multiplication by $g$.
It gives
\[
                 f(ghxh^{-1})=f(g)
\]
for every $x$ sufficiently near the identity in $\SL_2(L)$,
uniformly in $g,h$. Every elementary unipotent is conjugate to
one arbitrarily close to the identity by diagonal matrices. Since
they generate the group, $f$ would be constant.

\subsection*{Affine lines from a division algebra}
Suppose $e,f$ are odd, $q=2^f$, and use the division algebra notation
of \S\ref{sec:dyadic}. Write $k_2=\F_{q^2}$, $G=\{g:\Nrd(g)=1\}$,
$G_m=\{g\in G:w(g-1)\ge m\}$. These are normal subgroups of $G$.
The leading coefficient of $1+\Pi^m b$ embeds $G_m/G_{m+1}$
in the additive group of $k_2$ for $m\ge1$. The image is $k_2$
for odd $m$ and $k$ for even $m$. Indeed the trace of
$\Pi^{2j} b$ at level $j$ is the residue trace, and that of
$\Pi^{2j+1} b$ has valuation at least $j+1$, as is seen in the
unramified quadratic subfield decomposition. With this trace
condition the norm differs from one by an element of valuation
$\ge\lfloor m/2\rfloor+1$. Correct by a unit at that level in the
unramified subfield. Its norm map is onto at each positive level
by successive residue traces.

Every frame has representatives $g(1,J_1,J_2,J_3)$ as in
\S\ref{sec:dyadic}. Thus each coset of $G_e$ contains whole frames,
whose images in $G_e/G_{e+1}$ after choosing an origin are
\begin{equation}\label{eq:lines}
          x+a\F_4,\qquad a^{q+1}=c=\overline{-2/\pi^e}.
\end{equation}
All occur. Conjugating by a quaternion unit multiplies the three
leading terms by any factor of norm one, since those factors are
the $(q-1)$st powers in $k_2^\times$. The sign change lies in
$G_{2e}$. Any four-colouring of these affine lines therefore lifts.

\begin{lemma}\label{lem:aff}
For $q\ge8$ every KS colouring factors through these quotients.
\end{lemma}
\begin{proof}
Uniformity starts right invariance under $G_m$ for large $m$.
Suppose we have invariance at $m+1$ and $m>e$. Fix $g$ and vary
the origin to $gx$ for $x\in G_m/G_{m+1}$, using representatives.
The four functions $f(gxJ_i)$, with $J_0=1$, sum to one.
Conjugate the three pure units simultaneously by $1+\Pi^{m-e}b$.
The resulting change to argument $x$ for column $i>0$ at level
$m$ is
\[
                 \bar b^q a_i-a_i^{q^{m-e}}\bar b ,
\]
where $a_i$ is its leading coefficient at level $e$.
This follows by multiplying the two leading terms in the commutator.
Multiplication by $J_i^{-1}\equiv1\bmod\Pi$ leaves the difference
unchanged at level $m$.

Average the relation over $\bar b\in k_2$. For even $m$ each shift
ranges uniformly over $k$, and for odd $m$ over $k a_i$.
For a nontrivial additive character of $k_2$ there is just one
$k$-line on which it is trivial, by the trace pairing. The norm
shell in \eqref{eq:lines} meets each $k$-line once, and its triples
partition its $q+1$ members. Choose a triple missing the exceptional
line. Taking the given nonconstant Fourier coefficient kills all
three translated terms. In the even case the averaging already kills
all nonconstant coefficients. Thus $f(gx)$ is constant as a function
of $x$. This proves the induction.
\end{proof}

\subsection*{Counting the directions missed by a hyperplane}
If the lines in \eqref{eq:lines} have a KS colouring, a nonconstant
Fourier coefficient of its indicator has character
$x\mapsto(-1)^{\operatorname{Tr}_{k_2/\F_2}(\beta x)}$ that is
nontrivial on every direction. Indeed the sum on every translate
of each direction is one. Conversely, this condition says that
\[
               x\longmapsto\operatorname{Tr}_{k_2/\F_4}(\beta x)
\]
is a bijection on every such line, giving four colours.
Put $t=c\beta^{q+1}\in k^\times$. The number $Z$ of missed shell
elements, those with trace to $\F_4$ zero after multiplication by
$\beta$, satisfies
\[
 4Z=q+1-3K(t),\qquad
 K(t)=\sum_{x\in k^\times}(-1)^{\operatorname{Tr}_{k/\F_2}(x+t/x)}.
\]
To see the sign, all three nonzero multipliers in $\F_4$ have norm
one. The sum of the absolute trace character on the norm-$t$ shell
is $-K(t)$. For each nonzero trace $s$ to $k$ the roots of
$X^2+sX+t$ contribute two to the shell when irreducible and two
to the split count $x+t/x=s$ when split. At trace zero both counts
are one. Adding the two character sums thus gives zero.

The Hasse bound gives $|K(t)|\le2\sqrt q$. Indeed the nonsingular
cubic $Y^2+XY=X^3+tX$ has $q+1+K(t)$ points by putting $Y=Xy$
away from zero. Hence $Z>0$ for $q\ge128$. For $q=2,8,32$ one has
$Z=0$ with $t=1,1+\alpha,1$ respectively, where
$\alpha^3=\alpha+1$ in $\F_8$. For verification use
$K(1)=1$ over $\F_2$, and the Frobenius power sums with initial
values $2,-1$ and recurrence $s_j=-s_{j-1}-2s_{j-2}$ give
$K(1)=-s_5=11$ over $\F_{32}$. In $\F_8$ the seven nonzero terms
for $t=1+\alpha$ give five plus signs and two minus signs.
The norm is onto, so these choices are available for every $c$.
This proves the four-dimensional assertion.

\subsection*{The five-dimensional obstruction at larger residue fields}
By restriction it remains to exclude $q=8,32$.
Put $\omega=(1,1,1,1,1)$ and take the orthogonal complement
$W$ of $\omega$ in $\OO^5$. On $W$ the form $Q(x)=x\cdot x/2$
is integral, by eliminating the last coordinate. Its polar form
$B$ is unimodular since $\omega\cdot\omega=5$. The residual quadratic
space is nonsplit. Over $\F_2$ its only nonzero zeros have support
four, and extension of odd degree preserves the anisotropic plane
in a Witt decomposition (its binary polynomial stays irreducible).
The five vectors $x_j=e_j-\omega/5$ reduce to nonzero singular
vectors, with $B(\bar x_i,\bar x_j)=1$ for $i\ne j$.

Let $C$ be the group of integral isometries of $Q$ extended to fix
$\omega$, and $C_m$ its level-$m$ congruence subgroups.
Reduction maps onto the finite orthogonal group, also for the
stabilizer of $x_j$ mapping to the stabilizer of $\bar x_j$.
Moreover $C_m/C_{m+1}$ for $m\ge1$ identifies with the alternating
bilinear forms on $\bar W$, the stabilizer giving those annihilating
$\bar x_j$. Indeed the correction $I+\pi^m T$ changes the error in
the quadratic form at level $m$ by $B(z,Tz)$. The matrix of
$B(\cdot,T\cdot)$ can be prescribed arbitrarily, so every quadratic
error is removed, with kernel the alternating forms. To fix $x_j$
take it as the first basis vector and lift its image unchanged.
The first column of the correcting matrix must vanish, which allows
every error with zero first square coefficient. Completeness gives
the asserted lifts.

Restrict the colouring to frames $g(e_j)$ for $g\in C$.
We claim it factors through reduction. As before descend from
invariance at $m+1$ to invariance at $m$. Write the frame relation
at $g h$ as a sum of five functions of $h\in C_m/C_{m+1}$.
By the stabilizer calculation a nonzero frequency of the $j$th
function belongs to $\bar x_j\wedge\bar W$ in the dual, identified
via the absolute trace. Such a bivector specifies a plane through
$\bar x_j$. Keep $x_j$ fixed and change the other columns by an
integral isometry fixing it, writing the frames as $g h u(e_i)$.
For the same frequency to occur at another column its reduction
$\bar u\bar x_i$ must lie in this plane.

There are $q^2$ singular $y$ with $B(\bar x_j,y)=1$, one for each
point of the complementary anisotropic plane in a hyperbolic
decomposition. At most one is in the specified plane, since adding
$t\bar x_j$ changes the quadratic value by $t$. The residual
stabilizer is transitive on these $y$ by Witt extension and lifts
as above. Since $4/q^2<1$ one can avoid the plane in all four
columns. The frame relation therefore kills the chosen frequency
of the unchanged column. This completes descent. The stabilizer
surjectivity also makes the descended value depend only on the
singular vector, since two residual group elements with the same
image of $\bar x_j$ differ by its stabilizer. Permuting the five
coordinates identifies the functions for different $j$.

On the nonzero singular vectors let $A$ join $x,y$ when $B(x,y)=1$.
Its degree is $q^2$. By transitivity on ordered adjacent pairs,
averaging frames through a vector shows that the colouring minus
$1/5$ is an eigenfunction of eigenvalue $-q^2/4$. On the other hand
\[
 A^2=q^2 I+(q+1)\bigl(\mathbf J-\operatorname{blockdiag}\mathbf J\bigr),
\]
where $\mathbf J$ denotes all ones and the blocks are proportionality
classes. Distinct proportional vectors have no common neighbour.
Independent singular vectors span a hyperbolic plane since the Witt
index is one. The two pairing conditions specify the hyperbolic
part of a common neighbour, of nonzero quadratic value. The
anisotropic norm plane has $q+1$ representatives of the required
opposite value. On the mean-zero subspace every eigenvalue of $A$
has modulus at most $q$, contradicting $q>4$. This excludes the two larger residue fields.

\subsection*{Moving an equality to an exclusion}\label{sec:move}
It remains to settle $q=2$ with $e$ odd. The perpendicular space of
any unit vector is the quaternion division norm. This makes it possible
to replace a question about colours by a test on one square class.

For unit vectors $x,y$ put $r=x\cdot y$. If $r^2+s^2-1$ is a
nonsquare, there is a unit vector $z$ with
\begin{equation}\label{eq:move}
                       x\perp z,\qquad y\cdot z=s.
\end{equation}
Indeed the projection of $y$ to $x^\perp$ has norm $1-r^2\ne0$.
In $H$ we can give it scalar part $s$ by an isometry. Its pure
part must have norm $1-r^2-s^2$. The pure form represents every
negative of a nonsquare, since every quadratic extension embeds
in the local quaternion division algebra \cite[Ch.~13]{Voight}.
Witt extension now gives \eqref{eq:move}.

Write $E(s)$ if equal values are forced at inner product $s$, and
$B(r)$ if two ones are impossible at inner product $r$. The point of
\eqref{eq:move} is the implication
\begin{equation}\label{eq:EB}
 E(s),\qquad r^2+s^2-1\text{ nonsquare}
                         \quad\Longrightarrow\quad B(r).
\end{equation}
Conversely, if $t^2+\sum_{i=1}^4r_i^2=1$ and all four $B(r_i)$
hold, then $E(t)$ holds. Use a frame with first column $x$ in
which the other ray has coordinates $(t,r_1,\ldots,r_4)$.
Such a frame exists by Witt extension. Selecting the second ray
forces the first and we can interchange them.

The uniform implication at the start of this section gives $E(s)$
for $s$ sufficiently close to one. In fact the norm on $x^\perp$
is anisotropic, so the remaining four coordinates tend uniformly
to zero as $s\to1$. In the frame of $x$ a near-identity isometry
takes $x$ to the new vector, by composing the reflections in $x$
and their sum. We use also the elementary fact that a unit differing
from one by an element of odd valuation below $2e$ is nonsquare.
This follows by expanding $(1+u)^2$.
For $q=2$ a difference of valuation $2e$ is also impossible since
$u/2+(u/2)^2$ has zero residue when $v(u)=e$.

\begin{lemma}\label{lem:five}
For odd $e>1$ and $q=2$ the five-dimensional sphere has no KS
colouring. For $L=\Q_2$ every KS colouring is constant on each
fibre of the tree map in Figure~\ref{fig:five}.
\end{lemma}
\begin{proof}
Assume first $e\ge3$. For a large integer $j$ we have $E(s)$ for
some $s$ with $v(s^2-1)=2j+1$. This property descends to $j=e$.
Indeed \eqref{eq:EB} forbids all $r$ with $v(r)\ge j-e+1$.
If $2v(r)>2j+1$ the sum has odd valuation. Otherwise divide by
$r^2$ and use the odd difference below $2e$. For $j>e$ put
$u=\pi^{j-(e+1)/2}$. Then $v(u)\ge j-e+1$, and the vector
\[
             \big(\sqrt{1-2u^2},u,u,0,0\big)
\]
gives the next equality. The root exists by Hensel since
$v(2u^2)=2j-1>2e$. At $j=e$ all nonunits in $\OO$ are forbidden
inner products.

We need one unit inner product as well. Take $t=1+\pi^2$. There
are four elements $z_i$ of $\OO$ with
\[
 \sum z_i=\pi,\qquad \sum_{i<j}z_iz_j=1+\pi^2,
 \qquad \sum z_i^2=-2-\pi^2 .
\]
For the first two use $(1,b,0,\pi-1-b)$ and lift the simple root
$b=1$ modulo $\pi$ of the second equation. The third follows by
squaring. Thus $(t,\pi z_1,\ldots,\pi z_4)$ gives $E(t)$.
Now put
\[
      a=1+\pi,\qquad r=\frac{a^2-1}{a^2+1},
      \qquad h=\frac{2a}{a^2+1}.
\]
We have $v(1-r)=v(h)=e-2$. The number $r^2+t^2-1$ differs from
the unit square $(r+t-1)^2$ by $-2(r-1)(t-1)$ of valuation $2e$.
So $B(r)$ holds. The unit row $(r,h,0,0,0)$ now has every entry
forbidden. Complete this row to an orthogonal matrix. If the first
axis is selected no column can be selected, a contradiction.

Over $\Q_2$ start with $E(s)$ for $v(s^2-1)=2j$ at large $j$.
Equation~\eqref{eq:EB} gives $B(r)$ for $v(r)=j-1$ by the unit
square test at valuation two. For $j>2$ take $r=2^{j-1}$ and use
$(\sqrt{1-r^2},r,0,0,0)$ to descend. Thus $B(r)$ holds for all
even integral $r$. If $s$ is an odd unit, $1-s^2$ is divisible by
eight. In a sum of four squares of this norm all entries are even.
Indeed after making the entries primitive at two their squared
length has valuation at most two, by reduction modulo eight.
Consequently $E(s)$ holds for all odd units.
Two parameters in a common nonroot ball of depth $2r$ in
Figure~\ref{fig:five} have $w(b-c)\ge2r$, so their inner product
is odd. At the root replace parameters of negative valuation by
their antipodes. The remaining finite parameters have positive
valuation and the same conclusion follows, also for the pole.
\end{proof}

\begin{corollary}\label{cor:tree5}
On $\Q_2$ the incidence graph of the distinct five-element images
of frames and their vertex labels is a tree of degrees five and three
respectively. Every choice of labels meeting each such five-set once
lifts to a KS colouring, and all KS colourings arise this way.
Each extends to a proper five-colouring.
\end{corollary}
\begin{proof}
Two unit vectors have the same label precisely when their inner
product is odd. For the converse use $w(b-c)\ge r_b+r_c$ from
the stereographic formula. If $0<r_b<r_c$ this contradicts the
norm difference estimate in the proof of Theorem~\ref{thm:rational}.
For $r_b\le0<r_c$ we have $w(b-c)=r_b$. The pole is immediate.
Thus isometries preserve the equivalence relation.

At the root the perpendicular vectors have parameters $b$ of norm
one. They give twelve different labels, since the norm-one group
modulo $G_2$ has order $3\cdot4$ by \eqref{eq:lines} and the
preceding filtration calculation. They are the four children of each of the three
nonzero residue classes at depth one. Every five-set in the image is the entire neighbourhood of its
odd centre. Each of these twelve labels occurs with the root in
a frame, hence there are three five-sets at the root and the same
holds everywhere by transitivity. The incidence graph lies in the
tree of balls, so has no cycles.

For connectedness we give an argument which works over every odd
degree dyadic field. If $r=x\cdot y$ and $r^2-1$ is nonsquare,
\eqref{eq:move} with $s=0$ gives a common neighbour. If $r=\pm1$
the rays coincide. Otherwise write $r^2-1=b^2$ and take $s=2b$.
Since $5$ is nonsquare in odd degree, \eqref{eq:move} applies.
The new pair $z,y$ has inner product $s$. When $v(r)<0$, the valuation increases by $e$. Iterate until $r$ is integral.
In the integral case $v(s)\ge e$, and $s^2-1$ differs from $-1$
by a term of valuation at least $2e$. Hence it is nonsquare since $-1$ differs
from one at the odd level $e$. This proves connectedness.
On the incidence tree start with the prescribed selected colour.
At each new five-set distribute the other colours bijectively,
respecting the selected label and the already coloured parent.
\end{proof}

\section{Two equal values and the number of rational colourings}\label{sec:seed}
We use the sum of four squares in this section. The following
finite implication will give an open subgroup in the next section.
All counting arguments are specified below by finite recursions.

\begin{lemma}\label{lem:seed}
In characteristic zero, every KS colouring in dimension four
takes equal values on unit vectors of inner product $11/21$.
\end{lemma}
\begin{proof}
Take all integer vectors of length $21$ in four dimensions, with
first nonzero entry positive. Divide by $21$ when reading them as
unit vectors. With $(0,0,0,21)$ selected, the two choices
\[
                (0,11,16,8),\qquad (0,8,11,16)
\]
are each impossible. Here are the details of a small enumeration.
Generate the list in lexicographic order from $[-21,21]^4$ by
the norm and sign tests. For each increasing triple of mutually
perpendicular entries append every later entry perpendicular to all
three. Sort the resulting frames lexicographically. Use this recursion
on lists of frames, keeping their original order.
\begin{quote}\small
To select a ray delete every frame containing it and remove all rays
from these deleted frames from the surviving frames. A required
selection already ruled out gives a conflict. An empty frame gives
one conflict. An empty list gives a solution. Otherwise branch over
the members of the first shortest surviving frame, selecting one
in each branch. Add the counts.
\end{quote}
For the two initial selections in each test this gives
\[
\begin{array}{rrrrr}
\toprule
\text{last entry}&\text{rays}&\text{frames}&\text{conflicts}&\text{solutions}\\
\midrule
8&2964&7257&8&0\\
16&2964&7257&9&0\\
\bottomrule
\end{array}
\]
Each step is necessary or branches over all choices. In particular
the calculation uses complete bases only.

By Witt extension the exclusions hold at either of the two inner
products over any field of characteristic zero, since the two-vector
Gram matrices are nonsingular. With the last axis selected, take a
basis with last row $(0,8,16,11)/21$. Only the last column can be
selected. Witt extension again gives the asserted implication for
every pair, and interchanging the two vectors gives equality.
\end{proof}

\subsection*{The number of assignments}\label{sec:count}
\begin{theorem}\label{thm:count}
The unit spheres in four dimensions over $\Q$ and $\Q_2$ each have
precisely
\[
              96^3=884736\quad\text{KS colourings}
              \qquad\text{and}\qquad
              4896^3\quad\text{proper labelled four-colourings}.
\]
Restriction from $\Q_2$ gives bijections in both cases. Every KS
colouring occurs as a colour class. On each of the three components
there are exactly $128$ equivalence classes of rays under agreement
in every KS colouring.
\end{theorem}
\begin{proof}
We prove the local assertion first. The global bijection and
component assertion follow from Theorem~\ref{thm:fixed} and
Proposition~\ref{prop:connected} below. In the notation of
\S\ref{sec:four}, define $N$ to consist of all $h\in G$ for which
$f(gh)=f(g)$ for every $g$ and every KS colouring. This is a closed
subgroup by local constancy. It is invariant under conjugation by
$H^\times$, since conjugation is an isometry. By Lemma~\ref{lem:seed}
it contains
\[
                     h=-(11+8i+16j)/21 .
\]
We claim that $G_6\subseteq N$. First $w(h-1)=6$, so $h$ accounts
for the single nonzero coefficient at level six. Permuting
$i,j,k$ cyclically in $h$ and dividing by $h$ gives at level seven
the leading terms of $8(i-j)$ and $8(i-k)$ up to units of the base
field. They span $\F_4$ since the leading terms of $i-1,j-1,k-1$
are the three different nonzero elements. At every $m>7$ use a
commutator of one of these level-seven elements with
$1+\Pi^{m-7}b$. The computation of Lemma~\ref{lem:aff}, with
seven in place of $e$, gives all of $\F_2$ at even levels and
the line through the chosen coefficient at odd levels. Together
the lines span. Successive approximation and closedness prove
the claim.

Consider the component $G_1$. In the standard quaternion coordinates
the maximal order over $\Q_2$ is the Hurwitz order
$\Z_2^4+\Z_2(1,1,1,1)/2$. Indeed each element of this order has
integral norm, and reducing a primitive four-square sum modulo
eight gives the reverse inclusion. Its integral-coordinate
norm-one elements constitute $G_1$. They have one odd entry,
so they differ from one by an element of even norm. Conversely
an element with all four coordinates half-integral has odd norm
difference from one, by subtracting twice its scalar part from two.
The $G_6$ relation is congruence modulo eight times the maximal
order, since $\Pi^6=8$. Thus the labels are obtained as follows.
\begin{enumerate}
\item Take the $256$ vectors in $\{0,\ldots,7\}^4$ with squared
norm one modulo $16$. Label each by the lexicographically least
of its four images under negation and addition of $(4,4,4,4)$
in the ambient module modulo eight. There are $128$ labels.
\item From the original vectors take all quadruples with distinct
entries and pairwise dot products zero modulo eight. Replace by
the labels, sort and discard repeated frames. This gives $512$
frames.
\end{enumerate}
Each quadruple lifts. If the dot products vanish modulo $2^m$ and
the norms equal one modulo $2^{m+1}$, add $2^m$ times an integral
matrix to the columns. Modulo two the columns are a permutation
matrix. The diagonal entries in this basis can therefore correct the
next norm bits, and one entry in each opposite pair can correct the
next dot product bit. Quadratic errors vanish at these precisions
for $m\ge3$. Iteration gives the required lift. Every label occurs.

Run the recursion of Lemma~\ref{lem:seed} without initial choices,
recording each solution as a set of selected labels. To count
partitions choose the least unused label, branch over the recorded
sets containing it and disjoint from the sets already chosen, and
stop when all labels are covered. The counts are
\[
\begin{array}{rrrrr}
\toprule
 \text{sets}&\text{size of each}&\text{distinct incidence columns}&
 \text{partitions}&\text{labelled partitions}\\
\midrule
 96&32&128&204&4896\\
\bottomrule
\end{array}
\]
Here incidence columns record membership of a label in the $96$
sets. The numbers of sets occurring in $4,8,10,22$ partitions are
$8,72,12,4$, respectively. This also verifies extendibility. The
three cosets of $G_1$ are isometric and have independent choices.
\end{proof}

\section{A local criterion over the original number field}\label{sec:fixed}
The four-dimensional sphere is a group. Two different kinds of
path on this group have a useful normality property. One joins
orthogonal points, and the other joins points which every colouring
must identify. In either case a single noncentral step makes the
subgroup open in a topology coming from finitely many completions.

Let $K$ be a number field and $S$ the set of dyadic places $v$ of
odd local degree. Put $H=(-1,-1)_K$, $G=\SL_1(H)$ and $G_v=G(K_v)$,
writing $G(K)$ for the global points. Thus $S$ is exactly the set
of finite places where $H$ is division. We use the Margulis--Platonov
theorem for norm-one groups, due to Segev and Seitz in the general
division algebra case, in the form of \cite[p.~295]{Rap}. If $H$ is division,
every noncentral normal subgroup of $G(K)$ is the inverse image of
an open normal subgroup of $\prod_{v\in S}G_v$. In the split case
$S$ is empty and the corresponding assertion follows from simplicity
of $\mathrm{PSL}_2(K)$ and perfectness of $\SL_2(K)$. Weak approximation
for the unit quadric follows from stereographic projection. In
particular $G(K)$ is dense in this product.

\begin{proposition}\label{prop:connected}
The connected components of the four-dimensional orthogonality
graph over $K$ are the fibres of
\[
     G(K)/\{\pm1\}\longrightarrow
          \prod_{v\in S}G_v/G_{v,e_v},\qquad
     \#\text{components}=\prod_{v\in S}(q_v+1)q_v^{3(e_v-1)/2}.
\]
Here $G_{v,m}$ denotes the filtration of \S\ref{sec:four}. In
particular each of the three sets of Mushtari
\cite[Proposition~4 and final question]{Mus} is connected.
\end{proposition}
\begin{proof}
A step from $g$ goes to $gJ$ for a pure quaternion $J$ of norm one.
The subgroup generated by all such $J$ is normal, contains $-1$,
and is noncentral. Its closure in the product is the product of
the local groups generated topologically by the pure steps, as
we now check. The pure norm-one quadric also satisfies weak
approximation. We may therefore multiply one pure step by the
inverse of another, holding their components equal everywhere
except at one chosen place.

All pure steps there lie in $G_e$ and their leading coefficients
run over $a^{q+1}=c$ as in \eqref{eq:lines}. Their differences
span $\F_{q^2}$ over $\F_2$. Indeed each coefficient is the sum
of the two others in its triple, and the span of the norm-one
roots of unity is a field. No proper subfield has $q+1$ nonzero
elements. At levels $m>e$ commute pure steps with $1+\Pi^{m-e}b$,
giving differences of two pure steps in multiplicative notation.
As in Lemma~\ref{lem:aff} these generate every successive quotient,
including when $q=2$. This proves that the closure is precisely
$\prod G_{v,e_v}$. The normal subgroup theorem identifies its
inverse image with the original subgroup, since an open subgroup
is closed and the diagonal image is dense. The index follows from
the alternating quotient sizes $q^2,q$.

For $K=\Q$, $G_1$ consists of integral dyadic coordinates, the first
set in Mushtari's decomposition. The other two sets are its
orthogonal images. Each is connected since the first is.
The assertion holds for unit vectors as well as rays because
antipodes have a common neighbour.
\end{proof}

\begin{theorem}\label{thm:fixed}
Let $K$ be a number field. In dimension four a KS colouring exists
if and only if some $v\in S$ has $q_v\in\{2,8,32\}$. In dimension
five it exists if and only if some $K_v=\Q_2$. In both dimensions
every KS colouring extends to a proper colouring with as many colours
as the dimension.

In dimension four the choice of a place and of a local KS colouring
can be made independently on each component. These are all the
colourings. In dimension five every colouring is the restriction
of a colouring at a single place with $K_v=\Q_2$.
\end{theorem}
\begin{proof}
First work in dimension four. The subgroup of right translations
preserving all KS colourings is normal, since left and right
translations are isometries. Lemma~\ref{lem:seed} puts the noncentral
element $(11+8i+16j)/21$ in this subgroup over every $K$.
If $S$ is empty the subgroup is the whole group, which rules out a
colouring. Otherwise all colourings factor through a common finite
quotient of $\prod_{v\in S}G_v$. In particular each extends uniquely
to a continuous binary function on the product.
It satisfies the basis rule for any tuple of local frames by weak
approximation for orthogonal matrices. For this approximation use
the Cayley parametrization of the special orthogonal group, as in
\S\ref{sec:transfer}, initially for tuples of positively oriented
frames. At one place, denote by $d_i$ the change of the value of
column $i$ on reversing its sign there. Reversing any two signs at
that place gives $d_i+d_j=0$ for $i\ne j$, so each change is zero.
Every tuple of vectors occurs on oriented frames. Consequently the
extension descends to local rays independently in all factors.

On any product of components, Lemma~\ref{lem:product} now forces
dependence on one factor. The same proof works in every dimension
at least three, by transposing two entries of a permutation diagonal.
By the local calculation in Proposition~\ref{prop:connected} each
component in dimension four is a coset of $G_e$ modulo signs. All
are isometric, so a colouring of one gives a colouring of the whole
local sphere. Theorem~\ref{thm:four} gives the required list.
Conversely all the indicated componentwise choices work since
every frame lies in one component. For every global KS colouring
$f$ the functions
\[
                     f(g),\quad f(ig),\quad f(jg),\quad f(kg)
\]
partition the rays, since the four arguments form a frame.
All four functions are KS colourings. This proves extendibility,
and proves the bijections asserted in Theorem~\ref{thm:count} by
density and local constancy.

\smallskip\noindent\emph{Passing to dimension five.}
A KS colouring restricted to a four-space spanned by four columns
of a frame is either zero or a KS colouring. Thus the same
neighbourhood of the identity obtained in dimension four works
in every such four-space. We may assume $S\ne\varnothing$ by
restriction. We claim that in dimension five every colouring
extends to a locally constant function on the product of the unit
spheres at $S$.

First there are neighbourhoods of one at $S$ such that unit vectors
$x,y$ of inner product $s$ have equal values if
\begin{equation}\label{eq:threecondition}
     s\text{ belongs to these neighbourhoods},\qquad
     s^2-1\text{ is nonsquare at every }v\in S .
\end{equation}
Indeed $1-s^2$ is a sum of three squares over $K$. At the places
in $S$ use the pure quaternion criterion, at the other finite
places the pure form is isotropic, and at every real place use
Cauchy--Schwarz. Apply Hasse--Minkowski. In the resulting
four-dimensional model the vectors may be taken to be
$1$ and $s+ai+bj+ck$. At the places in $S$ this quaternion is
uniformly close to one since its difference from one has norm
$2(1-s)$. Embed the model into five coordinates and use Witt
extension and the four-dimensional conclusion.

Now fix a local unit vector $u_v$ at each $v\in S$. Choose a
second local unit vector $z_v$ such that $u_v\cdot z_v$ satisfies
the open conditions \eqref{eq:threecondition}. One can take
$1+\pi_v^m$ for that inner product with $m$ arbitrarily large
and $m+e_v$ odd. The remaining four coordinates exist by
surjectivity of the quaternion norm. Approximate all $z_v$ by
one global unit vector $z$. Every global ray sufficiently close to
the tuple $(u_v)$ now has the same value as $z$. Weak approximation
of the unit quadric therefore gives the claimed extension, well
defined on overlaps by density.

The oriented frame and sign argument applies again. The local
five-dimensional graphs are connected by the proof of
Corollary~\ref{cor:tree5}. Hence the product has only one component,
and the colouring comes from a single factor. Theorem~\ref{thm:four}
and Lemma~\ref{lem:five} leave only $\Q_2$. Conversely any such
place works, and Corollary~\ref{cor:tree5} gives extendibility.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{main:dim}]
A colouring at any completion restricts to $K$. The archimedean
places contain the real obstruction of \cite{KS}, which persists
in higher dimensions by restriction to three coordinates containing
a selected axis. For dimensions four and five combine
Theorems~\ref{thm:four} and~\ref{thm:fixed}. Theorem~\ref{thm:rational}
rules out every larger dimension. A proper $d$-colouring always
gives a KS colouring by taking one class.
\end{proof}

\begin{corollary}\label{cor:card}
In dimension four a number field has only finitely many KS
colourings. In dimension five a colourable number field has
$2^{\aleph_0}$ KS colourings.
\end{corollary}
\begin{proof}
In four dimensions all colourings use one common finite quotient.
In five, the tree in Corollary~\ref{cor:tree5} allows independent
choices whenever the incoming label is unselected. There are
infinitely many such choices on disjoint branches. Distinct
assignments remain distinct on restriction by density and local
constancy. The field is countable.
\end{proof}

\subsection*{Counting over a number field}
The local criterion also gives a finite calculation of both numbers
of colourings for any given number field. The local counts at residue
orders eight and thirty-two have particularly simple forms.

\begin{theorem}\label{thm:fieldcount}
Let $a$ be the number of components in Proposition~\ref{prop:connected}.
For $v\in S$ let $b_v,l_v$ count the KS colourings and the labelled
proper four-colourings of one local component. The corresponding
numbers on the four-dimensional sphere over $K$ are
\[
                      \left(\sum_{v\in S} b_v\right)^a,
               \qquad \left(\sum_{v\in S} l_v\right)^a .
\]
The nonzero summands are given by
\[
\begin{array}{lrrl}
\toprule
 K_v& b_v&l_v&\text{description of a KS choice}\\
\midrule
 \Q_2&96&4896&\text{Theorem~\ref{thm:count}}\\
 q=8&576&55296&\text{a Latin square of order four}\\
 q=32&44&264&\text{an affine hyperplane over }\F_4\\
 q=2,\ e>1&\multicolumn{2}{c}{\text{finite enumeration}}&
      \text{a subset of }G_e/G_{7e}\text{ invariant under sign}\\
\bottomrule
\end{array}
\]
In the last row impose one selection on each projected frame.
\end{theorem}
\begin{proof}
On a product of components the chosen factor in
Theorem~\ref{thm:fixed} is unique, since each choice is nonconstant.
Two colour classes of a proper colouring must use the same factor,
since otherwise they intersect. Distinct choices remain distinct on
the global points by density. The product formula follows.

In \eqref{eq:lines} at $q=8$ the three directions span the space
of dimension three over $\F_4$. Indeed after scaling, their nonzero
vectors are the ninth roots of unity. The binary span is a field
and no proper subfield contains them. Thus we may use them as
coordinate directions. A set meeting each coordinate line once
is the graph of a Latin square. To check the two familiar small
counts, retain the ordered quadruples of permutations of four symbols
with all four columns permutations. There are $576$. Partition the
$64$ cells of the cube by their graphs, branching on the first
unused cell as in Theorem~\ref{thm:count}. There are $2304$
partitions, giving $24\cdot2304$ labelled Latin cubes.

At $q=32$ the possible nonconstant characters in a KS indicator
come from just one norm shell. Indeed $K(t)=11$ occurs only at
$t=1$. For a direct check, reduce modulo $X^5+X^2+1$ and sum the
$31$ signs in \S\ref{sec:four} for each nonzero $t$, using
$x^{-1}=x^{30}$. The values $-9,-5,-1,3,7,11$ have multiplicities
$5,5,5,10,5,1$ respectively. Thus every nonzero frequency in
the support has norm $1/c$.

Here the restriction to binary values matters. Two distinct points
$u,v$ of the shell are determined up to order by their sum $s$.
Indeed the equations for $u$ and $s+u$ give
\[
                 N(u/s)=1/(cN(s)),\qquad
                 \operatorname{Tr}_{k_2/k}(u/s)=1,
\]
where $N$ is the finite field norm. If $u,v$ both occur, so does
$s$. Otherwise the Fourier coefficient at $s$ of the square of
the indicator is twice the product of their nonzero coefficients,
contradicting idempotence. Since $s$ belongs to the same shell,
$v/u$ is a root of $X^2+X+1$. There must be at least two nonzero
frequencies, since a single nonconstant binary character would give an indicator
of mean zero, one half or one instead of one quarter. Thus the
nonzero support is precisely one triple $u\F_4^\times$.

The function consequently factors through
$x\mapsto\operatorname{Tr}_{k_2/\F_4}(ux)$ and selects one fibre.
All four fibres work by the trace test of \S\ref{sec:four}.
There are $33/3=11$ choices of kernel. Fibres for different kernels
intersect, so a proper colouring uses one kernel, giving $11\cdot24$
possibilities.

Finally suppose $q=2$ and $e>1$. The proof of
Theorem~\ref{thm:count} still puts the ratios of cyclic conjugates
of $h$ to $h$ in the invariance group. Their leading coefficients
now occur at $7e$, because $w(8)=6e$ and $w(i-j)=e$.
They span $\F_4$ by the same argument at level $e$. The commutator
argument at every subsequent level, starting with the odd level
$7e$, gives $G_{7e}$ in the invariance group.

For explicit enumeration take the maximal order modulo $\pi^{4e}$.
Reduce its units of norm one modulo $\pi^{4e}$ further to level
$7e$ in the division valuation. These give all norm-one classes,
since a norm error at $\pi^{4e}$ can be corrected in the unramified
subfield at that level. Use classes congruent to one at level $e$.
For each such $g$ list the translates by $g$ of all conjugates of
$(1,i,j,k)$, identifying signs. For conjugation it suffices to take
a unit or $\Pi$ times a unit, since $\Pi^2$ is central. The reductions
determine these actions at level $7e$. Every orthonormal triple in
the pure space, after signs, comes from a conjugation, since its
first two entries give new quaternion generators and every algebra
automorphism is inner. Thus these are precisely the projected
frames. Enumeration as in Theorem~\ref{thm:count} finishes the proof.
\end{proof}

\subsection*{Examples}
A quadratic field admits a colouring in dimension four or five
precisely when $2$ splits. In that case the number of KS colourings
in dimension four is $192^9$. Both places give $96$ choices on
each of the nine components.

Over fields of odd degree the first impossible dimension is always
four, five or six. Indeed some dyadic place has odd degree, so
Theorem~\ref{thm:local} gives three colours. For fields in which $2$ is inert we obtain
\[
\begin{array}{lccc}
\toprule
 \text{defining polynomial}&q&
 \text{KS colourings in dimension four}&
 \text{first impossible dimension}\\
\midrule
 X^3+X+1 &8&576^9&5\\
 X^5+X^2+1&32&44^{33}&5\\
 X^7+X+1&128&0&4\\
\bottomrule
\end{array}
\]
The reductions are irreducible. One need only test for roots in
$\F_2$ for the cubic, also in $\F_4$ for the quintic, and also in
$\F_8$ for the septic. For first impossible dimension six one can
take $\Q$, or any number field with a dyadic place of degree one.

\subsection*{Algebraic extensions of arbitrary degree}
\begin{corollary}\label{cor:infinite}
Let $E/\Q$ be algebraic, possibly infinite. In dimension five
colourability is equivalent to an embedding $E\hookrightarrow\Q_2$.
Each KS colouring is induced by a unique such embedding and a
unique KS colouring over $\Q_2$. In dimension four the criterion
is an embedding into $\overline{\Q}_2$ for which every finite
subextension of $E$ generates over $\Q_2$ a field of odd degree
and residue order $2,8$ or $32$. In both dimensions each KS
colouring extends to a proper colouring with $d$ colours.
\end{corollary}
\begin{proof}
For each finite subextension the allowed embeddings form a finite
set. The conditions pass to smaller subfields, and every finite
list of subfields is contained in their compositum. Compactness
of the product of the finite sets gives a compatible family if
each set is nonempty. By Theorem~\ref{thm:fixed} this is necessary
for a colouring, and it suffices since every finite list of frames
is defined in one finite subextension. The same compactness argument
on the finite colour sets gives extendibility with a prescribed
binary class, including every orthogonal pair among the constraints.

In dimension five, on each finite subfield the embedding inducing
a prescribed colouring is unique. Distinct embeddings into $\Q_2$
give inequivalent places, and weak approximation would allow
independent choices of two opposite values. At the chosen place
the local colouring is unique by density and local constancy.
On restriction both the embedding and the local colouring therefore
agree, which proves the stronger assertion.
\end{proof}

\section{Finite fields in every dimension}\label{sec:finiteall}
Dimension one consists of one ray. In dimension two the perpendicular
involution pairs the unit rays without fixed points in any characteristic.
\begin{theorem}\label{thm:finiteall}
For $d\ge4$ the finite fields admitting a KS colouring are exactly
$\F_2,\F_3$ when $d=4,5$. There are none for $d\ge6$.
In the positive cases $d$ colours suffice.
\end{theorem}
\begin{proof}
By restricting to a coordinate subspace containing a selected
axis, the three-dimensional list in Theorem~\ref{thm:finite}
leaves just six fields. For the four small exclusions in dimension
four and the binary one in dimension six, use the recursion of
Lemma~\ref{lem:seed}. Start with the last coordinate axis selected,
which is permissible after a permutation. Enumerate all vectors
of norm one up to sign, storing the lexicographically smaller
representative, then enumerate increasing $d$-tuples of pairwise
orthogonal rays, sorting both lists lexicographically.
Use the usual digits for prime fields, and for $q=p^2$ encode
$a+bX$ by $a+pb$, where $0\le a,b<p$ and $X^2=X+1$ at four,
$X^2=-1$ at nine. The counts are
\[
\begin{array}{rrrrrr}
\toprule
 d&q&\text{rays}&\text{frames}&\text{conflicts}&\text{solutions}\\
\midrule
 4&4&64&160&2&0\\
 4&5&60&75&6&0\\
 4&7&168&588&4&0\\
 4&9&360&2700&2&0\\
 6&2&32&32&3&0\\
\bottomrule
\end{array}
\]
Theorem~\ref{thm:rational} excludes dimension six in odd
characteristic. The obstruction over $\F_2$ persists over every
field of characteristic two, by the same frame equations. In
particular the dimension-six obstruction is universal.

For the positive cases work in five coordinates indexed modulo five.
Give each axis its own index. Over $\F_2$ an additional ray of
weight three receives the midpoint of the missing pair, and the
isolated all-ones ray is arbitrary. Two distinct weight-three rays
are perpendicular just when the missing pairs meet. Over $\F_3$
the remaining rays have four entries $\pm1$. Make the first nonzero
entry positive. For missing index $0,1,2,3,4$ respectively, use
the rows
\[
 12124433,\quad44330202,\quad33441010,\quad21200144,\quad00112233
\]
in lexicographic order of the last three signs with $+$ first.
Each row avoids its missing index. For a common support check pairs
differing in two signs, and for different supports check agreement
up to simultaneous reversal on the three shared entries. These are
all possible orthogonalities and the displayed colours differ in
each case. Restriction to the first four positions omits the last
colour by orthogonality to the last axis.
\end{proof}

\section{Bounded frame functions for the split four-square form}\label{sec:matrix}
The group argument in dimension four admits an independent
strengthening when the quaternion algebra is split. The result
applies also in positive characteristic. It rules out every
nonconstant bounded probability assignment.
\begin{theorem}\label{thm:splitfour}
Let $K$ be an infinite field of characteristic different from two
in which $-1$ is a sum of two squares. Let $d\ge4$ and let $f$ be
a bounded real function on the unit rays with
$|\sum_{x\in A}f(x)-W|\le\varepsilon$ for every orthonormal basis
$A$. Then
\[
   \|f-W/d\|_\infty\le
    \begin{cases}
      C\varepsilon & d=4,\\
      (2C+1/d)\varepsilon& d>4,
    \end{cases}
       \qquad C=4\cdot24^3+7/4 .
\]
\end{theorem}
\begin{proof}
For $d=4$ identify the form with the determinant on $M_2(K)$.
Subtract $W/4$. Set $U(u)=\left(\begin{smallmatrix}1&u\\0&1\end{smallmatrix}\right)$
and average $f$ under conjugation by $U(u)$ using the invariant
mean of \S\ref{sec:split}. This preserves the error and the values
$p(u)=f(U(u))$. On determinant-one matrices with lower left
entry $c\ne0$ the average has the form $h_c(\tr(X)/c)$.
Indeed conjugation can change the first diagonal entry arbitrarily
while preserving the trace, and the determinant determines the
remaining entry. Left multiplication by $U(u)$ adds $u$ to the
argument of $h_c$.

Choose a frame consisting of $I$ and three trace-zero matrices
with nonzero lower left entries $c_1,c_2,c_3$. Such a choice is
possible by a generic rotation in the trace-zero space, since the
field is infinite. Conjugating by $\diag(s,1)$, then multiplying
on the left by $U(u)$, gives for each $s\ne0$
\begin{equation}\label{eq:unip}
            \big\|p+\sum_{i=1}^3 h_{c_i/s}\big\|_\infty
                 \le\varepsilon.
\end{equation}
Write $M$ for the same translation- and dilation-invariant mean
on $K$. Average first in $u$, then in $s$, assigning any bounded
values at $s=0$. Each nonzero lower left entry gives the same
double average $A$. A frame with four nonzero lower left entries
gives $|4A|\le\varepsilon$ by the same procedure, since fixed
translations do not affect the first mean. Hence
$|M(p)|\le7\varepsilon/4$.

\smallskip\noindent\emph{Eliminating the three functions.}
For each $i$ choose four nonzero entries $b_j$ with $b_1=c_i$
and $\sum b_j^2=0$. One can take a generic frame with no zero
lower left entries and rescale that row by diagonal conjugation.
With this row fixed the possible trace rows $t$ are precisely
\[
                       b\cdot t=0,\qquad t\cdot t=4 .
\]
Indeed the linear forms giving the lower left entry and the trace
have this Gram matrix in orthonormal coordinates, and Witt
extension carries any such ordered pair to any other.
Modulo $Kb$ the trace rows form a hyperbola in a split plane,
since the determinant form is split. Each difference
$t_j/b_j-t_k/b_k$ with $j\ne k$ is nonconstant there. Its linear
form annihilates $b$ and cannot be a multiple of $b$ since the
other two entries of $b$ are nonzero.

Choose four trace rows $t^{(a)}$ independently. For
$T_v h(u)=h(u+v)$ form the determinant of translations
\[
              D_i=\det\big(T_{s t^{(a)}_j/b_j}\big)_{a,j=1}^4.
\]
The four frame equations have this coefficient matrix and the
unknowns $h_{b_j/s}$. Taking cofactors gives
$\|D_i h_{c_i/s}\|_\infty\le24\varepsilon$.
The twelve rows for the three determinants can be chosen so that
the product has $24^3$ distinct shifts $\lambda s$. In any proposed
collision some independently varying row contributes a nonconstant
difference as above. Thus finitely many proper equations have to be
avoided in a product of rational hyperbolas and affine lines.

Apply all three determinants to \eqref{eq:unip}. Since each has
operator norm at most $24$, we obtain
$\|D_1D_2D_3p\|_\infty\le4\cdot24^3\varepsilon$.
Evaluate at $u-\lambda_0s$ for one designated shift and average
in $s$. All other terms give signed copies of $M(p)$, with the
total sign opposite to the designated one. This bounds
$|p(u)-M(p)|$ by the same error. Left translation of the original
function moves the identity to any unit vector.

For larger $d$ fix all but four columns of a frame and subtract
their contribution from $W$. The four-dimensional result bounds
the difference of any two values in the frame by $2C\varepsilon$.
Compare each with the frame average.
\end{proof}

\section{Borel frame functions in dimension three}\label{sec:meas}
We return to dimension three unless otherwise specified. A real frame function of weight $W$ has sum $W$ on every frame.
The two-valued problem and the problem for bounded functions have
different answers at one more residue field.

\begin{theorem}\label{thm:borel}
Let $L$ be a nonarchimedean local field of characteristic different
from two. Every bounded Borel frame function on $\U(L)$ is locally
constant. A nonconstant one exists if and only if $\U(L)$ admits a
KS colouring or the residue field is $\F_{11}$. The same criterion
holds for nonconstant nonnegative Borel functions of weight one.
\end{theorem}

\begin{proof}
Subtract $W/3$. We first show why Borel regularity suffices to
start descent. Write $G=\SO_3(L)$, $C=\SO_3(\OO)$,
$H=\{h\in C:he_1=e_1\}$, and let $r$ cycle the three coordinate
vectors. Set $\Phi(g)=f(ge_1)$. For every $h\in H$,
\[
              \Phi(g)=-\Phi(ghr)-\Phi(ghr^{-1}).
\]
Apply this identity twice and use right $H$-invariance at the end.
With $h_1,h_2,h_3$ independent Haar elements of $H$, let $\mu$ be
the sum over $a,b=\pm1$ of the laws of
\[
                     h_1 r^a h_2 r^b h_3 .
\]
Then $\Phi(g)=\int_C\Phi(gx)\,d\mu(x)$ pointwise.

The measure $\mu$ has an $L^1$ density on $C$. To check this,
differentiate the displayed product and translate its tangent space
back to the identity. Identify the Lie algebra with $L^3$ by cross
product. The three tangent directions, after removing the common
rotation $h_1$, are
\[
                e_1,\qquad r^ae_1,\qquad r^a h_2 r^be_1 .
\]
Since $r^be_1$ lies in the coordinate plane perpendicular to $e_1$,
the third direction lies in the span of the first two for only
finitely many $h_2$. Off this null set the analytic inverse function
theorem gives local changes of coordinates. In these coordinates
Haar measure is a nonvanishing volume density, by translating a
volume form at the identity. A countable cover proves absolute
continuity.

Write $R_\nu\Phi(g)=\int_C\Phi(gx)\,d\nu(x)$. Choose a principal
congruence subgroup $N\triangleleft C$ so small that
$\|\mu-\mu*m_N\|_{\rm TV}<1$, with $m_N$ Haar probability and the
norm denoting total variation mass. This follows by approximating
the density in $L^1$ by locally constant functions.
Normality makes $R_{m_N}$ commute with $R_\mu$. Therefore
$\Psi=\Phi-R_{m_N}\Phi$ satisfies
\[
           \Psi=R_{\mu-\mu*m_N}\Psi,\qquad
           \|\Psi\|_\infty\le\|\mu-\mu*m_N\|_{\rm TV}\|\Psi\|_\infty .
\]
Thus $\Phi$ is right $N$-invariant, uniformly over $G$. The orbit
map to the sphere is open, as one also sees from local rotations.
This proves local constancy. In particular two oriented frames
differing by right multiplication by $N$ have the same three values
since $r$ normalizes $N$.

If $i\in L$, use Theorem~\ref{thm:split}. Suppose the residue
characteristic is odd and $q\equiv3\pmod4$, $q\ge7$. In the coordinates
of any frame, let $C_m$ be the rotations congruent to $I$ modulo
$\pi^m$. We descend from $C_{m+1}$ to $C_m$ for $m\ge1$.
Their quotient is $k^3$ by the skew matrix of a cross product, with
surjectivity given by the Cayley transform. On translating the three
rays by this quotient the values sum to zero. The function for ray
$j$ is invariant under the line of rotations about that axis.
For a character to occur in the first function its defining linear
functional on $k^3$ must vanish on $e_1$. A nonzero such functional
vanishes on just one line in $e_1^\perp$. Choose the other two axes
to avoid that line. This is possible since there are $(q+1)/4\ge2$
residue frames through the first ray, and one may lift while fixing
that ray. The other two functions then have zero coefficient at
this character. So does the first. This proves the descent for each
ray. Integral lifts of the same ray can be completed to frames
coinciding modulo $\pi$, so the function on the integral sphere
comes from the residue sphere. For $q\ge19$ it vanishes by
\eqref{eq:gap}. Varying the initial frame covers every ray.

For even $e$ at $2$, the initial invariance needed in
Lemma~\ref{lem:descent} follows from the uniform subgroup $N$. Indeed a matrix in $\KK_M(c)$ changes the frame matrix in its own coordinates
by $I$ modulo $\pi^{M-e}$, by the trace calculation there.
The rest of that lemma uses only constant frame sums. For $D\ge3$
the three values in every frame coincide, and for $D=2,q>2$ the
comparison of neighbouring vertices gives the same conclusion.
For $D=1,q>4$ the induced function on $\mathcal H(k)$ vanishes by
Lemma~\ref{lem:char2}. These exhaust the remaining negative cases.

All the positive local colourings above are Borel. For odd residue
characteristic use the open classes of integral coordinates in a
frame, of which there are at most countably many by second countability.
At $2$ the integral matrices and finite residue labels used in the
tree constructions are tested on a countable tree by Borel conditions.
The division case uses reduction directly.

Finally take $q=11$. On the integral rays use the following values
according to the reduced square of the first coordinate.
\[
\begin{array}{c|rrrrrr}
        x_1^2&0&1&3&4&5&9\\ \hline
        f&-3&6&2&0&-2&1 .
\end{array}
\]
The possible triples of squared coordinates summing to one are
$001$, $039$, $345$, $444$, $599$ in this notation. Each has sum
zero under the table. Extend by zero off the integral rays, which
form a union of components by Proposition~\ref{prop:reduction}.
Adding $1/3$ after a small rescaling gives a nonnegative weight-one
example. Conversely every nonnegative weight-one function is bounded.
\end{proof}

\begin{corollary}\label{cor:finitekernel}
In odd characteristic the finite sphere admits a nonconstant real
frame function precisely for $q\le17$.
\end{corollary}
\begin{proof}
Only $13,17$ remain. Use the following tables on the reduced square
$s=x_1^2$ and give the first coordinate ray the separate value in
the last column.
\[
 \begin{array}{c|rrrrrrrrr|r}
 q &\multicolumn{9}{c|}{s\text{ in increasing order, including zero}}&[e_1]\\ \hline
 13&-6&-1&-4&1&0&5&2&&&12\\
 17&-8&-1&6&3&-3&4&-2&-5&2&16
 \end{array}
\]
For triples of squares summing to one other than $(0,0,1)$ up to
order, direct substitution gives sum zero. The exceptional triple
occurs exactly in frames containing the first coordinate ray,
where the last column makes the sum zero.
\end{proof}

\section{Lifting several obstructions to one number field}\label{sec:transfer}
There are two issues in passing from local to global coordinates.
Different completions can have different obstructing configurations.
Also, weak approximation of two frames with a shared ray can give
two different lifts of that ray. The next two lemmas deal with these
issues separately.

\begin{lemma}[Products of frame systems]\label{lem:product}
Take finitely many nonempty connected systems of triples, with
connectivity measured by pairs in a triple. On the product take
all triples projecting to a triple in each coordinate, in all possible
orders. Every KS colouring of the product factors through one
coordinate. The same holds for a proper three-colouring.
\end{lemma}
\begin{proof}
For two factors and a triple in each, the $3$ by $3$ array of
binary values has sum one on every permutation diagonal. Interchanging
two positions shows that every mixed difference on a rectangle
vanishes. Along paths in the two factors it follows that
$F(x,y)=a(x)+b(y)$. If both summands vary, the range contains at
least three values. Hence only one varies. For a proper three-colouring
apply this result to each indicator. Two different indicators
depending on different factors would both equal one somewhere.
The induced function on the chosen factor has the required property
by pairing each of its triples with an arbitrary triple in the other
factor. The product remains connected because in each factor a walk can be
lengthened by two or three using an incident triple, so walks can
be made equally long. Induction finishes the proof.
\end{proof}

\begin{lemma}[Simultaneous exclusion]\label{lem:simultaneous}
Fix a number field $K$ and a finite set $S$ of finite places.
Use also all its real places. There are neighbourhoods of zero
at these places such that any finite list of unit pairs over $K$
with inner products in all the neighbourhoods can be forbidden
simultaneously in one multiquadratic extension split at the
specified places. For $m$ pairs one can use two common square roots of
rational numbers and at most one further square root from $K$ per pair.
\end{lemma}

The point is that the quadratic equation \eqref{eq:Y} need only
be solved once, with the inner product free. Given a forbidden
inner product $a$, a single frame transfers the exclusion to
$a b$ whenever the two complementary square roots exist.

\begin{proof}
If there are no test places, adjoining $i$ suffices by
Theorem~\ref{thm:split}. Otherwise take the neighbourhoods small
enough to exclude $1,-1$. Take $X,Y$ as independent parameters,
put $B=1-X$ and set
\begin{equation}\label{eq:free}
 W=1-X-Y,\qquad Z=X(1-X)+YW,\qquad A=XYW/Z.
\end{equation}
Then \eqref{eq:Y} holds for $t^2=A$, and
\[
                 1-A=(1-X)(1-Y)(X+Y)/Z.
\]
Avoid zero factors. Once
\begin{equation}\label{eq:eight}
 X,\quad 1-X,\quad Y,\quad 1-Y,\quad W,\quad Z,\quad
 1-A,\quad 1-t^2/A
\end{equation}
are squares, a pair of inner product $t$, with $t^2\ne1$, cannot
be selected together. Indeed put $a^2=A$ using the roots of
$X,Y,W,Z$, and $b=t/a$. Model the pair by
\[
         x=(a,\sqrt{1-A},0),\qquad
         y=(b,0,\sqrt{1-b^2}).
\]
Both choices would force $e_1$, since $x\perp e_3$ and
$y\perp e_2$. But $x,e_1$ are forbidden by
Lemma~\ref{lem:gadget} at $a$. Complete pairs by cross products
and transfer by Witt extension.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[PaleBlue,rounded corners=3pt] (0,0) rectangle (6,2.85);
\fill[PaleTeal,rounded corners=3pt] (7,0) rectangle (13.1,2.85);
\node[font=\small\bfseries,text=Blue] at (3,2.49) {One fixed exclusion};
\node[font=\small\bfseries,text=Teal] at (10.05,2.49) {Each new pair};
\node at (3,1.78) {$A=XYW/Z,\qquad a^2=A$};
\node at (3,1.09) {$\sqrt W,\ \sqrt Z$};
\node[text=Rust] at (3,.42) {$x,e_1$ cannot both be chosen};
\draw[map] (6.08,1.45)--(6.91,1.45) node[midway,above] {$a$};
\node at (10.05,1.78) {$t=a b,\qquad b=t/a$};
\node at (10.05,1.09) {$\sqrt{1-t^2/A}$};
\node[text=Rust] at (10.05,.42) {$x,y$ would force $e_1$};
\end{tikzpicture}
\caption{The two roots on the left can serve every comparison
at once. Each radicand on the right belongs to the original
field even when $a$ does not.}\label{fig:one}
\end{figure}

For multiquadraticity alone we could choose $X,Y$ small squares
with $Y$ much smaller than $X$. To obtain the stated bound we
take $X=9/25$ and arrange
\[
               Y=y^2,\qquad 1-Y=u^2,\qquad X+Y=v^2
\]
over $\Q$, with $y$ arbitrarily small and nonzero simultaneously
at the prescribed places. Here is a way to obtain the three squares.
On
\[
              E:\quad h^2=s(s+25)(s-9)
\]
the point $(s,h)=(-25y^2,125yuv)$ from
\[
               y=360/481,\qquad u=319/481,\qquad v=2307/2405
\]
has infinite order by the Nagell--Lutz theorem \cite[Ch.~II]{ST}, since $s$ is
nonintegral. Nonzero even multiples approach the identity
simultaneously at the required rational places, including infinity.
Indeed take differences of a convergent subsequence of even
multiples in the compact product of the local groups. Add
$(0,0)$ to get points approaching $(0,0)$. At a double each of
$s,s+25,s-9$ is a square, by evaluating the tangent line at the
three roots of the cubic. More explicitly, for the tangent $l$ at
$P$, the polynomial $s(s+25)(s-9)-l(s)^2$ has roots $s(P)$ twice
and $s(2P)$, giving the assertion at each root of the original
cubic. Translation by $(0,0)$ sends $s$ to $-225/s$. Thus after
translation $-s,s+25,9-s$ are squares. This gives the required
$y,u,v$.

Now $W$ tends to $1-X$ and $Z$ to $X(1-X)$, both nonzero
squares. Fix the parameters sufficiently close that $W,Z$ are
squares locally and positive at infinity. Adjoin their square
roots. The identity for $1-A$ gives the seventh root as well.
For each sufficiently small $t$, the last radicand in
\eqref{eq:eight} is a nonzero square locally, and positive at
every real embedding. All the adjunctions are over $K$, as in
Figure~\ref{fig:one}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
A colouring at a prescribed place restricts through any embedding
$M\hookrightarrow K_v$. For the other implication fix a property
$P$ which fails at every place of $S$. We may include all real
places among the test places since they obstruct both properties.
When there are no test places, $K(\sqrt2,\sqrt3)$ suffices by the
Peres configuration \cite{Peres}.

At every test place take a connected finite obstruction, using
compactness of the product of finite colour sets, and complete any
orthogonal pairs to frames. Take their product as in
Lemma~\ref{lem:product}. It has no $P$-colouring. For each of its
frames we now have an ordered frame at each test place.
Choose signs to give determinant one and approximate each tuple
by a frame over $K$. This uses weak approximation for $\SO_3$ since
the Cayley transform of skew matrices is a rational parametrization
on a dense open set, which is dense at every test place.
Equivalently, approximate the four coefficients of an invertible
quaternion giving each rotation.

Choose the approximations so close that whenever two frames represent
the same product vertex, the corresponding column of either has
inner product in the neighbourhoods of Lemma~\ref{lem:simultaneous}
with both other columns of the second frame. There are only finitely
many requirements. Apply the lemma to all these pairs in both
orders. If one occurrence of the common vertex is selected, the
two other columns of the second frame are excluded, so its
corresponding occurrence is selected too. This identifies the two
values. The same reasoning for each colour identifies proper
three-colours. A colouring over $M$ would therefore colour the finite
product, a contradiction.

If both properties require an obstruction, combine all pairs before
adjoining roots. When neither does, take $M=K$.
\end{proof}

\section{Splitting primes and coordinate fields}\label{sec:arith}
\begin{corollary}\label{cor:arith}
If a number field $K$ contains the coordinates of a finite
KS-uncolourable set of unit vectors, no prime over $3$ or $7$ has
residue degree one. Every dyadic ramification index is even. At
a dyadic place with $q=2$ one must have $D>2$, and at one with $q=4$
one must have $D>1$, including $D=\infty$ in both inequalities.
In particular $[K:\Q]$ is even.

For $K=\Q(\sqrt d)$, $d\ne1$ squarefree, a three-colouring exists
unless
\begin{equation}\label{eq:exception}
 d\equiv7\pmod8,\qquad d\equiv2\pmod3,\qquad
 d\bmod7\in\{3,5,6\}.
\end{equation}
Under \eqref{eq:exception} no completion has a KS colouring.
For $d<0$, \eqref{eq:exception} is necessary and sufficient for
the absence of a KS colouring over $K$ itself.
\end{corollary}
\begin{proof}
A colouring restricts to subfields. Apply
Theorem~\ref{thm:local} and sum the local degrees over $2$.
A dyadic quadratic field other than $\Q_2(i)$ has either $e=1$
or $e=2,q=2,D\le2$. The completion is $\Q_2(i)$ precisely in
the square class $d\equiv7\pmod8$. The other two conditions express
inertia of $3$ and $7$. The archimedean completions contain the
real obstruction. For $d<0$ conclude by Theorem~\ref{main:three}.
\end{proof}

Among positive squarefree $d$ the fraction in \eqref{eq:exception}
tends to $(1/6)(3/8)(7/16)=7/256$. These factors follow by counting
allowed classes modulo $8,9,49$ respectively and sieving out the
other prime squares. This is the density of a local condition.

\begin{corollary}[Disjointness]\label{cor:disjoint}
For every $K,S$ the field $M$ of Theorem~\ref{thm:transfer} can be
chosen linearly disjoint over $K$ from any prescribed finite extension
$A/K$.
\end{corollary}
\begin{proof}
Take a Galois closure $A'/K$. By Chebotarev, add to $S$ primes
away from $2,3,7$ realizing every Frobenius conjugacy class of
$A'/K$. None of these completions admits either colouring, so the
two answers in Theorem~\ref{thm:transfer} are unchanged.
All these primes split completely in $M\cap A'$. Every element of
$\operatorname{Gal}(A'/K)$ therefore acts trivially on this
intersection. This proves $M\cap A'=K$.
\end{proof}

\begin{corollary}[Which primes can split completely?]\label{cor:prime}
Let $P$ be a finite set of rational primes. There is a totally real
Galois $2$-extension of $\Q$ carrying a finite KS obstruction with
every prime in $P$ split completely if and only if
$P\cap\{2,3,7\}=\varnothing$. In the affirmative case there are
infinitely many such fields, each linearly disjoint from the
compositum of its predecessors. They can all be taken multiquadratic.
\end{corollary}
\begin{proof}
Necessity follows by embedding into $\Q_p$ at a completely split
prime. For sufficiency apply Theorem~\ref{thm:transfer} with
$K=\Q$, $S=P$ and use compactness to take a finite obstruction.
Corollary~\ref{cor:disjoint} gives the successive choices, and
$\Q$ itself is colourable. The fields generated by the coordinates
of the finite witnesses inherit the splitting and disjointness.
\end{proof}

The same reasoning at $K=\Q(\sqrt{47})$ gives totally real
KS-uncolourable extensions with the original completions above
$2,3,7$ which contain neither $\sqrt2$ nor $\sqrt3$ by taking
$A=K(\sqrt2,\sqrt3)$.

\begin{corollary}[Prescribed completions]\label{cor:prescribe}
At each of finitely many rational primes prescribe a nonempty finite
list of finite extensions of $\Q_p$. There is a totally real number
field whose completions at these primes are the prescribed lists,
up to repeating each whole list a positive number of times. For each
of the two colouring properties, the field has the property precisely
when at least one listed completion does.
\end{corollary}
\begin{proof}
Repeat the lists so that the sums of their local degrees have one
common value $n$. Realize each list by a separable monic polynomial
of degree $n$ over $\Q_p$, taking different primitive polynomials
for repeated factors. The local algebras are unchanged by small
perturbations because in each factor field a simple generating root persists
by Hensel's lemma, and remains a generator since the determinant of
the power basis stays nonzero. Choose disjoint root neighbourhoods
in a splitting field to distinguish the factors. By weak approximation
of coefficients impose all these conditions, $n$ distinct real roots,
and Eisenstein at a fresh prime. This gives a totally real base field.
Apply Theorem~\ref{thm:transfer} at every place above the prescribed
primes. The empty list of primes is covered by
Corollary~\ref{cor:prime}.
\end{proof}

\subsection*{Simultaneous control in different dimensions}
\begin{theorem}\label{thm:all}
In Theorem~\ref{thm:transfer} the same extension $M$ can realize
the equivalence simultaneously for all dimensions $d\ge3$, both
for KS colourings and for proper $d$-colourings. The disjointness
and prescribed completion assertions remain valid simultaneously.
Consequently the primes forbidden to split completely in the field
of a finite KS obstruction are
\[
\begin{array}{c|ccc}
 d&3&4,5&\ge6\\ \hline
 \text{forbidden primes}&2,3,7&2&\varnothing .
\end{array}
\]
Every finite list avoiding the indicated primes is realizable in
a totally real multiquadratic field.
For $d=4,5$ one can again obtain infinitely many successively
linearly disjoint such extensions.
\end{theorem}
\begin{proof}
Only dimensions four and five require a new argument.
The product lemma holds for $d$-frames, since transposing two
positions of a permutation diagonal still gives any rectangle
difference. For a pair of sufficiently small inner product $t$,
adjoin $\sqrt{1-t^2}$ along with the roots in
Lemma~\ref{lem:simultaneous}. It exists at every prescribed place,
and the radicand is positive at every real place. Gram--Schmidt
now gives an orthonormal pair spanning the two rays. Complete by
Witt extension. The three-dimensional construction applies in the
first three coordinates. Append the same remaining $d-3$ columns
to each triple. If both given rays were selected these remaining
columns would have value zero, and the contradiction in the triple
would apply. The same argument works for each indicator of a
proper $d$-colouring.

Weak approximation for $\SO_d$ follows by the same Cayley
parametrization. Its open chart is dense in each local group since
$\SO_d$ is connected as an algebraic group and a proper closed
subvariety has empty interior on the smooth local points.
Thus the proof of Theorem~\ref{thm:transfer} combines all the
required pairs in one multiquadratic extension. When there are no
test places the three-dimensional Peres obstruction excludes all
larger dimensions too. Adding the primes of
Corollary~\ref{cor:disjoint} preserves all answers by restriction
to dimension three. The construction of the base field in
Corollary~\ref{cor:prescribe} is unchanged. If its lists are empty
use the simultaneous theorem with empty $S$.

For $\Q_p$ the odd primes all fail in dimension four by
Theorem~\ref{thm:four}, whereas $\Q_2$ works through dimension
five by Theorem~\ref{thm:rational}. Apply the simultaneous theorem
over $\Q$. For $d\ge6$ the rational obstruction itself suffices.
\end{proof}

\subsection*{Directions and probability assignments}
Reduction at $7$ gives a three-colouring over $\Q(\sqrt2)$, since
$3^2\equiv2\pmod7$. The parenthesis in \cite[p.~2]{GZ} is preceded
by a definition of $\Q$-points in terms of lines. Its noncolourability
assertion holds for directions over $\Q(\sqrt2)$ since Peres' 33 rays
have representatives in $\Z[\sqrt2]^3$ \cite{Peres}. It fails if
one requires the unit representatives themselves to lie in this
field. Their squared norms in the usual list are $1,2,3,4$ before
normalization. To read the configuration with the frames-only
convention \eqref{eq:frame}, complete each orthogonal pair missing
a third ray by its cross product. The normalized set and these
completions lie in $\Q(\sqrt2,\sqrt3)$. Reduction at the ramified
prime over $3$ gives the colouring for $\Q(\sqrt3)$.

The distinction from Gleason's conclusion \cite{Gleason} is also
visible over number fields. If $K\subset\R$ has another real
embedding $\sigma$, every real positive semidefinite matrix $\rho$
of trace one gives the nonnegative weight-one function
\[
                         v\longmapsto
                    \sigma(v)^{\mathsf t}\rho\,\sigma(v).
\]
For $\rho\ne I/3$ this is not a quadratic form in the given real
coordinates. Indeed weak approximation for rotations makes the two
real unit vectors independently dense. Equality to such a form
would force both functions to be constant. This applies in particular
to $\Q(\sqrt2,\sqrt3)$, where KS colourings are impossible.

\section{Which probabilities are mixtures of colourings?}\label{sec:dense}

Call a probability assignment \emph{classical} if it lies in the
pointwise closed convex hull of KS colourings. This means precisely
that the probabilities are the marginals of a single probability law
on such colourings, by compactness. In particular an equality obeyed
by every colouring is obeyed by every classical assignment.
The inseparability of distinct rays by two-valued states is familiar
in contextuality \cite{Svozil}. Here entire ordered frames become
inseparable on a dense set of rotations.

We first record what the proof of Theorem~\ref{thm:transfer} preserves.
A pattern on a list of rays is the list of their values under one
KS colouring. An ordered frame records its three rays in order.

\begin{lemma}\label{lem:marked}
Let $K$ be a totally real number field, $S$ a nonempty finite set of finite places.
Choose $n$ ordered frames at each $v\in S$. At each real embedding
choose any $n$ ordered frames independently. There are simultaneous
approximations by $n$ ordered frames over $K$, arbitrarily accurate
at every chosen place, and an extension $M/K$ as in
Theorem~\ref{thm:transfer} with the following property.
The patterns on the approximating list over $M$ form exactly the
union of the pattern sets of the given lists over the $K_v$, $v\in S$.
Here we require the given frames at each finite place to lie in a
single orthogonality component there.
\end{lemma}
\begin{proof}
At each finite place take a connected finite system containing the
marked frames which already forces every restriction on their values.
Indeed any forbidden pattern is excluded by finitely many frames by
compactness. When the sphere admits a colouring, one may work within
the marked component since other components can be coloured independently.
Otherwise an obstruction can be moved into that component by transitivity
on rays. Join the finitely many pieces by paths of frames.
At each real place take a connected obstruction including the marked
frames. Any two real rays have a common perpendicular.

Take the product and perform the approximations and identifications
of \S\ref{sec:transfer}. The $j$th marked frame uses the $j$th
frame in each factor, with the indicated ordering. Repeated occurrences
may be approximated separately and identified by the same argument.
Every colouring factors on the product through one of the finite
places by Lemma~\ref{lem:product}. This proves one inclusion.
In the other direction a local colouring restricts to $M$ through a
split place. By Lemma~\ref{lem:small} the approximations are close
enough to preserve all its marked values, uniformly in the colouring.
Any extra obstructions needed for Theorem~\ref{thm:transfer} can be
included in the same extension.
\end{proof}

Write $\chi_b$ for the least number of colours needed to give each
ray a set of $b$ colours disjoint from the sets on its neighbours.
In particular $\chi_1=\chi$. Write $u=(1/3,1/3,1/3)$.

\begin{theorem}\label{thm:dense}
There are totally real number fields $M$ with the following property.
There is a dense subgroup $\Gamma$ of $\SO_3(\R)$ contained in
$\SO_3(M)$ such that for every KS colouring $F$,
\begin{equation}\label{eq:dense}
       F(g\gamma e_j)=F(ge_j)
       \qquad(g\in\SO_3(M),\ \gamma\in\Gamma,\ 1\le j\le3).
\end{equation}
One may require either of the following.
\begin{enumerate}
\item The sphere is three-colourable. Any prescribed finite list of
rational primes can split completely in $M$.
\item Six KS colourings cover each ray twice, and
\[
         \chi_b=3b+\boldsymbol{1}_{b\ {\rm odd}}\qquad(b\ge1).
\]
Every law giving the constant probabilities $1/3$ has six equally
likely restrictions to a certain list of fifteen rays.
\end{enumerate}
In case (1) one can take $M/\Q$ multiquadratic. In case (2)
one can take a Galois $2$-extension of $\Q$.
\end{theorem}

\begin{proof}
In the first case use $K=\Q$ with the prescribed primes and $2$ in
$S$. In the second use $K=\Q(\sqrt2,\sqrt5)$ and its unique dyadic
place. At every finite place mark the same ordered coordinate frame
three times. At a chosen real place prescribe the identity and two
rotations about nonparallel axes. Choose their angles to avoid all
finite-order rotations over $K$. Indeed a root of unity occurring as
an eigenvalue has degree at most $3[K:\Q]$, so only finitely many
traces have to be avoided.

Let $A_0,A_1,A_2$ be the approximating rotations of Lemma~\ref{lem:marked},
with signs chosen at the real place. Every colouring takes the same
ordered values on the three frames. The rotations $A_0^{-1}A_j$,
$j=1,2$, have infinite order and nonparallel axes by sufficiently
close approximation. They generate a dense subgroup, since its closure
contains both circles of rotations and their Lie algebras generate
$\mathfrak{so}_3(\R)$. Applying the forced equalities to the colouring
precomposed with $g A_0^{-1}$ gives \eqref{eq:dense} for the generators,
hence for their inverses and products. The dyadic colouring gives the
first assertion in case (1).

For case (2) we need the six perfect matchings of Figure~\ref{fig:pent}
simultaneously. Each pair of them meets in one edge, and the fifteen
intersections are distinct. This follows from the five single-spoke
choices and the all-spoke choice, or by \eqref{eq:petersen}.
Each matching uses one label on each of the five lines through zero.
Thus on each line its three labels partition the six matchings into
three pairs. At the root of the dyadic tree number all six matchings.
At each subsequent vertex number them to agree with the three pairs
on the incoming edge under its label bijection. This gives six KS
colourings of the local sphere covering every ray twice. They restrict
to $M$.

At a single tree vertex, in one orbit as in \S\ref{sec:finish},
choose a representative of each of the fifteen labels. The proof
there shows that every local KS colouring restricts to a matching,
and all six occur. The representatives can be taken in one orthogonality
component. Indeed two labels incident at a common Petersen vertex
cannot both be selected and each is selected by some colouring.
Representatives in distinct components could be selected independently.
Use connectedness, starting with the coordinate frame at its vertex.
Include frames through these representatives in Lemma~\ref{lem:marked}
from the outset. Exactly these six patterns occur over $M$.

If their probabilities are $w_1,\ldots,w_6$, the fifteen marginals
are $w_i+w_j$ for $i<j$. Equality to $1/3$ forces $w_i=1/6$ for
all $i$. With $3b$ colours every frame uses each colour exactly once.
The multiplicities of the six patterns must therefore be $b/2$ each.
For even $b$ repeat the six colourings, and for odd $b$ add a proper
four-colouring to the construction for $b-1$. This proves the formula.
The same argument gives it on the local sphere and over $\F_4$.
Thus in all three cases the fractional chromatic number
$\inf_b\chi_b/b$ is three.

Finally in case (2) take the compositum of the conjugates over $\Q$.
The dyadic place of $K$ is unique, so it still splits completely
over $K$. The six colourings still restrict, and all forced patterns
survive since a colouring restricts to the previous field.
The extension has degree a power of two.
\end{proof}

\section{The distance from quantum probabilities to classical ones}\label{sec:distance}
For an ordered orthonormal basis $A=(a_j)$ and a density matrix
$\rho$ let $p_\rho(A)=(a_j^*\rho a_j)_j$ and write $h(A)=(h(a_j))_j$.
On a system $X$ of rays with its complete frames, put
\[
 R_d(\rho,X)=\inf_{h\ {\rm classical}}\ \sup_{A\ {\rm in}\ X}
                              d(p_\rho(A),h(A)).
\]
We use total variation $\frac12\sum_j|p_j-q_j|$ and relative entropy
$\sum_j p_j\log(p_j/q_j)$ with the usual conventions.
The choice of comparison class matters in relative entropy measures
of contextuality \cite{Grudka,RH}. Here a single law must fit every
frame and each deterministic assignment in the law must give exactly
one outcome per frame. We take the error on the worst frame. Kurzy\'nski and
Kaszlikowski \cite{KK} choose observables for each nonmaximally
mixed qutrit state. Our finite sets work simultaneously for
every state with a quantitative bound.

\begin{theorem}\label{thm:distance}
For either field in Theorem~\ref{thm:dense}, let $X=\U(M)$ in
the indicated real embedding. For every real density matrix $\rho$,
\begin{align}
 R_{\rm TV}(\rho,X)&=\|\rho-I/3\|_{\rm op},\label{eq:tv}\\
 R_{\rm KL}(\rho,X)&=\log 3-S(\rho),\qquad S(\rho)=-\tr(\rho\log\rho).
 \label{eq:kl}
\end{align}
The unique best classical assignment in either formula is $1/3$
on every ray.

Given $0<\epsilon<1$, a single finite subsystem attains both bounds
within a factor $1-\epsilon$ for all real states simultaneously.
There is also a fixed finite set of complex qutrit rays with algebraic
unit representatives giving the same guarantee for all Hermitian
density matrices, using Hermitian orthogonality. In both finite
statements one can retain either choice of $\chi_b$ in
Theorem~\ref{thm:dense} and the corresponding uniform mixture.
\end{theorem}

\begin{proof}
The constant assignment is classical by the colouring covers.
In any basis the quantum distribution is a doubly stochastic
transform of the eigenvalue vector $\lambda$ of $\rho$.
Convexity gives the upper bound $d(\lambda,u)$, which equals the
right side in each formula. In dimension three total variation
is the largest absolute coordinate difference.

Fix any classical assignment and any starting frame $g$. By
\eqref{eq:dense} its distribution $q=h(g)$ is fixed on the dense
set $g\Gamma$. Quantum distributions on this set approach all
permutations of $\lambda$. By lower semicontinuity the error is at least
\[
                 \max_{\sigma\in S_3}d(\sigma\lambda,q)
                         \ \ge\ d(\lambda,u).
\]
The inequality averages the permutations of $q$ and uses convexity.
For relative entropy the average over all six permutations on the
left is $d(\lambda,u)+d(u,q)$. For total variation put the largest
positive deviation of $\lambda$ opposite the smallest entry of $q$,
or the largest negative deviation opposite its largest entry.
In either case a nonuniform $q$ makes the maximum strictly larger.
Every ray occurs in a starting frame, proving uniqueness.

For the finite assertion choose an increasingly fine finite net of
rotations from $\Gamma$. Require all these ordered frames to carry
the same classical distribution. This costs only finitely many
additional frames, because for each required equality a failure is
excluded by compactness of the binary assignment space. Include
the fifteen marked rays and a finite witness for their restrictions
in case (2). Every colouring of the resulting finite system obeys
the required conditions. Extra orthogonalities only restrict this
set further, and the global colourings still apply.

Here are details of uniformity near the maximally mixed state.
For each eigenbasis use six net frames close to its permutations,
with signs adjusted. Write $p_\sigma$ for their quantum distributions
and $\bar p$ for their average. The maximum relative entropy error
is at least
\begin{equation}\label{eq:average}
     \frac16\sum_\sigma D_{\rm KL}(p_\sigma\Vert u)
                            -D_{\rm KL}(\bar p\Vert u),
\end{equation}
by minimizing the average over their common classical distribution.
Write $\rho=I/3+sH$ with $s=\|\rho-I/3\|_{\rm op}>0$.
The functions $s^{-2}D_{\rm KL}(u+sx\Vert u)$ for bounded
zero-sum $x$ extend continuously at $s=0$ with value
$\frac32\sum x_j^2$. They are continuous also at a zero probability
for $s>0$. On the compact parameter set $\tr H=0$, $\|H\|_{\rm op}=1$,
$0\le s\le2/3$, $\rho\ge0$, expression \eqref{eq:average} divided
by $s^2$ thus approaches $(\log3-S(\rho))/s^2$ uniformly as the
mesh tends to zero. The latter extends with positive minimum.
For total variation the coordinate errors from the six target
distributions are uniformly $o(s)$ by cancelling $I/3$ first.
This proves the two multiplicative estimates. At $s=0$ both errors
vanish.

For complex states take finitely many unitary images of this finite
real system. Choose the unitaries to form a sufficiently fine net of
the unitary group. Every complex eigenbasis is then close to the
coordinate frame of some copy, which also contains approximations
to all six permutations with a common classical distribution.
The preceding estimates apply within that copy.
We may avoid all coincidences and orthogonalities between distinct
copies, since each would impose a proper closed condition with empty
interior. Unitaries with entries in $\Q(i)$ are dense by the Cayley
transform on skew-Hermitian matrices. Hence algebraic coordinates
suffice, and the same colours can be used across all copies.
\end{proof}

In particular the maximally mixed state is the only state admitting
a classical model on the corresponding finite system. The distance
tends to zero as the state approaches $I/3$. All orthogonality and
identification constraints here are exact.

\smallskip
\noindent\textbf{Allowing invalid outcomes.}
For a system of $m$ frames let a joint distribution on arbitrary
binary labels approximate the quantum law of the three bits in each
frame within total variation $\eta$. The target is supported on
strings with exactly one $1$. By a union bound the chance of failing
this condition anywhere is at most $m\eta$. Replace each failing
sample by a fixed KS colouring. This gives a mixture of colourings
with error at most $(m+1)\eta$. Hence the finite tests still require
\[
              \eta\ \ge\ \frac{1-\epsilon}{m+1}\,
                              \|\rho-I/3\|_{\rm op}
\]
under this relaxation. The sharp formulas above use the frame
condition on every sample.

\begin{corollary}\label{cor:alldense}
Given any finite list of rational primes, one totally real
multiquadratic extension $M/\Q$ split completely at all of them can be chosen
with the following properties simultaneously for $d=3,4,5$.
The whole sphere $\U_d(M)$ is properly $d$-colourable. For every
real state the unique best classical assignment for either distance
is constant $1/d$, and
\[
 R_{\rm TV}=\tfrac12\|\rho-I/d\|_1,\qquad
 R_{\rm KL}=\log d-S(\rho).
\]
Here $\|\cdot\|_1$ is trace norm. One finite subsystem for each
accuracy attains the two relative guarantees for all such states.
\end{corollary}
\begin{proof}
Include $2$ in the list. For each coordinate plane choose a rational
rotation of infinite order sufficiently close to the identity at
all the prescribed primes and at infinity. Indeed the rational
circle parametrization with parameter tending to zero simultaneously
at these places gives infinitely many possibilities, with only
finitely many torsion values of rational sine and cosine. For
each rotation the off-diagonal inner products with the coordinate
frame meet the hypotheses of the exclusion construction in
Theorem~\ref{thm:all}. Apply it to all rotations and dimensions
together. This forces equality of their ordered values with those
of the coordinate frame. Precomposition by any rotation over $M$
gives the same equalities after left translation. The generated
group is dense because its closure contains all coordinate circles.
The colouring at two gives the uniform assignment.

The preceding proof now uses all $d!$ permutations. For strictness
in total variation, place the $k$ eigenvalues above $1/d$ at the
$k$ smallest entries of a nonuniform $q$. For $0<k<d$ their
classical mass is strictly less than $k/d$. The uniform spectrum
is immediate. For the finite estimate replace $3/2$ in the
second-order limit by $d/2$ and use $0\le s\le1-1/d$.
\end{proof}

As a consequence on each of these fields, and also in the
four-colour example of Theorem~\ref{thm:dense}, the largest mass
of a subprobability on KS colourings with marginals bounded by
the Born probabilities is $d\lambda_{\min}(\rho)$. Indeed each
of its $d$ marginals in a starting frame is bounded by the least
eigenvalue along a dense orbit. A multiple of the uniform law
on the covering colourings attains the bound.

\begin{corollary}\label{cor:allreal}
Let $K\subset\R$ be any number field whose unit sphere in dimension
$d=4$ or $5$ is KS colourable. For every real state the unique
optimal classical assignment in total variation and relative
entropy is the uniform assignment. The distances and the finite
relative guarantees are those of Corollary~\ref{cor:alldense},
and the maximum dominated classical mass is $d\lambda_{\min}$.
In particular all statements hold over $\Q$ itself.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:fixed} the uniform assignment is classical.
In the four-dimensional case every colouring factors through one
common finite quotient at the places in $S$. In dimension five
every colouring depends on a tree label at one of the finitely
many places with completion $\Q_2$. Thus in either dimension
a sufficiently small change of a fixed frame at all places of
$S$ preserves its ordered values for every colouring. Weak
approximation for rotations gives such changes arbitrarily close
to every prescribed real frame. Apply the proof of
Theorem~\ref{thm:distance} and the permutation argument of
Corollary~\ref{cor:alldense}.
\end{proof}

\section{A common period for bounded frame functions}\label{sec:periods}

In this section and the next, $K$ is a number field, $\OO_K$ is its
ring of integers, and the dimension is three. Suppose
\begin{equation}\label{eq:splitass}
         (-1,-1)_K\simeq M_2(K),\qquad i\notin K .
\end{equation}
The first condition gives translations on the sphere. The second
makes them much harder to use. The eigenlines in \S\ref{sec:split}
now come in conjugate pairs, so one cannot move one endpoint and
keep the other fixed. We compare two ways of moving both.

Identify a unit vector with a trace-zero matrix of determinant one.
Its lower left entry cannot vanish. Write
\[
 J(u,h)=\frac1h
 \begin{pmatrix}u&-u^2-h^2\\1&-u\end{pmatrix},
 \qquad u\in K,\quad h\in K^\times .
\]
Negating $h$ reverses the vector. Conjugation identifies $\PGL_2(K)$
with $\SO_3(K)$, since a rotation preserves multiplication of pure
quaternions and every automorphism of the matrix algebra is inner.
The inner product is
\[
 -\tfrac12\tr(J(u,h)J(u',h'))=
       \frac{(u-u')^2+h^2+(h')^2}{2hh'} .
\]
Put $F_h(u)=f([J(u,h)])$, $T_aF(x)=F(x+a)$ and $D(a)=T_a-T_{-a}$.

\begin{lemma}\label{lem:period}
There is a positive integer $m$, depending only on $K$, such that
every bounded real frame function satisfies
\[
          F_h(u+hb)=F_h(u)\qquad(b\in m\OO_K).
\]
\end{lemma}
\begin{proof}
Take $w^2(1+t^2)=-1$ with $tw\ne0$. Such pairs form an open part
of a rational conic. Indeed $-1$ is a sum of two squares by
\eqref{eq:splitass}, as one sees by taking a unit vector perpendicular
to $J(0,1)$, and the conic has coordinates $(w,tw)$.
The three pairs of parameters
\[
                 (0,1),\qquad(-1/w,t),\qquad (w,tw)
\]
give a frame. In particular $-1/w-w=t^2w$. Scale by $h$ and
translate the last centre to $x$. The other two centres are then
$x-hw$ and $x+ht^2w$. Reflect them in $x$ and subtract the two
frame equations. This gives
\begin{equation}\label{eq:diff}
              D(hw)F_h=D(ht^2w)F_{ht}.
\end{equation}
Use a second point $v^2(1+s^2)=-1$ independently. Along the two
paths of Figure~\ref{fig:paths} the operators commute. Cross
multiplication eliminates $F_{st}$ without dividing by a difference.
We obtain
\begin{equation}\label{eq:ann}
 \big[D(w)D(tv)D(s^2v)D(st^2w)
     -D(v)D(sw)D(t^2w)D(ts^2v)\big]F_1=0 .
\end{equation}
The shifts in this identity are
\begin{equation}\label{eq:shifts}
 \begin{aligned}
       &w(\pm1\pm st^2)+v(\pm t\pm s^2),\\
       &w(\pm s\pm t^2)+v(\pm1\pm ts^2),
 \end{aligned}
\end{equation}
with all signs independent. Each difference of distinct entries is
a nonconstant rational function on the product of the two conics.
Indeed $1,w,v$ are linearly independent over $\overline K(t,s)$,
since the two radicands have simple poles on different divisors.
The coefficient pairs in \eqref{eq:shifts} are distinct.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[PaleBlue,rounded corners=3pt](-.2,-.4) rectangle (6.77,4.05);
\node[font=\small\bfseries,text=Ink] at (3.28,3.68) {One ray in both frames};
\draw[Ink!45,dashed] (3.29,.34)--(3.29,3.21);
\foreach \y/\h in {2.83/{h},1.87/{ht},.85/{htw}}{
 \draw[Ink!35] (.55,\y)--(6.45,\y);
 \node[anchor=east,text=Ink,font=\footnotesize] at (.59,\y) {$\h$};}
\draw[Blue,very thick] (1.2,2.83)--(4.66,1.87)--(3.29,.85)--cycle;
\draw[Rust,thick,dashed] (5.38,2.83)--(1.92,1.87)--(3.29,.85)--cycle;
\foreach \x/\y in {1.2/2.83,4.66/1.87}{\fill[Blue](\x,\y)circle(3pt);}
\foreach \x/\y in {5.38/2.83,1.92/1.87}{\draw[Rust,thick,fill=white](\x-.075,\y-.075)rectangle(\x+.075,\y+.075);}
\fill[Ink](3.29,.85)circle(3.4pt);
\node[above,text=Blue,font=\footnotesize] at (1.31,2.87) {$x-hw$};
\node[above,text=Rust,font=\footnotesize] at (5.33,2.87) {$x+hw$};
\node[below,text=Rust,font=\footnotesize] at (1.64,1.79) {$x-ht^2w$};
\node[below,text=Blue,font=\footnotesize] at (4.99,1.79) {$x+ht^2w$};
\node[below] at (3.29,.8) {$x$};
\node[text=Ink,font=\footnotesize] at (3.29,-.01) {$D(hw)F_h=D(ht^2w)F_{ht}$};
\node[font=\small\bfseries,text=Ink] at (10.35,3.68) {Two paths to the same height};
\foreach \i/\x/\y/\v in {A/10.35/2.93/1,B/8.41/1.66/t,C/12.29/1.66/s,D/10.35/.39/{st}}{
 \node[circle,draw=Ink,fill=white,minimum size=20pt,inner sep=1pt] (\i) at (\x,\y) {$\v$};}
\draw[very thick,->,Blue] (A)--node[above left] {$(t,w)$}(B);
\draw[very thick,->,Blue] (B)--node[below left] {$(s,v)$}(D);
\draw[thick,dashed,->,Rust] (A)--node[above right] {$(s,v)$}(C);
\draw[thick,dashed,->,Rust] (C)--node[below right] {$(t,w)$}(D);
\end{tikzpicture}
\caption{The left panel records the centre and height of each
ray schematically. Subtraction cancels the common ray at the bottom.
Each arrow on the right applies the resulting difference identity
at its starting height. The two products of differences end at
$F_{st}$, leaving a relation among $32$ translates of $F_1$.}
\label{fig:paths}
\end{figure}

We explain how a family of translation identities can force a
period. For finite integer alphabets, Kari and Szabados
\cite[Theorem~11]{KSz} turn one annihilating polynomial into a
product of differences. Here the values may vary over a real
interval. We use all the parameters in \eqref{eq:ann} and the
finite-rank unit equation theorem of Evertse, Schlickewei and
Schmidt \cite[Theorem~1.1]{ESS}.

Let $A=\Q[K,+]$ be the group algebra, with basis $T_a$ and
$T_aT_b=T_{a+b}$. Let $I$ be the ideal generated by all the
operators in \eqref{eq:ann}. Modulo any prime ideal containing $I$,
pass to the algebraic closure of the fraction field. The images
of the translations form a homomorphism
$\xi:(K,+)\to L^\times$ into a field of characteristic zero.
Its image has rank at most $n=[K:\Q]$, since a power of each
image lies in the group generated by the images of a rational basis.

Fix the first shift $a_0$ and denote the others by $a_j$.
For each choice of the parameters take a minimal vanishing subsum
containing the term at $a_0$, and divide by that term. Such a
subsum has no proper vanishing part, since a part avoiding $a_0$
could be deleted. For each of finitely many index sets we have a
nondegenerate unit equation with coefficients $\pm1$ in a finite
power of $\xi(K)$. Consequently there is a finite set $B_\xi$
such that for every choice of the parameters,
\begin{equation}\label{eq:finitechoice}
                 \xi(a_j-a_0)\in B_\xi\quad\text{for some }j>0 .
\end{equation}

To see why this forces torsion, write each of the two rational
parameters of the conics in a rational basis of $K$. For any
nonconstant rational function $b$ of the two parameters over $K$,
its $n$ coordinates give a dominant rational map
$\mathbb A^{2n}_\Q\dashrightarrow\mathbb A^n_\Q$. Indeed over
$\overline\Q$ the change from basis coordinates to the $n$ embeddings
is invertible. The map becomes $n$ nonconstant functions on disjoint
pairs of variables. In particular, finitely many such $b$ can
simultaneously avoid any prescribed finite unions of proper rational
affine subspaces of $K$, by density of rational points.

If $\xi(K)$ has positive rank, the quotient by its torsion admits
a nonzero homomorphism to $(\Q,+)$, by tensoring with $\Q$.
Composing with $\xi$ gives a nonzero rational linear functional
on $K$. By \eqref{eq:finitechoice}, one of the differences must
lie in a fixed finite union of its level hyperplanes. The preceding
paragraph excludes this. Hence every $\xi$ has torsion image.

We need a period independent of $\xi$. In a minimal rational relation
of at most $32$ roots of unity, every ratio has order dividing
$M=\prod_{p\le32}p$, over primes $p$, by Mann's theorem \cite{Mann}.
For completeness, divide by one root and let $N$ be the least
common order. Group terms by the exponent modulo $p$ of a primitive
$p^a$-th root, where $p^a\Vert N$. Over the field of $(N/p)$-th
roots the first $p$ powers are independent for $a>1$, by the
cyclotomic degrees. This would put all terms in one class by
minimality, contradicting the choice of $N$. For $a=1$ the only
relation is proportional to the sum of all $p$ powers. At least two
classes occur, so all $p$ occur. Thus $p\le32$.

Choose $n$ instances of \eqref{eq:ann} so that choosing any one
difference $a_j-a_0$ in each instance gives a rational basis of $K$.
At each step avoid the finitely many spans of the earlier choices
by dominance. Every lattice generated by $M$ times one of these
bases contains $m\OO_K$ for one common positive integer $m$.
For each $\xi$ one such lattice is killed by $\xi$, by applying
the root-of-unity bound to a minimal subsum in each instance.
Thus $T_b-1$ belongs to every prime ideal above $I$ if $b\in m\OO_K$.
Some power belongs to $I$ by the characterization of the nilradical.
It annihilates $F_1$. On each progression with step $b$ the
resulting sequence is polynomial by finite differences. Boundedness
makes it constant. Finally conjugation by $\diag(h,1)$ scales
both coordinates by $h$, proving the assertion at every height.
\end{proof}

\begin{corollary}\label{cor:localautomatic}
If $L$ is a finite extension of $\Q_p$ in which the Hamilton
algebra splits, every bounded real frame function is locally
constant. The Borel hypothesis of Theorem~\ref{thm:borel} can be
dropped in all these cases.
\end{corollary}
\begin{proof}
Only $i\notin L$ needs proof. A point of $x^2+y^2=-1$ in $L$
can be chosen algebraic over $\Q$. Approximate its first coordinate
by an algebraic element and use the local inverse function theorem
at the nonzero second coordinate. Algebraic elements are dense,
for example by approximating a defining polynomial of $L$ and
lifting a simple root. Thus $L$ contains a number field satisfying
\eqref{eq:splitass}. Use the same matrix model over both fields.

Call two rays equivalent if all bounded frame functions agree
on them. The relation is invariant under all rotations. Hence the
elements taking the initial ray $[J(0,1)]$ to an equivalent ray
form a subgroup. It contains the centralizer of $J(0,1)$ and,
by restriction and Lemma~\ref{lem:period}, the translations
$U(a)=\left(\begin{smallmatrix}1&a\\0&1\end{smallmatrix}\right)$
for $a=0,m,-m$. Conjugating the centralizer by these three elements
gives tangent lines spanned by $J(a,1)$. The three matrices are
independent. Multiplication of the three local groups is open near
the identity by the inverse function theorem. The orbit of that
neighbourhood contains a neighbourhood of the initial ray.
Rotation invariance gives the assertion at every ray.
\end{proof}

\section{Passing to completions in dimension three}\label{sec:passage}

Suppose again that \eqref{eq:splitass} holds. Choose a positively
oriented initial frame with first vector $J_0=J(0,1)$. Write $C$
for its first vector's stabilizer in $\PGL_2$, the projective
classes of multiplication by elements of $K(i)^\times$ in the
basis $1,i$. Write $r$ for the rotation cycling the frame, and
$\Gamma=\langle C(K),r\rangle$. Its elements take the initial
frame to all oriented frames in its orthogonality component.
Indeed one can cycle to any shared ray, reverse two signs by a
half turn, and rotate about the shared vector to reach the next
frame. The same description works over completions.

There is a distinction between being close at a finite set of
places and being joined by a chain of frames. Away from that set
a chain still has integral coordinates at the odd places where
$-1$ is a nonsquare. These are precisely the extra integrality
conditions needed below.

\begin{lemma}\label{lem:congruence}
There are a finite set $S$ of finite places and a neighbourhood
$V$ of the identity in $\prod_{v\in S}\PGL_2(K_v)$ such that
for every $g\in\Gamma$ with $g_S\in V$ and every bounded frame
function,
\[
                        f([gJ_0g^{-1}])=f([J_0]).
\]
One may enlarge $S$ by any finite set of finite places.
\end{lemma}

\begin{proof}
As in Corollary~\ref{cor:localautomatic}, the elements giving this
equality for all bounded frame functions form a subgroup $H$ in
$\PGL_2(K)$. By Lemma~\ref{lem:period} it contains $C(K)$ and
$U(m\OO_K)$. We may replace $m$ by a multiple. Include $2$ as a
factor, and ensure that $r$ has a representative in $\SL_2$ integral
away from the primes of $m$. Indeed the quaternion
$(1+J_0+J_2+J_3)/2$ for the initial frame $(J_0,J_2,J_3)$ has norm
one and cycles its axes. Let $S$ consist of the primes dividing $m$.

\smallskip\noindent\emph{Denominators.}
Conjugation by $J_0$ gives the lower elementary matrices as well.
For $t\in m\OO_K$ the identity
\[
 U(-t)\begin{pmatrix}t&-1\\1&t\end{pmatrix}U(-t)
              =\begin{pmatrix}0&-1-t^2\\1&0\end{pmatrix}
\]
puts $\diag(1+t^2,1)$ in $H$. Let $R$ be the ring of elements
integral at $S$ and at every prime outside $S$ inert in $K(i)$.
The elements $(1+t^2)^{-1}$ generate $R$ over $\OO_K$. Only split
primes outside $S$ can divide these denominators, and each such
prime does divide one, by the Chinese remainder theorem.
Multiplying enough of these denominators clears any element of $R$.
By conjugation and addition $H$ thus contains the upper and lower
elementary matrices at level $mR$.

\smallskip\noindent\emph{A unit in the first column.}
These matrices generate a subgroup containing the image of
\[
              \{A\in\SL_2(R): A\equiv I\pmod{m^4R}\}.
\]
Let $(a,c)^t$ be the first column. When $c\ne0$ we will find a
unit $u=a+c\lambda$ with $\lambda\in mR$. Choose
\[
                       x^2+y^2\equiv a\pmod{cmR}.
\]
Here $a$ is a unit at every prime of this modulus. At odd primes
every residue unit is a sum of two squares, by intersecting the
set of squares with its translate under $z\mapsto a-z$. Lift a
solution using a nonzero coordinate. At dyadic primes
$v(a-1)\ge4v(m)>2v(2)$, so $a$ itself has a local square root.
Use the Chinese remainder theorem, choosing $x$ nonzero first.
Choose $y$ also to be a unit at the finitely many additional prime
divisors of $x$ in $R$. Then $x,y$ are relatively prime. Outside
$S$ an inert prime cannot divide $x^2+y^2$ since it would divide
both entries. At $S$ the sum is a unit by the congruence. This
gives the required $u$. If $c=0$, take $u=a$.

An upper row operation at level $mR$ gives the pivot $u$.
The other entries off the diagonal can now be cleared at that
level, leaving $\diag(u,u^{-1})$ with $u\equiv1\pmod{m^2R}$.
Write $u=1+mh$ with $h\in mR$. The product of $U(m)$ and the
lower elementary matrix with entry $h$ has pivot $u$ and clears
to the same diagonal, proving the assertion.

\smallskip\noindent\emph{The determinant.}
Every $g\in\Gamma$ has a representative $G$ with determinant
$d$ a norm from $K(i)$. This holds on the generators, and changing
the representative multiplies $d$ by a square. Outside $S$ at
inert places every generator is integral projectively. For $C$
this follows because the extension is unramified and multiplication
by a unit preserves the lattice with basis $1,i$.

If $g_S$ is sufficiently close to the identity, there are local
scalars $c_v$ with $G/c_v$ close to $I$. Then $d/c_v^2$ has a
square root close to $1$. Multiplication by $c_v$ times this root
is a local matrix of determinant $d$ close to $G$ after division
by $c_v$. Approximate all these multiplications by one global
multiplication $Z$ of determinant $d$. Indeed divide by a fixed
element of norm $d$ and use weak approximation on the rational
conic of norm one. We can arrange $GZ^{-1}\equiv I\bmod m^4$ at
every place of $S$. At an inert place outside $S$, both matrices
are integral up to scalars and have equal determinant, so the
two scalars have the same valuation. Thus $GZ^{-1}\in\SL_2(R)$
and belongs projectively to $H$ by the preceding argument.
Since $[Z]\in C(K)$, this proves the lemma.
\end{proof}

\begin{theorem}\label{thm:factor}
Assume \eqref{eq:splitass}. On each orthogonality component every
bounded real frame function of weight $W$ is of the form
\begin{equation}\label{eq:sumlocal}
                  W/3+\sum_{v\in S} h_v(x_v),
\end{equation}
where $x_v$ is the same ray over $K_v$ and $h_v$ is a bounded
locally constant frame function of weight zero on the corresponding
local component. The summands are unique. Only places admitting KS
and places of residue order $11$ can contribute. Every probability
assignment is a convex combination of assignments from single
places. Every KS colouring or proper three-colouring comes from
a single place on that component.
\end{theorem}
\begin{proof}
All components are isometric, so take the initial component.
A function on it extends to the whole sphere by copying along
isometries. At each $v$ let $\Gamma_v=\langle C(K_v),r\rangle$.
The diagonal image of $\Gamma$ is dense in
$\prod_{v\in S}\Gamma_v$. To see independence of the places,
write words entirely in rotations around the three coordinate
axes. These generate $\Gamma_v$, since quarter turns about two
axes give the cycle. A rotation in just one factor can now be
approximated by weak approximation in the corresponding rational
torus, choosing the identity at the other places. Also $\Gamma_v$
is open, since the product of the three tori has surjective
differential at the identity.

On $\Gamma$ record the value at the first column of the moving
frame. By Lemma~\ref{lem:congruence}, two such values agree
whenever the relative element belongs locally to $V$. Indeed
apply the lemma to the frame function translated by the first
rotation. Thus the record extends uniquely to a locally constant
function on the product. One may take the common value on a dense
set of global frames in a small neighbourhood of each tuple, with
all pairwise quotients in $V$. Right invariance under $C(K)$
extends by density to $\prod C(K_v)$. We now have a function on
tuples of first \emph{vectors}. The orbit maps are open by local
rotations. The frame equation extends by continuity to every tuple
of positively oriented frames by cycling all columns together.

It remains to forget signs independently. Reverse two columns in
just one place. The changes in their two values add to zero.
The same is true for each pair of columns in that frame. Thus all
three changes vanish. This proves invariance under reversing one
vector at any place. Independent orderings of the local ray triples
are now allowed since signs can always correct the orientation.

The rectangle argument in Lemma~\ref{lem:product} gives a sum of
one-variable functions. Explicitly, fix a base tuple and vary one
coordinate at a time. Its increment is independent of all the
others. Each summand has constant frame sum by varying just its
local frame. Centring gives \eqref{eq:sumlocal}, and independent
variation proves uniqueness. Each local function extends by copies
to the local sphere, since the components are open. Apply
Theorem~\ref{thm:borel}. For a binary function or three indicators
the locally constant extensions retain their values on the dense
set, so Lemma~\ref{lem:product} gives the single place assertion.

For a nonnegative function of weight one set
$\lambda_v=-3\inf h_v\ge0$. Independence gives $\sum\lambda_v\le1$.
If $\lambda_v=0$, its zero frame sum forces $h_v=0$. Otherwise
$1/3+h_v/\lambda_v$ is a local probability assignment. Give it mass
$\lambda_v$ and give the remaining mass to the constant $1/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:three}]
A local colouring restricts to the ground field. If $K$ has no
real embedding and the Hamilton algebra is division, the local
invariants force a dyadic place of odd degree
\cite[Chs.~13--14]{Voight}. Theorem~\ref{thm:local} gives three
colours there. If $i\in K$, Theorem~\ref{thm:split} rules out even
a nonconstant bounded frame function. In all remaining cases
apply Theorem~\ref{thm:factor}. A local colouring on a component
extends to the local sphere by isometric copies. This proves the two
criteria separately.
\end{proof}

\begin{corollary}\label{cor:algthree}
Let $E/\Q$ be algebraic of arbitrary degree with no real embedding.
For either KS or proper three-colourability, the sphere over $E$
admits the colouring if and only if there is a place over $2,3$
or $7$ whose restriction to every finite subfield has a completion
admitting that colouring.
\end{corollary}
\begin{proof}
Some finite subfield has no real embedding, by compactness of the
finite sets of embeddings into $\R$. Use the cofinal family of
finite fields of definition containing this subfield. If $E$ has a
colouring, each such field has an eligible place by
Theorem~\ref{main:three}. Eligibility passes down by restriction.
Compactness of the product of the finite sets of eligible places
gives a compatible family, since each finite list can be handled in
its compositum. Conversely any finite collection of frame or edge
constraints lies over a finite subfield. Apply compactness of the
product of the finite colour sets.
\end{proof}

\section{All probabilities when no colouring exists}\label{sec:eleven}

A probability assignment is a nonnegative function with sum one
on every frame. It is automatically bounded. The following
classification concerns the bilinear form $\sum x_i^2$ throughout.
No complex conjugation enters the orthogonality relation.

\begin{theorem}\label{thm:eleven}
Let $K$ be a number field without real embeddings and suppose
$\U(K)$ has no KS colouring. Let $r$ be the number of places with
residue field $\F_{11}$. Fix a component and choose an initial frame.
For each such place let $\rho_v$ be reduction in this frame, and put
\[
 P=\{p:\U(\F_{11})\to\R_{\ge0}:\textstyle\sum_{x\in B}p(x)=1
             \text{ for every frame }B\}.
\]
If $r=0$ the only assignment is $1/3$. If $r>0$, the probability
assignments on the component form the polytope
\begin{equation}\label{eq:conv}
        \operatorname{conv}\{p\circ\rho_v:p\in P,\ q_v=11\}.
\end{equation}
It has dimension $10r$ and $2475r$ vertices. Its vertices are
precisely the individual pullbacks of vertices of $P$. The least
number of distinct values of a nonconstant assignment is three.

For every $r$, an assignment with values in $\frac1N\Z$ exists
precisely when $3\mid N$. For $r>0$ it can then be nonconstant.
All these assertions on a component apply independently on every
component.
\end{theorem}
\begin{proof}
If $i\in K$, then $r=0$ and Theorem~\ref{thm:split} applies.
Otherwise the Hamilton algebra splits by Theorem~\ref{main:three}
and the local invariants. By Theorems~\ref{main:three}
and~\ref{thm:factor}, the only possible summands come from the
places of order $11$. Include all of them in $S$.
Proposition~\ref{prop:reduction} places the component in the
integral sphere at each of them. In the proof of
Theorem~\ref{thm:borel}, the descent through the congruence
quotients shows that a bounded locally constant function on the
integral sphere comes from the residue sphere. Apply it to the
extension by copies of each summand.

Every residue ray and every residue frame occurs in the initial
local component. Indeed the residue system is connected, as
checked below. Lift a path of frames, retaining the shared column
at each step. In the perpendicular plane in the previous frame,
a unit pair of coordinates lifts by Hensel's lemma at a nonzero
entry, and cross product gives the last column up to sign.
The density argument in Theorem~\ref{thm:factor} realizes the
resulting residue frames simultaneously at all the places.
In particular the map to the product of residue spheres is onto.

This proves \eqref{eq:conv} by the convex decomposition in
Theorem~\ref{thm:factor}. Conversely each displayed pullback
has the required frame sums. After subtracting the common interior
point $1/3$ the copies of $P$ lie in independent linear subspaces,
by surjectivity and the zero frame sums. Their dimensions therefore
add. A functional exposing a vertex in one subspace has positive
maximum there and can be taken zero on the others. Hence every
listed vertex remains extreme and the list is exhaustive.

\smallskip\noindent\emph{The finite calculation.}
Choose the lexicographically smaller of $x,-x$ with entries in
$\{0,\ldots,10\}$ for each unit ray. List the mutually orthogonal
triples in increasing order. There are $55$ rays and $55$ triples.
Starting with the first ray and adjoining all triples that meet the
current list reaches all $55$. Each ray occurs three times. The
$55$ by $55$ incidence matrix $M$ with frames as rows has rank
$45$ over $\Q$. Since $1/3$ is strictly positive, $\dim P=10$.
Here are the vertex counts by number of positive coordinates and
least common denominator.
\[
\begin{array}{c|rrrrrr|r}
 \toprule
 &36&40&41&43&44&45&\text{Total}\\
 \midrule
 3&330&132&165&330&0&0&957\\
 6&0&132&0&0&660&0&792\\
 9&0&0&0&0&660&66&726\\
 \midrule
  &330&264&165&330&1320&66&2475\\
 \bottomrule
\end{array}
\]
For reproducibility, the following integer recursion specifies the
calculation. Use the $11$-dimensional space $Mx=W\mathbf1$.
Take the first $11$ linearly independent coordinate forms of $x$,
scanning in ray order. Impose nonnegativity on them first.
The initial rays are their dual basis, scaled to primitive integers
in $(x,W)$. For each remaining coordinate $k$ in order, retain
every old ray with $x_k\ge0$. For every pair of old rays $a,b$
with $a_k>0>b_k$ use the following rule.
\begin{enumerate}
\item Take the previously imposed coordinates on which both rays
vanish. If some third old ray vanishes on all of them, skip the pair.
\item Otherwise include $a_k b-b_k a$ divided by the gcd of
its entries.
\end{enumerate}
The common zeros define the least face containing the pair.
It has dimension two precisely in the second case, and the new
rays are the intersections with the crossing two-dimensional faces.
This proves the recursion by induction. The maximum intermediate
count is $6270$. Finally $W>0$ on each remaining ray, and section
at $W=1$ gives the table. The last coordinate of a primitive
generator gives its denominator.

Every assignment on the residue sphere has mean $1/3$, by counting
incidences. On the product of $55^r$ rays the mean is still $1/3$.
As $3\nmid55$, the grid condition follows, including the singleton
case. The enumeration includes a vertex with twelve zeros, thirty-one
entries $1/3$ and twelve entries $2/3$. Two distinct values would
force the number of occurrences of each to be constant on frames.
The value occurring once would give a KS colouring, a contradiction.
\end{proof}

\begin{example}\label{ex:negative}
For $K=\Q(\sqrt d)$ with $d<0$ squarefree, \eqref{eq:exception}
is now a complete test for nonexistence. In that case the splitting
of $11$ gives all three possibilities.
\[
\begin{array}{rllrr}
\toprule
 d&11\text{ in }K&r&\text{Dimension}&\text{Vertices per component}\\
\midrule
 -697&\text{inert}&0&0&1\\
 -1177&\text{ramified}&1&10&2475\\
 -193&\text{split}&2&20&4950\\
\bottomrule
\end{array}
\]
The fraction of negative squarefree radicands giving no colouring
tends to $7/256$. Within that set the three rows have limiting
frequencies $11/24,1/12,11/24$, respectively, by the independent
squarefree sieve modulo $11^2$. In particular the first row gives
rigidity even without a square root of $-1$.
\end{example}

The same residue sphere describes infinite algebraic extensions.
A probability measure on the places is then needed because an
unbounded number of places can contribute on successive subfields.

\begin{theorem}\label{thm:infiniteprob}
Let $E/\Q$ be algebraic without a real embedding, and suppose that
$\U(E)$ has no KS colouring. Let $X$ be the space of places of $E$
with residue field $\F_{11}$, with the topology of agreement on
finite subfields. Fix an initial frame on a component. If $X$ is
empty the only probability assignment is $1/3$. Otherwise all
assignments on that component are
\begin{equation}\label{eq:bary}
              f(x)=\int_{X\times\operatorname{vert}P}
                     p(\rho_v x)\,d\mu(v,p)
\end{equation}
for Borel probability measures $\mu$. The extreme points are
precisely the distinct integrands, one per pair $(v,p)$.
An assignment has finite range if and only if it has a
representation by a finitely supported measure.
\end{theorem}
\begin{proof}
By compactness choose a number field $K_0\subset E$ without real
embeddings containing the initial frame and a finite KS obstruction.
Take an increasing exhaustion by number fields $K_j$ beginning
there. Their initial components exhaust the given component,
since membership is witnessed by a finite path. Let $X_j$ be the
places of order $11$ on $K_j$. Restriction takes $X_{j+1}$ into
$X_j$, and $X=\varprojlim X_j$ is compact. The reduction maps
agree under restriction since the prime field identifies each
residue field canonically. If $X$ is empty, some $X_j$ and all
later ones are empty, and Theorem~\ref{thm:eleven} applies.

Otherwise take the compact simplices of probabilities on
$X_j\times\operatorname{vert}P$. At each level the closed set of
measures representing the restriction of $f$ is nonempty by
Theorem~\ref{thm:eleven}. Pushforward preserves this condition.
Compactness gives compatible representatives, since the highest
of any finite list suffices. Their cylinder masses define a Borel
probability on the inverse limit, proving \eqref{eq:bary}.
Conversely integrate the frame equations. A single integrand is
extreme at every finite stage, hence on the union. Distinct pairs
are separated at some finite stage. Any extreme barycentre must
have almost surely constant integrand, since otherwise one can
split the measure at a level of a varying coordinate. There are
only countably many coordinates.

For the last assertion centre each finite-stage assignment as
in \eqref{eq:sumlocal}, keeping only nonzero summands. If there
are $k$ summands, independent variation gives at least $k+1$
values, by stepping successively from minimum to maximum in each
factor. When passing to a smaller field, the centred summands
over each place add, by uniqueness. Thus $k$ is nondecreasing
with $j$. A finite range makes it eventually constant. Thereafter
each active place has a unique active successor and the summand
is unchanged. The resulting finite list of places and functions
gives a finite convex representation as in Theorem~\ref{thm:eleven}.
The converse follows from finiteness of the residue sphere.
\end{proof}

\section{Which colourings survive extension?}\label{sec:stable}
The preceding results leave open the existence of a colouring
over certain real fields. There is a local criterion for a
specified colouring over any number field. It tests whether that
same colouring extends, and the degree in the test is at most
eight.

For a number field $K$ and a finite set $S$ of finite places write
\[
 K_S^{(2)}=K\big(\sqrt c:\ c\in K^\times,\ c\text{ totally positive},
                         \ c\in K_v^{\times2}\ (v\in S)\big).
\]
Totally positive means positive at every real embedding.
A colouring on a product of ray sets uses the triples of
Lemma~\ref{lem:product}, with independent orderings. The empty
product is understood to have no admissible colouring.

\begin{theorem}\label{thm:stable}
For a KS colouring or a proper three-colouring $f$ in dimension
three over $K$, the following are equivalent.
\begin{enumerate}
\item $f$ extends to every intermediate field of $K_S^{(2)}/K$
of degree at most eight.
\item $f$ extends to $K_S^{(2)}$.
\item $f$ is the restriction of a colouring of
$\prod_{v\in S}\U(K_v)$. On each product of orthogonality
components that colouring comes from one of the factors.
\end{enumerate}
The product colouring in (3) is unique. In (1) it suffices to
use fields contained in $B(\sqrt c)$, with $B/K$ one fixed
extension of degree at most four in $K_S^{(2)}$ and $c$ ranging
over the indicated elements of $K^\times$.
\end{theorem}
\begin{proof}
For (3) implies (2), choose a prolongation into $K_v$ for each
$v$ and use the product of these maps. The implication from (2)
to (1) is immediate. Suppose (1) holds. Include the real places
in a set $T$ together with $S$. If $T$ is empty, the extension
by $i$ precludes (1) by Theorem~\ref{thm:split}. We may include
$i$ in the choice of $B$ in this case.

Take $B=K(\sqrt W,\sqrt Z)$ from Lemma~\ref{lem:simultaneous}.
The lemma forbids joint selection of every pair over $K$ of
sufficiently small inner product throughout $T$. Each pair uses
its own extension of degree at most eight. Consistency between
these extensions is unnecessary, since both tested values
belong to $f$. For a proper colouring do this with each colour
indicator.

Record the first column's value on $\SO_3(K)$. Two records agree
if the relative rotation is close enough to the identity throughout
$T$, by comparing the first column of either frame with the
other two columns of the other frame. Weak approximation gives
a unique locally constant extension of the record to
$\prod_{v\in T}\SO_3(K_v)$. Indeed on a small neighbourhood
of any tuple all global records agree. The stabilizer of the
first column is a rational circle, so weak approximation gives
independence of the other two columns. The frame condition holds
by continuity. Reversing two signs at one place shows that the
two changes in each indicator sum to zero. This holds for all
three pairs, so each change vanishes. Hence we have a colouring
on tuples of rays.

Apply Lemma~\ref{lem:product} on each product of components.
The real factors are connected by orthogonality paths and
admit no colouring. Deleting them gives (3), with impossibility
if $S$ is empty. Conversely every product colouring is locally
constant by the same pair comparison using
Lemma~\ref{lem:small} in each factor. To see this directly,
each local component is open. Small rotations are products of
rotations about the coordinate axes by the inverse function
theorem, and each of these preserves the initial component.
On products of components one can therefore use the single
local factor. Density proves uniqueness.
\end{proof}

\begin{corollary}\label{cor:eight}
In dimension three, suppose that no completion of a number field
admits the given kind of colouring. Every such colouring over
the field fails to extend to some multiquadratic extension of
degree at most eight. For any finite set of finite places the
extension can be taken split there and at all real places, and
linearly disjoint from any given finite extension.
\end{corollary}
\begin{proof}
Enlarge the test set by the Chebotarev primes of
Corollary~\ref{cor:disjoint} and apply Theorem~\ref{thm:stable}.
No product of components admits the required colouring, since
a colouring on one local component extends by isometries to
the whole local sphere.
\end{proof}

The extension in Corollary~\ref{cor:eight} can depend on the
colouring. By contrast the single field in
Theorem~\ref{thm:transfer} excludes all colourings together.

\subsection*{Algebraic fields with real embeddings}
Fix a number field $K$ and $S$ as above. In an algebraic closure
let $E$ be the union of all finite towers of quadratic extensions
of $K$ in which the places in $S$ and the real places split
completely. This is a field since a compositum still has these
properties.
\begin{theorem}\label{thm:tower}
For each of KS and proper three-colourability in dimension three,
$E$ admits the colouring if and only if some $K_v$, $v\in S$,
does. Every colouring on every component over $E$ comes from a
single embedding $E\hookrightarrow K_v$ above one such place
and a colouring of the corresponding local component. The
embedding and local colouring on that component are unique.
Different components over $E$ admit independent choices.
\end{theorem}
\begin{proof}
An embedding over each prescribed place exists by complete
splitting and compactness of compatible embeddings. Conversely
restrict to any finite intermediate field $L$, and write $S_L$
for the places above $S$. Then $L_{S_L}^{(2)}\subset E$.
Indeed enlarge $L$ first to a finite tower in the definition,
and adjoin each eligible root there. Apply
Theorem~\ref{thm:stable} over $L$. The assertion on existence
follows already with $L=K$.

For the classification start the component at the coordinate
frame, using an isometry and enlarging the initial finite field
if necessary. On the component over $L$ the restriction comes
from one place above $S$. Its image is dense in the product of
the corresponding initial local components over all places of
$S_L$. In fact each component is reached by words of rotations
about coordinate axes, as in the proof of
Theorem~\ref{thm:factor}. Approximate a word in one factor and
identities elsewhere by weak approximation on the circles.
This proof uses only rotations, and applies to real number fields
as well. The place and local function are unique by independence
and local constancy, since a colouring on a frame is nonconstant.
On increasing $L$ the place must therefore prolong the old
one, and the local colouring remains unchanged. The compatible
places give the asserted embedding into the unchanged completion.
Every finite orthogonality path uses a finite subfield, so this
accounts for the whole component.
\end{proof}

\section{One finite obstruction for infinitely many local fields}\label{sec:universal}

A realization of a graph over $L$ assigns distinct unit rays in
$L^3$ to its vertices, with adjacency if and only if the inner
product is zero. Thus both the edges and the nonedges must agree.
The size of the graph in the following result is independent of
the number of prescribed primes.

\begin{theorem}\label{thm:universal}
There is one finite KS-uncolourable orthogonality graph realizable
over $\R$ and over $\Q_p$ precisely for $p\notin\{2,3,7\}$ among
the rational primes. For every finite list of those admissible
primes the same graph is realizable over a totally real
multiquadratic field in which all the listed primes split
completely. Its degree can be bounded independently of the list.
One can take infinitely many such fields successively linearly
disjoint.
\end{theorem}

Here is the more general statement we prove. Fix a positive integer
$h$. Include all characteristic-zero nonarchimedean local fields
of odd residue characteristic, and the dyadic ones of ramification index
at most $h$. For each of the two colouring properties $P$ there
is a finite graph $G_{h,P}$ failing $P$ which is realizable over
each of these fields failing $P$ and over $\R$. For any number
field $K$ and any finite list of its places with these obstructed
completions, the same graph is realizable over one multiquadratic
extension of degree bounded only in terms of $h$. All listed
places and real places split completely. The extension may be
taken linearly disjoint from a given finite extension. Theorem~\ref{thm:universal} follows with $h=1$ and $P$ the KS property.
For the converse at a colourable place, restrict a colouring
to any realization.

\subsection*{A bound independent of the odd residue field}
We first give a common finite list of uncolourable systems of
triples, one of which maps to frames in each obstructed field.
For large odd residue fields we can use just one system.
Here the maps may identify rays from different triples.

Let $k=\F_q$, $q>10^6$ odd, and let $T\in k\setminus\{0,1\}$.
There are $X,Y$ for which all eight expressions in
\eqref{eq:eight}, with $t^2=T$, are nonzero squares.
Choose $X,1-X$ nonzero squares. Omit $X=T$ and the zeros
of the discriminants in $Y$ of $Z$ and
\[
          L=XYW-TZ=(X-T)Y(1-X-Y)-TX(1-X).
\]
These discriminants are $(1-X)(1+3X)$ and
$(X-T)(1-X)((X-T)(1-X)-4TX)$.
The circle count of \S\ref{sec:odd} leaves a choice. The six
polynomials
\[
              Y,\quad 1-Y,\quad 1-X-Y,\quad X+Y,\quad Z,\quad L
\]
are squarefree and pairwise coprime. Indeed the four linear roots
are distinct. At the first and third $Z=X(1-X)$, and at the
other two $Z=-X^2$. The two quadratics have no common zero
by $L+TZ=XYW$. At $1,-X$ one has $L=(T-1)X^2$.
With $\eta$ the quadratic character, sum
$2^{-6}\prod_f(1+\eta(f(Y)))$ over $Y$. Every nonempty
product has at most eight distinct roots and is squarefree.
The Weil bound \cite[Theorem~5.41]{LN} therefore leaves at least
\[
                        q/64-7\sqrt q-8>0
\]
choices away from all the roots. These six squares suffice by
the formula for $1-A$ and $1-T/A=L/(XYW)$.

Use two frames with all nine cross inner products nonzero and
different from $\pm1$ on reduction. To obtain them fix the axes
and choose a rotation over $k$ by quaternion conjugation. In
four variables avoid the norm zero and the nine sets of three
quadratic equations saying that an entry equals $0,1,-1$.
Each polynomial is nonzero, as seen on signed permutation
rotations. The union has at most $56q^3$ points by the elementary
polynomial zero bound. Lift the quaternion and all the parameters
at the nine inner products. Hensel lifting gives every square
root in \eqref{eq:eight}. Insert the same construction of
Lemma~\ref{lem:simultaneous} on each of the nine cross pairs.
Two choices, one in each frame, are impossible. The abstract list
of triples is independent of the field.

For odd $q\le10^6$ with $i$ present take a fixed finite obstruction
over $\Q(i)$ from Theorem~\ref{thm:split} and compactness.
If $i$ is absent and the local field fails $P$, then
$q\equiv3\bmod4$ and $q\ge11$. Use a finite obstruction over
$\F_q$ from Theorem~\ref{thm:finite}. Each frame lifts separately
by orthogonalization and Hensel lifting. Occurrences of a repeated
ray can be identified in value by applying the eight-ray
construction to the other two columns in both directions,
since the cross inner products vanish modulo the maximal ideal
and Lemma~\ref{lem:small} applies. For a zero inner product one
can either complete the pair or perturb the lifts slightly to
avoid zero. This uses boundedly many triples depending only on
$q$. For the dyadic fields we use the uniform bound proved below.
Take every abstract obstruction up to that bound that occurs,
and add one finite obstruction over $\R$.

In each finite system use a connected component failing $P$.
Take the product of these finitely many systems as in
Lemma~\ref{lem:product}. The resulting finite system $H$ fails
$P$, and maps to frames in every required local field by
projection. Its size depends only on $h$ and $P$.

\subsection*{Infinite dyadic residue fields}
\begin{theorem}\label{thm:infiniteresidue}
Let $L$ be a complete discretely valued field of characteristic
zero with perfect infinite residue field $k$ of characteristic
two. In dimension three the unit sphere is KS colourable if
and only if $e=v(2)$ is odd. In that case three colours suffice.
\end{theorem}
\begin{proof}
The Hamilton algebra has presentation $(-3,2)$ over $L$.
Indeed in Hamilton coordinates take $i+j+k_0$ and $i-j$,
where $k_0=ij$. They anticommute with squares $-3,-2$.
To replace $-2$ by $2$ one needs $-1$ to be a norm from the
quadratic algebra obtained by adjoining a cube root of unity
of order three. This algebra is split or unramified. Every unit
is a norm in the unramified case. On the residue field use
a scalar square root by perfection, then lift by the surjective
residual trace. Valuations of norms in that case are precisely
the even integers.

For odd $e$ the split case thus has the edge colouring of
\S\ref{sec:dyadic}. In the division case use the same leading
coefficient proof with the nontrivial residual involution in
place of the $q$-power map. Explicitly write $E$ for the
unramified extension and take a generator $\Pi$ acting on it
by conjugation with $\Pi^2=\pi$, by rescaling the second generator
using norms. The norm of $b+c\Pi$ has valuation
$\min(2v(b),1+2v(c))$. For $J-1=\Pi^e\alpha$ the reduction
$a$ of $\alpha$ has $a\bar a=\overline{-2/\pi^e}$, where on
the left the bar is the involution. The same equation for
$a_1+a_2$ gives the coset of cube roots as before.

For even $e$ the algebra is split. If $i\in L$ apply
Theorem~\ref{thm:split}. Otherwise the proof of
Lemma~\ref{lem:branches} applies. Indeed the defect has a maximum
since the valuations are integers bounded above by $2e$ by
Hensel's lemma. The approximation and improvement of the defect
use only perfection. The description of stable lattices uses
elementary divisors over a discrete valuation ring and holds for
infinitely many neighbours as well.

We detail the one change to Lemma~\ref{lem:descent}.
The induction starts at a finite level by the same small-pair
argument, using Hensel's lemma. In the additive group
$V=\mathfrak{sl}_2(k)$ write $L_j=kN_{d_j}$. For $D\ge2$
the two-path argument still gives invariance under $kI$.
For the three functions of sum one, a difference of the first
in a direction of $L_2$ followed by one in $L_3$ vanishes.
Given any $t\in V$, include in a finite additive subgroup of $V$ the
summands of both decompositions of $t$ on
$kI,L_1,L_j$, $j=2,3$. Such decompositions exist by the
spanning argument of \S\ref{sec:tree}. Restrict the functions
to any coset of this subgroup. Differences along the two summands on
$L_2,L_3$ still annihilate the first function in succession.
Every character present is trivial on the terms of at least
one complete decomposition.

For $D=1$ choose two frames through the fixed ray with four
distinct other directions, possible by the translations in
\S\ref{sec:tree}. Write their lines as $L_2,L_3$ and $L_4,L_5$.
Any three distinct nilpotent lines span $V$, by the quadratic
polynomial calculation there. For each $j=2,3$ and $l=4,5$
decompose $t$ on $L_1,L_j,L_l$ and take the finite additive
group generated by all the summands. A character present in
the first function is trivial on its $L_1$ summands. It must
also be trivial on all summands from at least one of $L_2,L_3$,
since every mixed difference in these lines vanishes. The same
holds for $L_4,L_5$. Thus it is trivial on $t$. This proves
the descent. For $D\ge2$ the subgroup and neighbour arguments
of \S\ref{sec:tree} give the contradiction. For $D=1$ use
Lemma~\ref{lem:char2} and the orbit argument of
\S\ref{sec:finish}, valid for infinite $k$.
\end{proof}

\begin{lemma}\label{lem:dyuniform}
At bounded ramification index, the dyadic fields failing $P$
in the general statement above admit obstructions of uniformly
bounded size.
\end{lemma}
\begin{proof}
Otherwise take fields $L_j$ in which every system of at most
$j$ frames admits the colouring, but the full sphere does not.
Pass to a fixed even $e$. The residue orders may be taken
tending to infinity by finiteness of local fields of bounded
degree. In a nonprincipal ultraproduct $U$ every finite system
of frames admits the colouring. Indeed all its finitely many
incidences hold on a set of indices in the ultrafilter, where
we can also require $j$ sufficiently large. Compactness of the
product of the finite label sets gives a colouring on $U$.

Let $R$ consist of elements of $U$ whose valuations are bounded
below by an ordinary integer, and $I$ of elements of valuation
larger than every ordinary integer. Then $R/I$ is a discretely
valued field with value group $\Z$, $v(2)=e$, and infinite
perfect residue field, the ultraproduct of the residue fields.
It is complete. Indeed for a Cauchy sequence take a subsequence
with successive valuations of differences at least $m$ at step
$m$. Choose representatives of all terms in the $L_j$. On a
decreasing sequence of sets in the ultrafilter impose the first
$m$ inequalities and $j\ge m$. At each index take the term at
the last stage satisfied, taking the initial term when none is
satisfied. This represents a limit.

Every frame over $R/I$ lifts to one over $U$ with entries in $R$.
Lift arbitrarily and orthogonalize, normalizing by roots near
one. These exist since $e$ is fixed and the errors have valuation
greater than every ordinary integer. The same applies to single
rays. The value of a ray is independent of its lift. Indeed its
inner products with the other columns of a lifted frame have
valuation greater than every ordinary integer. The exclusion
of Lemma~\ref{lem:small} holds for such inner products in $U$.
For example take small nonzero rational squares $X,Y$ in
\eqref{eq:free}, first $X$ and then $Y$ sufficiently small
$2$-adically. All roots except the last in \eqref{eq:eight}
already lie in $\Q_2$, and the last exists by Hensel's lemma
in the factors. Thus selection of any lift forces the same
choice in the frame. We obtain a colouring of $R/I$, contrary
to Theorem~\ref{thm:infiniteresidue}.
\end{proof}

\subsection*{Preserving the whole orthogonality graph}
The projections of $H$ can make different identifications at
different places. We next construct a single graph with no such
ambiguity. Give each triple of $H$ its own independent rotation
of the coordinate frame, parametrized by a quaternion. For each
vertex with several occurrences fix a first occurrence. Link it
to each of the others, requiring each occurrence to exclude both
other columns of the opposite frame. On each of these four
comparisons use the construction of Lemma~\ref{lem:simultaneous}
with its own two independent variables $X,Y$. A comparison has
inner product $t$ determined by the two frames. The eight roots
in \eqref{eq:eight} suffice. All the isometries needed here can
be written rationally in the data. Map the two input vectors
of a model and their cross product to the corresponding three
vectors at the target, which gives a matrix with determinant one.
Use this twice, first to place the Clifton configuration and
then to place the whole comparison.

Over the rational function field of these variables, the eight
radicands of each comparison are independent modulo squares,
even over algebraically closed constants of characteristic zero.
Indeed by multiplying classes their list becomes
\[
           X,\quad1-X,\quad Y,\quad1-Y,\quad
                    1-X-Y,\quad Z,\quad X+Y,\quad L
\]
with $T=t^2$. Work first over the field of all variables other
than this $Y$. The six polynomials involving $Y$ are squarefree
and pairwise coprime by the calculation above, since $X$ is
independent and $t^2$ is neither zero nor one identically.
Their valuations force all six exponents to be even. Doing this
for each comparison leaves only independent linear factors in
the separate $X$ variables.

Hence each choice of signs of all the roots gives an automorphism
of the function field. In this field identify the rays which
coincide identically and include all identically vanishing inner
products as edges. This defines $G_{h,P}$. Every listed frame
survives, since its rays are pairwise perpendicular units.
A colouring would give the same value at all occurrences of
each vertex of $H$, hence a colouring of $H$.

For each nonedge retain the nonzero inner product. For each
distinct pair retain a nonzero coordinate of the cross product.
Take the products over all sign changes of these expressions and
the nonzero denominators in the construction. They are nonzero
rational functions of the original parameters. Avoiding their
zeros and poles ensures that every specialization, with any
choices of the signs, realizes the very same graph.

At each required place start near the projected frames of $H$,
choosing signs to give proper rotations. Each comparison now
has small inner product. Choose $X$ small and nonzero and $Y$
sufficiently small relative to $X$, both squares. Then
$W,1-X,1-Y$ are near one, $Z$ is near $X(1-X)$, and $A$ is small
and nonzero. Make the inner products sufficiently small for the
last root in \eqref{eq:eight}. The conditions are open, including
positivity at the real places. The finitely many nonzero rational
functions can be kept nonzero on these open sets. This gives a
realization in each field. For simultaneous realization use weak
approximation over $K$ on the original parameters and adjoin all
the roots. With $m$ comparisons the degree is at most $2^{8m}$.
If the set of test places is empty one can add any place of
sufficiently large odd residue order. For disjointness add the
Chebotarev places of Corollary~\ref{cor:disjoint}. Their number
does not change the graph. This completes the proof.

\section{A test over the original field}\label{sec:hasse}
We return to dimension three. There is a way to state the
remaining obstruction over $K$ itself using one family of
surfaces. The quantifier over places here includes every prime
outside the finite set used in weak approximation.

For $t\in K\setminus\{0,1,-1\}$ let $V_t$ be the surface over the
$(X,Y)$-plane obtained by taking all eight square roots in
\eqref{eq:eight}, on the open set where all eight expressions
are defined and nonzero. It is a smooth geometrically integral
affine surface. Indeed it is finite \'etale over this open set,
and the square-class independence proof of
\S\ref{sec:universal} works for every such fixed $t$. A $K$-point
forbids simultaneous selection of two unit vectors of inner
product $t$.

\begin{theorem}\label{thm:hasse}
Let $K$ be a number field and let $P$ denote KS or proper
three-colourability. Suppose that $P$ fails over every completion
of $K$ but holds over $K$. Then infinitely many $V_t$ have points
over every completion and none over $K$. For the same parameters, smooth projective models of $V_t$
also violate the Hasse principle. They are surfaces of general
type admitting maps of degree four to the surface of perfect
cuboids. The parameters $t$ may be required to lie arbitrarily close to zero simultaneously at
any finite set of places.

More precisely, for any such neighbourhoods, there are finitely
many nonconstant rational functions $t_j(z)\in K(z)$ and an
arithmetic progression of positive integers such that for every
sufficiently large $n$ in the progression all the $V_{t_j(1/n)}$
are locally soluble everywhere, all the parameters are in the
neighbourhoods, and at least one of the surfaces has no $K$-point.
In particular the number of distinct failing parameters of
absolute multiplicative height at most $B$ is at least $c B^\alpha$
for all large $B$, for some $c,\alpha>0$.
\end{theorem}

\subsection*{Why compactification keeps the obstruction}
We prove the projective assertion before constructing the
parameters. Put $X=x^2,Y=y^2,W=w^2$. Six of the square roots,
after using the identity for $1-A$, are
\[
       x,\ y,\ w,\ \sqrt{1-X},\ \sqrt{1-Y},\ \sqrt{X+Y}.
\]
These are the edges and face diagonals of a cuboid with body
diagonal one. The seventh is the body diagonal of the cuboid
with edges $yw,wx,xy$, since
\[
       Z=XY+YW+WX,\qquad A^{-1}=X^{-1}+Y^{-1}+W^{-1}.
\]
The remaining root is $\sqrt{1-t^2/A}$. By the square classes
in \S\ref{sec:universal}, forgetting the last two roots gives
a map of degree four onto an open part of the cuboid surface of
Stoll and Testa \cite[\S2]{Cub}. Its smooth projective model
is of general type. So is a smooth projective model of $V_t$,
by pullback of pluricanonical forms.

Close the graph of the coordinates and roots, including $A$, in
a product of projective lines and resolve the boundary in
characteristic zero. The hypothesis forces a real embedding by
Theorem~\ref{main:three}. Under it every rational point of the
smooth model is a limit of real points in the open set, by the
implicit function theorem. On the open set
\[
                   0<t^2<A\le\min(X,Y,W),\qquad X+Y+W=1.
\]
Thus the limiting coordinates are finite, all three squared
edges are positive and $Z>0$. Only the last radical can vanish.
All the coordinates at a $K$-point belong to $K$. If $A=t^2$,
Lemma~\ref{lem:gadget} itself forbids joint selection. Otherwise
use \eqref{eq:eight}. The same implication holds on any smooth
projective model by resolving the map, since blowing up a smooth
point preserves the existence of rational points. Thus in the
proof below we may use points on the smooth models throughout.

The issue is to keep a near coincidence at one prime from
creating an unwanted coincidence at an unrelated prime. At an
odd prime with $-1$ nonsquare, two integral unit vectors whose
inner product is $\pm1$ on reduction must agree up to sign
there. This is a condition of codimension two. A single rational
curve can avoid all these coincidences outside a finite set.

\begin{proof}
Use the connected system $H$ of \S\ref{sec:universal}, taking
$h$ large enough for the dyadic completions. It maps to local
frames at every finite place and at every real place. At a
complex place the same real realization works. Give each triple
of $H$ an independent oriented frame. Use the comparisons of
\S\ref{sec:universal}, each between columns of two distinct
frames.

\smallskip\noindent\emph{Local points.}
At a place where $-1$ is a square, $V_t$ always has a point
for $t\ne0,\pm1$. At a complex place this is immediate.
At a finite place take nonzero squares $X,Y$ successively small.
The first seven entries of \eqref{eq:eight} are squares, and
$1-t^2/A$ is a square since $-1$ and $A$ are squares and
$A/t^2$ is small. At any fixed real or finite place the surface
has points for $t$ sufficiently small, by the same choice with
$X,Y$ fixed before $t$.

At odd residue order $q>10^6$ with $-1$ nonsquare, it suffices
that $t$ be integral and reduce to neither $1$ nor $-1$.
For nonzero reduction apply the six-polynomial calculation in
\S\ref{sec:universal}. If $t$ reduces to zero, omit $L$ from
that calculation. The five other polynomials still have the
required coprimality and squarefreeness and the last radicand
reduces to one. Lift by Hensel's lemma.

\smallskip\noindent\emph{Parametrizing the frames.}
Use words in rotations about coordinate axes, each with its
own parameter $s$ and with cosine and sine
\[
                 (1-s^2)/(1+s^2),\qquad 2s/(1+s^2).
\]
The parameter $\infty$ gives the half turn. Reserve a block of
three rotations about the three axes in each word. Their product
is dominant onto $\SO_3$, by its differential at the identity.
Choose rational parameters for these blocks giving a reference
list in which no compared columns agree up to sign and every
comparison inner product is nonzero. The frames are independent,
so this is a nonempty open condition. The remaining rotations
in the reference list will be identities.

Take a finite set $S$ of rational primes including all primes
at most $10^6$, those below the requested finite places and those
where the reference comparisons reduce to $\pm1$ or are
undefined. At all places above $S$ and at the infinite places
choose target frames from the projections of $H$. By a common
rotation we can put the first frame at the axes. Since $H$ is
connected, all the other frames are reached by words as above.
Indeed one can permute axes with signs by quarter turns and pass
between frames sharing an axis by rotation about it. Concatenating
the required words with unused factors set to the identity
gives one parameter space for all places. Near these targets
all compared inner products are small. Include the specified
neighbourhoods of zero among the smallness conditions.

\smallskip\noindent\emph{Avoiding coincidence outside $S$.}
On the open parameter space where all circle denominators are
nonzero, equality up to sign of two compared columns has
codimension at least two. Each column separately maps dominantly
to the two-dimensional unit quadric, on independent blocks of
variables. To see the codimension assertion, a divisor projecting
dominantly to the first block would have to lie over a generic
fibre of codimension two in the second block. A divisor
projecting into a proper closed set of the first block would have
to contain the entire second block over a generic point of that
image. Both are impossible.

If the reference parameters are $r_i$, interpolate by
\begin{equation}\label{eq:interpolate}
                      s_i=r_i+b_i/(z+c_i).
\end{equation}
Here one takes the $b_i,c_i$ together as the free parameters.
For every finite $z$ their map to the projective parameters has
fibres of dimension at most one per position, since each $b_i$
is nonzero. Thus the locus of parameters and a finite $z$ giving any
coincidence with the rotations defined has dimension at most
$2\dim b-1$. Avoid the closure of its projection in the
$2\dim b$ parameters. At $z=\infty$ the reference list
already avoids coincidence. We can require that every comparison inner product
vary, by choosing its value at zero different from the reference
value. By weak approximation we can simultaneously require the
parameters at zero to be as close as needed to the local targets.
A proper algebraic subset has empty interior in these open
conditions. Fix such coefficients in $K$.

Except at finitely many places, the avoidance persists on
reduction wherever the rotations are defined. Indeed on the
two affine charts of the parameter line the equations for
coincidence, with the denominators inverted, generate the unit
ideal over $K$ by the Nullstellensatz. Clear the finitely many
coefficient denominators in these identities. Outside finitely
many places the maps in \eqref{eq:interpolate} are invertible
projective linear maps on reduction. At an odd nonsplit prime
the circle denominator never vanishes on a residue-field
projective parameter. The rotations are integral there. Two
unit columns with inner product $\pm1$ on reduction coincide
up to sign because the perpendicular plane is anisotropic.
Thus the local point criterion holds at all remaining places.

At the extra exceptional places outside $S$ use $z$ near
$\infty$, where the reference comparisons have good reduction.
At the places over $S$ and at infinity use $z$ near zero.
Take $z=m/n$ with a fixed positive integer $m$ divisible by
sufficiently high powers of the primes of $S$. Require $n$
prime to these primes and divisible by high powers of the extra
exceptional primes. The Chinese remainder theorem gives a
progression, and all sufficiently large $n$ in it work. Avoid
the finitely many poles and values $0,\pm1$ of the comparisons.
Absorb $m$ into the rational functions.

If every smooth model had a $K$-point, all comparisons would exclude
joint selection over $K$. The ordered values would agree on
all occurrences of every vertex, giving $P$ on $H$. Thus for
each $n$ at least one comparison fails. If $D$ is the largest
degree of the rational functions, their values have height
$O(n^D)$ by homogenizing numerator and denominator. Each fixed
value occurs at most the sum of their degrees times. Counting
the integers in the progression gives the assertion with
$\alpha=1/D$.
\end{proof}

\section{Random algebraic fields with prescribed completions}\label{sec:random}

Let $K$ be a number field, let $S$ be a finite set of finite
places, and include every real place in the splitting conditions.
In a fixed algebraic closure let $\Omega$ be the field of all
totally split elements for these places. Thus it is the union of
all finite extensions in which the specified places split
completely. Write $E$ for the quadratic tower field of
Theorem~\ref{thm:tower}. Fix $m\ge0$ and take $m$ independent
Haar distributed elements $\sigma_i$ of the absolute Galois
group of $K$. For any Galois extension $D/K$ write $D(\sigma)$
for their common fixed field in $D$.

\begin{theorem}\label{thm:random}
With probability one the following assertions hold simultaneously.
\begin{enumerate}
\item For every field
\[
               K_S^{(2)}(\sigma)\ \subseteq F\subseteq\Omega
\]
and every dimension $d\ge3$, KS colourability over $F$ is
equivalent to KS colourability over some $K_v$, $v\in S$.
The same holds separately for proper $d$-colourability.
In dimension three the restrictions of all such colourings
to $K$ are precisely those of Theorem~\ref{thm:stable}(3).
\item In dimension three, on $E(\sigma)$ and $\Omega(\sigma)$,
every colouring of either kind on each component is induced
by a unique embedding into a single $K_v$ over $K$ and a
unique colouring of that local component.
\end{enumerate}
\end{theorem}

The random totally $S$-adic fields in this statement have a
substantial field-arithmetic literature. Haran, Jarden and Pop
\cite[Lemmas~12.1--12.2]{HJP} use independent finite extensions
and prove a pseudo-closedness assertion for fields above the
maximal Galois subfield of $\Omega(\sigma)$. The lower field
in (1) uses only square roots of elements of $K$. The argument
below works there because the required comparisons have bounded
multiquadratic degree.

\begin{proof}
For each of the two properties in each dimension which fails at
all the prescribed finite places, take successively linearly
disjoint multiquadratic extensions as in
Theorem~\ref{thm:all}. In dimension three their degrees can be
bounded independently of the preceding fields, by
\S\ref{sec:universal}. In dimensions four and five there is
also a direct bounded choice. At every eligible dyadic place
outside $S$ impose odd valuation on a radicand, so that the
completion becomes ramified quadratic. At the prescribed places
impose splitting. To ensure disjointness impose odd valuation
at a new prime unramified in the preceding compositum. Weak
approximation suffices. No ineligible place can become eligible
by extension, by restriction of colourings. Theorem~\ref{main:dim}
now excludes the colouring. From dimension six none is possible.

For independent finite Galois extensions of degree at most $D$
the events that all $m$ automorphisms fix one of them pointwise
are independent, each of probability at least $D^{-m}$. The
probability of missing the first $r$ is at most
$(1-D^{-m})^r$. Consequently the lower field in (1) contains
an obstruction almost surely. In the positive cases $\Omega$
embeds into each prescribed completion. This proves the
existence assertions.

We prove the restriction assertion in a form that also gives
(2). Fix a finite $L$ in $\Omega$, initially $L=K$, and use all
places above $S$ and the real places. For any one pair over $L$
of sufficiently small nonzero inner product $t$ at these places,
$t^2\ne1$, we can prohibit joint selection in infinitely many
successively disjoint multiquadratic extensions of $L$ of degree
at most $256$, all split there. Indeed use
\eqref{eq:eight}. When imposing the extra Chebotarev places for
disjointness, take residue orders greater than $10^6$ and
avoid divisors of $t$, $1-t^2$ and their denominators. The
six-polynomial calculation then provides local choices for
the same $t$ at the extra places. At the original places use
the small-pair choices. Weak approximation on $X,Y$ and the
eight adjunctions finish the construction. For $t=0$ use
orthogonality directly.

Conditional on the automorphisms fixing $L$, they are independent
Haar elements of the absolute Galois group of $L$. Each trial
therefore succeeds with probability at least $256^{-m}$. There
are only countably many $L$ and pairs. Almost surely every
eligible pair at every fixed $L$ has a successful trial.
When $L=K$ the trial field lies in $K_S^{(2)}(\sigma)$.
The proof of Theorem~\ref{thm:stable} now gives the restriction
assertion, including its converse by the embeddings of $\Omega$.

For $L\subseteq\Omega(\sigma)$ the successful field lies in
$\Omega(\sigma)$, and for $L\subseteq E(\sigma)$ it lies in
$E(\sigma)$, by adjoining the roots over a finite tower containing
$L$. The component and compatibility proof of
Theorem~\ref{thm:tower} therefore gives (2).
\end{proof}

There is a deterministic form as well. Suppose $K\subseteq F
\subseteq\Omega$ and every smooth geometrically integral affine
surface over $F$ with points in all the real and $p$-adic closures
above the specified places has an $F$-point. Then the conclusion
of (2) holds over $F$. Indeed, for each finite $L$ in $F$ use the
surfaces $V_t$ of \S\ref{sec:hasse} for the same small pairs.
Their points in each closure are obtained by choosing $X,Y$
locally as in \S\ref{sec:universal}, with algebraic parameters.
The square roots belong to the closures by positivity or
Hensel's lemma. Thus each exclusion already holds in $F$.
The same compatibility proof applies. Only this specific
family of surfaces is required.

\subsection*{A question about real embeddings}
\begin{question}\label{q:global}
Let $K$ be a number field with at least one real embedding. In
dimension three, if no completion admits a KS colouring, is
$\U(K)$ KS-uncolourable?
\end{question}
In particular Theorem~\ref{thm:hasse} applies to any counterexample. The first real quadratic test is $\Q(\sqrt{47})$.
At a real place the Hamilton algebra is division, so the translations
of \S\ref{sec:periods} are unavailable. By Corollary~\ref{cor:eight}
any counterexample would lose each proposed colouring in degree
at most eight, even with arbitrary finitely many places split.
The test concerns extensions of that colouring. It does not yet
exclude the colouring over $K$ itself.

\end{document}